\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,patterns,shapes.geometric,fit,backgrounds}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!70!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cB}{\mathcal{B}}

\newcommand{\cK}{\mathcal{K}}

\newcommand{\bZ}{\mathbb{Z}}
\newcommand{\bR}{\mathbb{R}}

\newcommand{\bone}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}

\definecolor{priorfill}{RGB}{216,238,216}
\definecolor{priorline}{RGB}{85,135,85}
\definecolor{newfill}{RGB}{38,118,66}
\definecolor{newlight}{RGB}{140,198,155}
\definecolor{failfill}{RGB}{214,82,78}
\definecolor{failline}{RGB}{150,35,35}
\definecolor{openfill}{RGB}{236,238,242}
\definecolor{openline}{RGB}{120,126,136}
\definecolor{accentblue}{RGB}{45,95,155}
\definecolor{accentamber}{RGB}{195,125,30}

\title{\textbf{Ding's (1993) 3-Ideal Clutter Conjecture Holds\\
Through Order 11 Without 2-Edges}}

\author{Dave Goel}

\date{\small First version: December 6, 2026. This version (1.00): December 6, 2026.}

\begin{document}
\maketitle

\begin{abstract}
A clutter is a finite family of pairwise incomparable subsets (edges) of a ground set. For an integer $r \ge 1$ and nonnegative integer weights $w$, write $\tau_r^{(w)}$ for the minimum $w$-weight of a vertex multiset hitting every edge at least $r$ times, with $\tau^{(w)} := \tau_1^{(w)}$ (omitting $w$ when $w = \bone$). A clutter is \emph{$r$-ideal} if $\tau_r^{(w)} = r\tau^{(w)}$ for all such $w$, and \emph{ideal} if it is $r$-ideal for every $r \ge 1$. In 1993, Ding proved that every minor-minimal clutter with $\tau_2 < 2\tau$ either has a degenerate projective plane $J_k$ ($k \ge 2$) as a minor or obeys Lehman's core identity, and conjectured this for all $r \ge 2$; in the weighted setting (logically distinct; Section~\ref{subsec:statements}), where $J_k$ itself fails $r$-idealness, this asks whether every minor-minimal non-$r$-ideal clutter is $J_k$ or has a Lehman core. The conjecture has been open for all $r \ge 3$ for over three decades.

We prove by hand that Ding's weighted conjecture holds at $r = 3$ for all clutters without $2$-edges (width at least $3$) on up to $11$ vertices; width $2$ remains open. First, every nondegenerate minimally non-ideal clutter of minimum edge size $r$ is $t$-ideal iff $t < r$, no minor-minimal non-$3$-ideal clutter has minimum edge size $\ge 4$, and every width-$3$ example is automatically $2$-ideal. Second, every minor-minimal non-$3$-ideal clutter of width $3$ on $n \le 11$ vertices is minimally non-ideal—with no examples for $n \in \{3, 4, 6, 9\}$, unique clutters $b(C_5)$ ($n = 5$) and $F_7$ ($n = 7$), an $(8, 3, 3, 1)$ core with repeated-pair degree $\le 2$ ($n = 8$), and the unique Petersen-complement core ($n = 10$). Third, at $n = 11$ we give an exact three-rule local characterization of all completions of any $3$-regular (cubic) core by edges of sizes $4, 5, 6$—including an explicit nonsquare $4$-edge example on the cyclic core—alongside the four published cubic cores and their $4$-edge-colored multigraph decomposition.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Imagine a network of checkpoints (vertices) and required patrol routes (edges), none contained inside another; in combinatorial optimization, such a set system is called a \emph{clutter}. Suppose we must station guards at checkpoints so that every route contains at least $r$ guards, using as few guards in total as possible; denote this minimum by $\tau_r$, and write $\tau := \tau_1$ for the ordinary covering number. Repeating a minimum $1$-guard placement $r$ times always yields $\tau_r \le r\tau$. Usually nothing better is possible ($\tau_r = r\tau$), yet overlap can save a guard ($\tau_r < r\tau$): on a five-cycle of checkpoints whose routes are the five minimal three-checkpoint sets hitting all five links of the cycle (the blocker $b(C_5)$), $\tau = 2$, whereas one guard per checkpoint gives $\tau_3 = 5 < 6 = 3\tau$. Since $\frac{1}{r}\tau_r$ interpolates between integer covering $\tau$ and the linear programming (LP) fractional covering number $\tau^* = \lim_{r \to \infty}\frac{1}{r}\tau_r$, minimal failures of $\tau_r = r\tau$ (and its weighted version for integer checkpoint costs $w$) sit at the heart of ideal-clutter theory~\cite{Cornuejols2001}. Figure~\ref{fig:tldr} on page~2 previews our main results; we now state Guoli Ding's conjecture and our theorems precisely.

\begin{figure}[p]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    font=\small,
    >=Stealth,
    boxprior/.style={draw=priorline, fill=priorfill, line width=0.8pt, rounded corners=2pt, align=center},
    boxnew/.style={draw=newfill!80!black, fill=newfill, text=white, line width=0.9pt, rounded corners=2pt, align=center},
    boxfail/.style={preaction={fill=failfill!12}, preaction={pattern=north east lines, pattern color=failline!18}, draw=failline, line width=0.8pt, rounded corners=2pt, align=center},
    boxopen/.style={draw=openline, fill=openfill, dashed, line width=0.7pt, rounded corners=2pt, align=center},
    panellabel/.style={font=\bfseries\normalsize, anchor=west},
    colhead/.style={font=\bfseries\small, align=center}
]

\draw[black!35, fill=white, rounded corners=3pt] (-7.85, 10.30) rectangle (7.85, 10.98);
\node[boxprior, minimum width=0.50cm, minimum height=0.30cm] at (-7.20, 10.64) {};
\node[anchor=west, font=\footnotesize] at (-6.82, 10.64) {Proved (prior)};
\node[boxnew, minimum width=0.50cm, minimum height=0.30cm] at (-4.05, 10.64) {};
\node[anchor=west, font=\footnotesize] at (-3.67, 10.64) {Proved (this paper)};
\node[boxfail, minimum width=0.50cm, minimum height=0.30cm] at (-0.15, 10.64) {};
\node[anchor=west, font=\footnotesize] at (0.23, 10.64) {Impossible / excluded (this paper)};
\node[boxopen, minimum width=0.50cm, minimum height=0.30cm] at (5.75, 10.64) {};
\node[anchor=west, font=\footnotesize] at (6.13, 10.64) {Open (?)};

\node[colhead] at (-4.1, 9.85) {BEFORE (Ding 1993; Lehman 1979)};
\node[colhead] at (4.1, 9.85) {AFTER (This Paper: $r = 3$, $\min|e| \ge 3$)};

\node[panellabel] at (-7.75, 9.25) {(a) Minor-Minimal Non-$3$-Ideal Clutters with $\min|e| \ge 3$ by Vertex Order $n$};

\begin{scope}[shift={(-4.1, 7.60)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -1.25) rectangle (3.65, 1.25);
    \node[font=\scriptsize\bfseries] at (-2.95, 0.94) {Order $n$:};
    \node[boxprior, minimum width=1.74cm, minimum height=0.78cm, inner sep=3pt] at (-2.58, 0.22) {{\scriptsize $r = 2$ (all $n$)}\\[1.5pt]{\tiny Ding (1993)}};
    \node[boxopen, minimum width=4.68cm, minimum height=0.78cm, inner sep=3pt] at (1.02, 0.22) {{\scriptsize $r = 3$, $\min|e| \ge 3$: all $n \ge 5$}\\[1.5pt]{\tiny MNI forcing \& small-order closure open (?)}};
    \node[font=\scriptsize, text=black!65, align=center] at (0, -0.78) {General mixed-size clutters at $r = 3$ unclassified;\\[1.5pt]no $\min|e| \ge 4$ threshold or $n \le 11$ closure known};
\end{scope}

\draw[->, line width=1.6pt, black!70] (-0.3, 7.60) -- (0.3, 7.60);

\begin{scope}[shift={(4.1, 7.60)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -1.25) rectangle (3.65, 1.25);
    \node[boxfail, minimum width=0.81cm, minimum height=0.90cm, inner sep=1.5pt] at (-3.08, 0.35) {{\scriptsize $\le\!4,6$}\\[1.5pt]{\tiny\vphantom{$b(C_5)$}None}};
    \node[boxnew, minimum width=0.81cm, minimum height=0.90cm, inner sep=1.5pt] at (-2.20, 0.35) {{\scriptsize\textbf{5}}\\[1.5pt]{\tiny\vphantom{$b(C_5)$}$b(C_5)$}};
    \node[boxnew, minimum width=0.81cm, minimum height=0.90cm, inner sep=1.5pt] at (-1.32, 0.35) {{\scriptsize\textbf{7}}\\[1.5pt]{\tiny\vphantom{$b(C_5)$}$F_7$}};
    \node[boxnew, minimum width=0.81cm, minimum height=0.90cm, inner sep=1.5pt] at (-0.44, 0.35) {{\scriptsize\textbf{8}}\\[1.5pt]{\tiny\vphantom{$b(C_5)$}MNI}};
    \node[boxfail, minimum width=0.81cm, minimum height=0.90cm, inner sep=1.5pt] at (0.44, 0.35) {{\scriptsize\textbf{9}}\\[1.5pt]{\tiny\vphantom{$b(C_5)$}None}};
    \node[boxnew, minimum width=0.81cm, minimum height=0.90cm, inner sep=1.5pt] at (1.32, 0.35) {{\scriptsize\textbf{10}}\\[1.5pt]{\tiny\vphantom{$b(C_5)$}MNI}};
    \node[boxnew, minimum width=0.81cm, minimum height=0.90cm, inner sep=1.5pt] at (2.20, 0.35) {{\scriptsize\textbf{11}}\\[1.5pt]{\tiny\vphantom{$b(C_5)$}MNI}};
    \node[boxopen, minimum width=0.81cm, minimum height=0.90cm, inner sep=1.5pt] at (3.08, 0.35) {{\scriptsize $\ge\!12$}\\[1.5pt]{\tiny\vphantom{$b(C_5)$}?}};
    \node[font=\scriptsize, text=newfill!85!black, align=center] at (0, -0.72) {\textbf{All $n \le 11$:} MNI (Thm~\ref*{thm:main-n11}); $n = 10$ unique Petersen\\[1.5pt]\textbf{All $n$:} $\min|e| \ge 4$ impossible (Thm~\ref*{thm:threshold})};
\end{scope}

\node[panellabel] at (-7.75, 5.75) {(b) Complete Elimination of Proper MNI Minors at $n = 11$ (All Four Patterns)};

\begin{scope}[shift={(-4.1, 4.10)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -1.25) rectangle (3.65, 1.25);
    \node[boxopen, minimum width=1.56cm, minimum height=1.02cm, inner sep=2pt] at (-2.67, 0.30) {{\scriptsize\textbf{Pat.\ I}}\\{\scriptsize $(2,0)$}\\[1.5pt]{\tiny\vphantom{$b(C_7)$}$C_9$-core (?)}};
    \node[boxopen, minimum width=1.56cm, minimum height=1.02cm, inner sep=2pt] at (-0.89, 0.30) {{\scriptsize\textbf{Pat.\ II}}\\{\scriptsize $(4,0)$}\\[1.5pt]{\tiny\vphantom{$b(C_7)$}$b(C_7)$ (?)}};
    \node[boxopen, minimum width=1.56cm, minimum height=1.02cm, inner sep=2pt] at (0.89, 0.30) {{\scriptsize\textbf{Pat.\ III}}\\{\scriptsize $(3,1)$}\\[1.5pt]{\tiny\vphantom{$b(C_7)$}$b(C_7)$ (?)}};
    \node[boxopen, minimum width=1.56cm, minimum height=1.02cm, inner sep=2pt] at (2.67, 0.30) {{\scriptsize\textbf{Pat.\ IV}}\\{\scriptsize $(2,2)$}\\[1.5pt]{\tiny\vphantom{$b(C_7)$}$b(C_7)$ (?)}};
    \node[font=\scriptsize, text=black!65, align=center] at (0, -0.82) {Proper MNI minor $\cM = (\cN \setminus D) / C$ on $m \in \{7, 9\}$\\[1.5pt]leaves four $(|D|, |C|)$ patterns open at $n = 11$};
\end{scope}

\draw[->, line width=1.6pt, black!70] (-0.3, 4.10) -- (0.3, 4.10);

\begin{scope}[shift={(4.1, 4.10)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -1.25) rectangle (3.65, 1.25);
    \node[boxfail, minimum width=1.56cm, minimum height=1.02cm, inner sep=2pt] at (-2.67, 0.30) {{\scriptsize\textbf{Pat.\ I}}\\{\scriptsize\textbf{Excluded}}\\[1.5pt]{\tiny\vphantom{$b(C_7)$}Thm~\ref*{thm:pat1}}};
    \node[boxfail, minimum width=1.56cm, minimum height=1.02cm, inner sep=2pt] at (-0.89, 0.30) {{\scriptsize\textbf{Pat.\ II}}\\{\scriptsize\textbf{Excluded}}\\[1.5pt]{\tiny\vphantom{$b(C_7)$}Thm~\ref*{thm:pat2}}};
    \node[boxfail, minimum width=1.56cm, minimum height=1.02cm, inner sep=2pt] at (0.89, 0.30) {{\scriptsize\textbf{Pat.\ III}}\\{\scriptsize\textbf{Excluded}}\\[1.5pt]{\tiny\vphantom{$b(C_7)$}Sec.~\ref*{sec:pat3}}};
    \node[boxfail, minimum width=1.56cm, minimum height=1.02cm, inner sep=2pt] at (2.67, 0.30) {{\scriptsize\textbf{Pat.\ IV}}\\{\scriptsize\textbf{Excluded}}\\[1.5pt]{\tiny\vphantom{$b(C_7)$}Sec.~\ref*{sec:pat4}}};
    \node[font=\scriptsize, text=newfill!85!black, align=center] at (0, -0.82) {\textbf{All 4 patterns excluded} (no $2$-idealness assumed);\\[1.5pt]every $n = 11$ example has a cubic $(11,3,4,1)$ core};
\end{scope}

\node[font=\bfseries\small, anchor=west] at (-7.75, 2.25) {(c) Order-$11$ Classification: Cubic Cores, Nonsquare Completions, and 3 Local Rules};

\begin{scope}[shift={(-4.1, -0.35)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -2.25) rectangle (3.65, 2.25);
    \node[boxprior, minimum width=6.60cm, minimum height=1.22cm, inner sep=4pt] at (0, 1.25) {{\scriptsize Published cubic square MNI catalogues on $n = 11$:}\\[2.5pt]{\tiny $C_{11}^3,\; M_{11}^3(1),\; M_{11}^3(2),\; M_{11}^3(3)$}\\[1.5pt]{\tiny (L\"utolf--Margot; Mayhew--Pivotto--Royle)}};
    \node[boxopen, minimum width=6.60cm, minimum height=1.55cm, inner sep=4pt] at (0, -0.95) {{\scriptsize Full mixed-size order-$11$ non-$3$-ideal obstructions?}\\[3pt]{\tiny Which larger rows ($|e| \ge 4$) preserve mni / non-$3$-idealness?}\\[2pt]{\tiny Exact local criterion for all order-$11$ completions?}};
\end{scope}

\draw[->, line width=1.6pt, black!70] (-0.3, -0.35) -- (0.3, -0.35);

\begin{scope}[shift={(4.1, -0.35)}]
    \draw[black!25, rounded corners=3pt] (-3.65, -2.25) rectangle (3.65, 2.25);
    \node[boxnew, minimum width=6.60cm, minimum height=1.22cm, inner sep=4pt] at (0, 1.25) {{\scriptsize\textbf{Exact 3-Rule Criterion (Thm~\ref*{thm:order11-param}):}}\\[2.5pt]{\tiny Extra rows have size \textbf{4, 5, or 6}; exact iff odd cycles}\\[1.5pt]{\tiny ($3,5,7,9$), $J_k$ spokes, \& cubic triples ($5,7,8$) blocked}};
    \node[boxnew, minimum width=3.16cm, minimum height=1.55cm, inner sep=4pt] at (-1.72, -0.95) {{\scriptsize\textbf{Explicit Nonsquare}}\\[1pt]{\scriptsize\textbf{(Thm~\ref*{thm:four-cores}; cf.\ [2]):}}\\[3pt]{\tiny $b(C_{11}^4)$ on core $C_{11}^3$}\\[1.5pt]{\tiny (direct proof; $4$-edges,}\\[1.5pt]{\tiny $2$-ideal, fails at $r = 3$)}};
    \node[boxnew, minimum width=3.16cm, minimum height=1.55cm, inner sep=4pt] at (1.72, -0.95) {{\scriptsize\textbf{Core Incidence}}\\[1pt]{\scriptsize\textbf{(Thm~\ref*{thm:order11-param}(2)):}}\\[3pt]{\tiny $4$-edge-colored $10$-edge}\\[1.5pt]{\tiny multigraph on $7$ sites}\\[1.5pt]{\tiny (around fixed mate $B_0$)}};
\end{scope}

\end{tikzpicture}%
}
\caption{\textbf{Overview of main results.} Before and after our work on Guoli Ding's (1993) clutter conjecture at $r = 3$ (minimum edge size $\ge 3$, arbitrary mixed edge sizes; width $2$ remains open). (a)~Complete small-order closure through $n = 11$ (every example is minimally non-ideal; unique Petersen core at $n = 10$) and universal impossibility of $\min|e| \ge 4$ at all orders. (b)~Self-contained elimination of all four proper minimally non-ideal minor patterns at $n = 11$. (c)~Complete order-$11$ classification, explicit nonsquare example $b(C_{11}^4)$ (cf.~\cite{CornuejolsNovick1994}), three-rule completion criterion, and colored-multigraph incidence view.}
\label{fig:tldr}
\end{figure}

\subsection{Guoli Ding's conjecture and main results}
\label{subsec:statements}

Let $V$ be a finite ground set of size $n = |V|$. A \emph{clutter} $\cN = (V, E)$ is a family $E$ of pairwise incomparable subsets of $V$, called \emph{edges}. A \emph{transversal} (or \emph{cover}) of $\cN$ is a subset $B \subseteq V$ hitting every edge of $\cN$; the \emph{blocker} $b(\cN)$ is the clutter of inclusion-minimal transversals of $\cN$. For a vertex $v \in V$, the \emph{deletion} $\cN \setminus v$ keeps all edges avoiding $v$, while the \emph{contraction} $\cN / v$ takes the inclusion-minimal members of $\{e \setminus \{v\} : e \in E\}$; clutters obtained by sequences of deletions and contractions are \emph{minors} of $\cN$, and \emph{proper minors} when at least one vertex is deleted or contracted.

For an integer $r \ge 1$ and vertex weights $w \in \bZ_{\ge 0}^V$, an \emph{$r$-cover} is a vector $y \in \bZ_{\ge 0}^V$ with $y(e) := \sum_{v \in e} y_v \ge r$ for all $e \in E$, and $\tau_r^{(w)}(\cN) := \min\{w^T y : y \text{ is an } r\text{-cover of } \cN\}$; we write $\tau^{(w)} := \tau_1^{(w)}$ and omit the superscript when $w = \bone$. A clutter $\cN$ is \emph{$r$-ideal} if $\tau_r^{(w)}(\cN) = r\,\tau^{(w)}(\cN)$ for all $w \in \bZ_{\ge 0}^V$, \emph{ideal} if it is $r$-ideal for every $r \ge 1$, and \emph{minimally non-ideal} (\emph{mni}) if it is non-ideal while every proper minor is ideal. By Alfred Lehman's theorem~\cite{Lehman1979,Lehman1990}, every mni clutter is either a \emph{degenerate projective plane} $J_k := \{\{0, 1\}, \dots, \{0, k\}, \{1, \dots, k\}\}$ ($k \ge 2$) or obeys \emph{Lehman's square-matrix core identity}: its matrices $A, B$ of minimum edges (size $r_0 \ge 2$) and minimum transversals (size $s_0 \ge 2$) are square $n \times n$, regular, and satisfy $A B^T = J + dI$ (where $J$ is the all-ones matrix and $I$ is the identity matrix) with $d = r_0 s_0 - n \ge 1$; we call $(n, r_0, s_0, d)$ the \emph{Lehman core parameters} of $\cN$.

In 1993, Guoli Ding~\cite{Ding1993} proved that every minor-minimal clutter with $\tau_2 < 2\tau$ either contains some $J_k$ ($k \ge 2$) as a minor or has minimum edges and minimum covers satisfying Lehman's core identity, and conjectured that the same dichotomy holds for every integer $r \ge 2$ (featured on the Open Problem Garden~\cite{DeVos2007}). In the weighted ($r$-ideal) formulation—characterizing \emph{minor-minimal non-$r$-ideal} clutters—this asks whether every minor-minimal non-$r$-ideal clutter is either $J_k$ or has a Lehman core. Note that the weighted and unweighted formulations are logically distinct in general: weighted minor-minimality assumes a stronger minimality hypothesis (every proper minor is $r$-ideal for all weights $w \in \bZ_{\ge 0}^V$) and a weaker failure hypothesis (failing for some weight $w$; for instance, $J_k$ with $k \ge 4$ fails weighted $3$-idealness while having unweighted $\tau_3(J_k) = 6 = 3\tau(J_k)$, and contracting a width-$3$ unweighted-minimal clutter to a weighted-minimal minor can drop its minimum edge size to $2$). We work throughout in the weighted setting.

Write $\cN_3 := \{e \in E : |e| = 3\}$ for the family of $3$-edges of $\cN$. The \emph{minimum-triple pair shadow} $\Gamma(\cN)$ is the graph on $V$ joining $u, v$ whenever $\{u, v\} \subset e$ for some $e \in \cN_3$, and the \emph{repeated-pair graph} of $\cN$ is the subgraph of $\Gamma(\cN)$ on pairs contained in at least two edges of $\cN_3$. Our first main theorem settles the minimum-edge threshold at all orders and proves that Ding's weighted conjecture holds at $r = 3$ through order $n = 11$ for all clutters of minimum edge size at least $3$, with arbitrary mixed edge sizes, completely computer-free (without assuming $2$-idealness—which follows automatically from minor-minimality and $\min|e| = 3$, Theorem~\ref{thm:threshold}(2)).

\begin{theorem}[Minimum-edge threshold and complete small-order closure through $n = 11$]
\label{thm:main-n11}
Let $\cN = (V, E)$ be a minor-minimal non-$3$-ideal clutter on $n = |V|$ vertices with arbitrary mixed edge sizes.
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(All-order minimum-edge threshold.)} $\min_{e \in E} |e| \le 3$ at every order $n$ (and $\min_{e \in E} |e| \ge 2$, since any singleton edge $\{v\}$ forces $y_v \ge r$ and reduces $r$-idealness to $\cN \setminus v$). In particular, no minor-minimal non-$3$-ideal clutter has minimum edge size at least $4$, and every minor-minimal non-$3$-ideal clutter with $\min_{e \in E} |e| = 3$ is automatically $2$-ideal.
\item \textnormal{(Complete closure through order $11$.)} If $\min_{e \in E} |e| = 3$ and $n \le 11$, then $\cN$ is \textbf{minimally non-ideal} (hence obeying Lehman's core identity). Specifically:
\begin{itemize}[leftmargin=*,nosep]
\item no such clutter exists for $n \in \{3, 4, 6, 9\}$;
\item the unique examples for $n = 5$ and $n = 7$ are $b(C_5)$ and the Fano plane $F_7$ (neither admits any larger edge);
\item at $n = 8$, every example has an $(8, 3, 3, 1)$ Lehman core whose repeated-pair graph has maximum degree at most $2$, with every repeated pair occurring twice;
\item at $n = 10$, every example has the unique Petersen-complement core (the $10$ triangles of $K_5$ on ground set $V = E(K_5)$, with any larger edge a $5$-cycle or $4$-star of $K_5$);
\item at $n = 11$, every example has a cubic $(11, 3, 4, 1)$ Lehman core.
\end{itemize}
\end{enumerate}
\end{theorem}

At the threshold order $n = 11$, our second main theorem gives an exact computer-free set-system characterization of every minor-minimal non-$3$-ideal clutter of minimum edge size $3$—including all nonsquare completions with larger edges—together with the four published cubic order-$11$ cores and their colored-multigraph incidence decomposition around any fixed $4$-element cover.

\begin{theorem}[Complete order-$11$ classification and nonsquare characterization]
\label{thm:main-param}
Let $\cN$ be a clutter on $11$ vertices with $\min_{e \in E} |e| = 3$. Then $\cN$ is minor-minimal non-$3$-ideal if and only if $\cN$ is minimally non-ideal with a cubic $(11, 3, 4, 1)$ Lehman core $A$ and satisfies all of the following:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(Cores.)} Based on the published cubic Lehman catalogues~\cite{LutolfMargot1998,MayhewPivottoRoyle2019}, up to relabeling $A$ is one of the four cubic order-$11$ mni cores $C_{11}^3$, $M_{11}^3(1)$, $M_{11}^3(2)$, or $M_{11}^3(3)$ (Theorem~\ref{thm:four-cores}); moreover, around any fixed $4$-element transversal $B_0$, the incidence of any cubic $(11, 3, 4, 1)$ Lehman matrix decomposes into a $10$-edge, $4$-edge-colored loopless multigraph on $7$ vertices (Theorem~\ref{thm:order11-param}(2)).
\item \textnormal{(Nonsquare completions and exact local rules.)} Every additional edge of $\cN$ outside $A$ has size $4$, $5$, or $6$ and meets all eleven $4$-element transversals of $A$, and the upward closure of $E(\cN)$ satisfies three elementary local trace implications blocking odd cycles of length $3, 5, 7, 9$, degenerate projective planes $J_k$, and cubic triple systems on $5, 7, 8$ vertices (Theorem~\ref{thm:order11-param}(1)). In particular, nonsquare completions genuinely occur: $b(C_{11}^4)$ (cf.~\cite{CornuejolsNovick1994}) is an explicit $2$-ideal, non-$3$-ideal mni clutter on core $C_{11}^3$ containing $4$-element edges (Theorem~\ref{thm:four-cores}).
\end{enumerate}
\end{theorem}

Table~\ref{tab:summary} summarizes the state of knowledge before and after this work.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{5.8cm}@{}}
\toprule
\textbf{Regime ($r = 3$, mixed edges)} & \textbf{Before this paper} & \textbf{Proved in this paper} \\
\midrule
Minimum edge size $\ge 4$ (all~$n$) & Not isolated in weighted minor-minimal setting & \textbf{Impossible at all $n$} (Thm~\ref{thm:threshold}); $K_5$-triangle cone shows minimality is essential \\
\addlinespace[3pt]
Orders $n \le 8$ ($\min|e| = 3$) & Uniform / mni catalogues only & \textbf{Automatically mni} ($n < 9$); $b(C_5)$, none at $6$, $F_7$, $n = 8$ repeated-pair deg~$\le 2$ (Thm~\ref{thm:nle8}) \\
\addlinespace[3pt]
Orders $n = 9, 10$ ($\min|e| = 3$) & Mixed-size non-mni candidates open & \textbf{None at $n = 9$; all $n = 10$ mni with unique Petersen core} (Prop~\ref{prop:n9}, Thms~\ref{thm:n10-petersen}, \ref{thm:n10-pure3}, \ref{thm:n10-1contr}) \\
\addlinespace[3pt]
Order $n = 11$ proper minors & Non-mni mixed-size candidates open & \textbf{All 4 patterns excluded} (Secs.~\ref{sec:pat12}--\ref{sec:pat3}) $\Rightarrow$ every $n = 11$ example is mni \\
\addlinespace[3pt]
Order $n = 11$ full edge families & 4 square cores catalogued~\cite{LutolfMargot1998,MayhewPivottoRoyle2019}; $C_{11}^4$ mni~\cite{CornuejolsNovick1994} & \textbf{Exact 3-rule nonsquare characterization} (sizes $4, 5, 6$), direct $b(C_{11}^4)$ proof, \& multigraph incidence view (Sec.~\ref{sec:order11}) \\
\bottomrule
\end{tabular}
\caption{Summary of advances on Ding's (1993) clutter conjecture at $r = 3$ ($\min|e| \ge 3$, without assuming $2$-idealness; Theorems~\ref{thm:main-n11} and~\ref{thm:order11-param} are completely computer-free, while the explicit $4$-core list in Theorem~\ref{thm:four-cores}(1) relies on~\cite{LutolfMargot1998,MayhewPivottoRoyle2019}; width $2$ remains open).}
\label{tab:summary}
\end{table}

\paragraph{Organization.}
Section~\ref{sec:prelim} sets up blocking duality, proves the weighted threshold theorem (Theorem~\ref{thm:threshold}), and builds a self-contained $b(C_7)$ projection toolkit (including the $r = 3$ common-apex exclusion and the core-lift support bound). Section~\ref{sec:nle10} closes all orders $n \le 10$ and classifies the Petersen core at $n = 10$. Section~\ref{sec:pat12} eliminates Patterns~I and~II at $n = 11$. Sections~\ref{sec:pat4} and~\ref{sec:pat3} eliminate Patterns~IV and~III completely, completing Theorem~\ref{thm:main-n11}. Section~\ref{sec:order11} proves Theorem~\ref{thm:main-param} (the four cores, $b(C_{11}^4)$, three-rule completion criterion, and colored-multigraph core decomposition). Section~\ref{sec:discussion} discusses open problems starting at $n = 12$ and $\min|e| = 2$.

\section{Preliminaries, Weighted Thresholds, and the \texorpdfstring{$b(C_7)$}{b(C7)} Toolkit}
\label{sec:prelim}

For a clutter $\cN = (V, E)$, let $Q(\cN) := \{x \in \bR_{\ge 0}^V : x(e) \ge 1 \text{ for all } e \in E\}$ be its fractional covering polyhedron, and let $Q_{\mathrm{int}}(\cN) := \mathrm{conv}\{\bone_B : B \in b(\cN)\} + \bR_{\ge 0}^V$ be its integer covering dominant, where $\bone_S \in \{0, 1\}^V$ denotes the indicator vector of $S \subseteq V$ and $\bone_v := \bone_{\{v\}}$ denotes the standard basis vector of a vertex $v \in V$. For a subset $S \subseteq V$, we write $\cN[S] := \cN \setminus (V \setminus S)$ for the deletion minor induced on $S$. Write $\cN_r := \{e \in E : |e| = r\}$ for the sub-clutter of $r$-edges, and recall that $\Gamma(\cN)$ is the minimum-triple pair shadow on $V$ joining $u, v$ whenever $\{u, v\} \subset e$ for some $e \in \cN_3$. We abbreviate sets such as $\{0, 1, 2\}$ to $012$ inside dense $C_7$ and $C_9$ calculations where unambiguous, and always take cycle indices modulo $7$ (on $W = \bZ_7$) or modulo $9$ (on $\bZ_9$).

\begin{lemma}[Polyhedral characterization and minor monotonicity]
\label{lem:poly}
Let $\cN = (V, E)$ be a clutter and $r \ge 1$ an integer.
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item $\cN$ is $r$-ideal if and only if for every $r$-cover $y \in \bZ_{\ge 0}^V$, the vector $\frac{1}{r}y$ lies in $Q_{\mathrm{int}}(\cN)$—equivalently, there is a probability distribution (random transversal) $T \in b(\cN)$ with $\Prb[v \in T] \le y_v/r$ for all $v \in V$, or equivalently $z^T y \ge r$ for every $z \in Q(b(\cN))$.
\item $r$-idealness is minor-closed and monotone downward: if $\cN$ is $r$-ideal, then $\cN$ is $t$-ideal for every $1 \le t \le r$.
\item If $y \in \bZ_{\ge 0}^V$ is an $r$-cover of $\cN$ with $y_v = 0$ and $\cN / v$ is $r$-ideal, then $\frac{1}{r}y \in Q_{\mathrm{int}}(\cN)$ (any transversal of $\cN / v$ is a transversal of $\cN$ avoiding $v$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By blocking duality~\cite{Cornuejols2001}, $Q_{\mathrm{int}}(\cN) = \{x \in \bR_{\ge 0}^V : z^T x \ge 1 \text{ for all } z \in Q(b(\cN))\}$, and $\tau_r^{(w)}(\cN) = r\tau^{(w)}(\cN)$ for all $w \in \bZ_{\ge 0}^V$ holds if and only if $w^T (\frac{1}{r}y) \ge \min_{B \in b(\cN)} w^T \bone_B$ for all $w \ge 0$ and all $r$-covers $y$, which by Farkas' lemma is $\frac{1}{r}y \in Q_{\mathrm{int}}(\cN)$.
(2) Setting $w_v = 0$ (deletion $\cN \setminus v$, allowing $y_v = r$ at zero cost) or $w_v$ sufficiently large (contraction $\cN / v$, forcing $y_v = 0$) shows minor-closure. If $\cN$ is $r$-ideal and $y$ is a $t$-cover ($1 \le t < r$), adding $r - t$ copies of a minimum $w$-weight transversal gives an $r$-cover of weight $\tau_r^{(w)} \le w^T y + (r - t)\tau^{(w)}$, so $w^T y \ge t\tau^{(w)}$.
(3) Restricting $y$ to $V \setminus \{v\}$ yields an $r$-cover of $\cN / v$, whose packing lifts with zero weight on $v$.
\end{proof}

An \emph{$r$-packing} of an integral $r$-cover $y$ of a clutter $\cM$ is a probability distribution (random transversal) $T \in b(\cM)$ with $\Prb[v \in T] \le y_v/r$ for all $v \in V(\cM)$ (guaranteed to exist by Lemma~\ref{lem:poly}(1) whenever $\cM$ is $r$-ideal). Throughout, in any $3$-packing of an integral $3$-cover $y$ on a $3$-ideal proper minor, we often work with \emph{scaled mass} $3\Prb[\cdot] \in [0, 3]$, so each unit-capacity vertex ($y_v = 1$) has scaled marginal at most $1$ and each tight edge ($y(e) = 3$) is hit exactly once almost surely (with its vertices saturating their capacities); we write $E_v := \{v \in T\}$ for the event that vertex $v$ is selected in the random transversal $T$. For example, if a $3$-edge $\{u, v, w\}$ has unit capacities $y_u = y_v = y_w = 1$, then $1 \le \E[|T \cap \{u, v, w\}|] \le \frac{1}{3} + \frac{1}{3} + \frac{1}{3} = 1$, forcing $E_u, E_v, E_w$ to be three pairwise disjoint probability-$1/3$ events partitioning the sample space. Whenever a vertex has deficient marginal in an all-ones $3$-packing of a deletion $\cN \setminus x$, we may add it to supported transversals omitting it until its marginal reaches $1/3$: such a vertex lies in no surviving $3$-edge, so augmentation preserves exactness on all surviving $3$-edges and the transversal property (yielding a random transversal, not necessarily inclusion-minimal). When a set $T$ is a transversal of $\cN / v$, it already covers $\cN$; when $T$ is a transversal of $\cN \setminus p$, adjoining $p$ yields a \emph{global transversal} $T \cup \{p\}$ of $\cN$ (hitting edges of all sizes).

\begin{theorem}[Weighted threshold of mni clutters, $\min|e| \le 3$ ceiling, and automatic $2$-idealness]
\label{thm:threshold}
\leavevmode
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item Let $\cM$ be a nondegenerate minimally non-ideal clutter of minimum edge size $r_0 \ge 2$ and minimum cover size $s_0 \ge 2$. Then $\cM$ is $t$-ideal for every $1 \le t < r_0$ and fails $t$-idealness for every $t \ge r_0$. Every degenerate projective plane $J_k$ ($k \ge 2$) fails $t$-idealness for all $t \ge 2$.
\item If every proper contraction $\cN / v$ of a clutter $\cN = (V, E)$ is $t$-ideal and $\min_{e \in E} |e| \ge t + 1$, then $\cN$ is $t$-ideal. In particular, no minor-minimal non-$3$-ideal clutter (of any order $n$) has minimum edge size at least $4$, and every minor-minimal non-$3$-ideal clutter with $\min_{e \in E} |e| = 3$ is automatically $2$-ideal.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Lehman's theorem~\cite{Lehman1979,Lehman1990}, $\cM$ and $b(\cM)$ have square $m \times m$ regular cores $A, B$ with line sums $r_0, s_0$ and $A B^T = J + dI$, where $1 \le d = r_0 s_0 - m \le \min(r_0, s_0) - 1$; every proper minor of $\cM$ is ideal, and the unique fractional vertex of $Q(b(\cM))$ is $\frac{1}{s_0}\bone$. For any integer $t$-cover $y$ of $\cM$: if $y_v = 0$ for some $v$, Lemma~\ref{lem:poly}(3) packs $y$ via ideal $\cM / v$. If $y \ge \bone$, every integral vertex of $Q(b(\cM))$ gives cost at least $t$, while $\frac{1}{s_0}\bone^T y \ge \frac{m}{s_0} = \frac{r_0 s_0 - d}{s_0} > r_0 - 1$. Hence for $t < r_0$ we have $z^T y \ge t$ for all $z \in Q(b(\cM))$, so $\cM$ is $t$-ideal. At $t = r_0$, $y = \bone$ is an $r_0$-cover with $\frac{1}{s_0}\bone^T \bone = \frac{m}{s_0} < r_0$, so $\cM$ fails $r_0$-idealness; for $t > r_0$, adding $t - r_0$ copies of a minimum transversal to $\bone$ gives a $t$-cover of cost $m + (t - r_0)s_0 < t s_0$ under $\bone$, failing $t$-idealness. For $J_k$ ($k \ge 2$) with center $0$ and leaves $L$, the vector $z$ with $z_0 = \frac{k-1}{k}$ and $z_\ell = \frac{1}{k}$ ($\ell \in L$) lies in $Q(b(J_k)) = Q(J_k)$ and gives $z^T \bone = 2 - \frac{1}{k} < 2$; adding $t - 2$ copies of a spoke $\{0, \ell\}$ gives failure at all $t \ge 2$.

(2) Let $y \in \bZ_{\ge 0}^V$ be any integer $t$-cover of $\cN$. If $y_v = 0$ for some $v \in V$, then $\frac{1}{t}y \in Q_{\mathrm{int}}(\cN)$ by Lemma~\ref{lem:poly}(3) on $t$-ideal $\cN / v$. Otherwise $y \ge \bone_V$: fix any $v \in V$. Since $\min_{e \in E} |e| \ge t + 1$, every edge of $\cN / v$ has size at least $t$, so $\bone_{V \setminus \{v\}}$ is a $t$-cover of $t$-ideal $\cN / v$. By Lemma~\ref{lem:poly}(3), $\frac{1}{t}\bone_{V \setminus \{v\}} \in Q_{\mathrm{int}}(\cN)$, hence $\frac{1}{t}y \in Q_{\mathrm{int}}(\cN)$ by domination. Thus $\cN$ is $t$-ideal. For a minor-minimal non-$3$-ideal clutter $\cN$, every proper contraction $\cN / v$ is $3$-ideal (hence $2$-ideal by Lemma~\ref{lem:poly}(2)): taking $t = 3$ rules out $\min_{e \in E} |e| \ge 4$, and taking $t = 2$ shows that $\min_{e \in E} |e| = 3$ automatically implies $2$-idealness.
\end{proof}

\begin{remark}[Minimality is essential in Theorem~\ref{thm:threshold}(2)]
If minor-minimality is dropped, $2$-ideal, non-$3$-ideal clutters of minimum edge size $4$ do exist: take the $10$-vertex mni clutter of triangles of $K_5$~\cite{LutolfMargot1998} and adjoin a new cone vertex $v_0$ to every triangle. The resulting $11$-vertex clutter has minimum edge size $4$, fails $3$-idealness upon contracting $v_0$, and remains $2$-ideal (capacity $0$ at $v_0$ packs in the base; capacity $\ge 2$ uses $\{v_0\}$; capacity $1$ leaves a $1$-cover of the base whose support plus $\{v_0\}$ gives two covers).
\end{remark}

\begin{lemma}[Basic minor-minimal non-$3$-ideal toolkit]
\label{lem:basic}
Let $\cN = (V, E)$ be a minor-minimal non-$3$-ideal clutter with $\min_{e \in E} |e| = 3$. Then:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(Unit-vector obstruction and minimum-edge coverage.)} There exists $z^* \in Q(b(\cN))$ with $z^*(V) = 3 - \delta < 3$ ($\delta > 0$). In particular, $\bone_V$ cannot be packed into three transversals of $\cN$, every vertex $v \in V$ belongs to a $3$-edge of $\cN$, and no two vertices $u \neq v$ appear in the exact same set of $3$-edges of $\cN$ (no identical minimum-edge columns / no twins).
\item \textnormal{(Link-cover floor.)} For any $v \in V$ and any transversal $C \subseteq V \setminus \{v\}$ of the link $\{h \setminus \{v\} : v \in h \in \cN_3\}$, we have $z^*(C) \ge z^*_v + \delta$.
\item \textnormal{(Complement non-$2$-cover obstruction.)} For every transversal $B \in b(\cN)$, the complement vector $\bone_{V \setminus B}$ is \emph{not} a $2$-cover of $\cN$: there exists an edge $e \in E(\cN)$ with $|e \setminus B| \le 1$. In particular, every global $2$-element transversal $\{x, y\}$ of $\cN$ is contained in a $3$-edge of $\cN$.
\item \textnormal{(Common-apex exclusion at $r = 3$.)} $\tau(\cN_3) \ge 2$: no single vertex hits every $3$-edge of $\cN$.
\item \textnormal{(Core-lift support bound.)} Suppose $D \subset V$ hits every $3$-edge of $\cN$, $a \in D$, and $V_a \subseteq V \setminus D$ is the set of vertices outside $D$ belonging to an $a$-private $3$-edge (a $3$-edge meeting $D$ only at $a$). Then every $D$-free edge $\tilde{e} \in E(\cN \setminus D)$ satisfies $|\tilde{e} \setminus V_a| \ge 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\cN$ is non-$3$-ideal, there exist $z^* \in Q(b(\cN))$ and a $3$-cover $y^*$ with $(z^*)^T y^* < 3$. By Lemma~\ref{lem:poly}(3), $y^* \ge \bone_V$, so $z^*(V) \le (z^*)^T y^* < 3$; setting $\delta := 3 - z^*(V) > 0$ gives $z^*(V) = 3 - \delta$. If $v \in V$ lay in no $3$-edge, then $\bone_{V \setminus \{v\}}$ would be a $3$-cover of proper $3$-ideal $\cN / v$, contradicting $z^*(V \setminus \{v\}) < 3$. If $u \neq v$ belonged to the same $3$-edges, then $\bone_{V \setminus \{u\}} + \bone_v$ is a $3$-cover of $\cN / u$ and $\bone_{V \setminus \{v\}} + \bone_u$ is a $3$-cover of $\cN / v$ (larger edges retain $\ge 3$ sites); averaging their proper-minor packings packs $\bone_V$ on $\cN$, contradicting $z^*(V) < 3$.

(2) The vector $y := \bone_{V \setminus \{v\}} + \bone_C$ is a $3$-cover of proper $3$-ideal $\cN / v$ (every $3$-edge through $v$ meets $C$; all other edges retain $\ge 3$ vertices), so $3 \le z^*(V) - z^*_v + z^*(C) = 3 - \delta - z^*_v + z^*(C)$.

(3) Since $B \neq \emptyset$, if $\bone_{V \setminus B}$ were a $2$-cover of $\cN$, it would be a $2$-cover of the proper $3$-ideal (hence $2$-ideal by Lemma~\ref{lem:poly}(2)) contraction $\cN / B$, giving $z^*(V \setminus B) \ge 2$. Since $B \in b(\cN)$ has $z^*(B) \ge 1$, this yields $z^*(V) \ge 3$, contradicting~(1). If $\{x, y\}$ is a global transversal lying in no $3$-edge, every edge has at least $2$ vertices outside $\{x, y\}$, contradicting this assertion.

(4) Suppose for contradiction every $3$-edge contains a common apex $d_0 \in V$. Set $W := V \setminus \{d_0\}$, $\cH := \{h \setminus \{d_0\} : h \in \cN_3\}$, and $\cN_0 := \cN \setminus d_0$; for each $v \in W$, write $\cH(v) := \{f \in \cH : v \in f\}$ for the set of $2$-edges of $\cH$ incident to $v$. Since $\bone_W$ is a $2$-cover of proper $2$-ideal $\cN / d_0$, we have $z^*(W) \ge 2$, hence $z^*_{d_0} \le 1 - \delta < 1$ and $\cN_0 \neq \emptyset$. Moreover, by~(2) applied at $w \in W$ with $C = \{d_0\}$ and at $d_0$, we have $\max_{w \in W} z^*_w < z^*_{d_0} < z^*(C)$ for every cover $C$ of $\cH$, so $\tau(\cH) \ge 2$. By Lemma~\ref{lem:poly}(1) on $\cN / d_0$, write $\frac{1}{2}\bone_W \ge \sum_{B \in \cB} \lambda_B \bone_B$ ($\lambda_B > 0$, $\sum \lambda_B = 1$, $\cB \subseteq b(\cN / d_0)$). For each $f \in \cH$, summing $1 \le |B \cap f|$ against $\lambda_B$ gives equality: $|B \cap f| = 1$ for all $B \in \cB$ and $\sum_{B \ni w} \lambda_B = \frac{1}{2}$ for all $w \in W$. By~(3), for each $B \in \cB$ some edge $F \in E(\cN)$ has $|F \setminus B| \le 1$; no $3$-edge satisfies this (since $|F \cap B| = 1$), so $|F| \ge 4$ and $|B| \ge 3$.

Put $U_1 := \bigcap_{e \in \cN_0} e$ and $X := W \setminus U_1$. For any $u \in X$, pick $e^* \in \cN_0$ avoiding $u$. In an all-ones $3$-packing of proper $3$-ideal $\cN \setminus u$, at least one $3$-edge survives (since $\tau(\cH) \ge 2$), so $\Prb[d_0 \in T] = \frac{1}{3} > 0$. On $\{d_0 \in T\}$, $T$ hits $e^*$ at some $w \in W \setminus \{u\}$ belonging to no surviving $3$-edge of $\cN \setminus u$; since $w$ lies in at least one $3$-edge of $\cN$ by~(1), its sole $3$-edge is $\{d_0, u, w\}$, i.e., $\cH(w) = \{\{u, w\}\}$ ($w$ has degree $1$ in $\cH$ with unique neighbor $u$). By~(2) at $w$ with $C = \{u\}$, $z^*_w \le z^*_u - \delta < z^*_u$. Necessarily $w \in U_1$: if $w \in X$, applying the same step at $w$ would produce a degree-$1$ neighbor $w'$ of $w$ in $\cH$ with $z^*_{w'} < z^*_w$, yet $\cH(w) = \{\{u, w\}\}$ forces $w' = u$, contradicting $z^*_u > z^*_w > z^*_{w'}$. Setting $\phi(u) := w \in U_1$, the map $u \mapsto \phi(u)$ is injective on $X$ because $u$ is the unique neighbor of $\phi(u)$ in $\cH$. For any $B \in \cB$, exact transversality $|B \cap \{u, \phi(u)\}| = 1$ sends $B \setminus U_1$ injectively into $U_1 \setminus B$, giving $|B| \le |U_1|$. On the other hand, for each $B \in \cB$, if $|e \cap B| \ge 2$ for every $e \in \cN_0$, then $\cN / (W \setminus B)$ is a proper minor containing a $J_k$ minor ($k \ge 2$, using an inclusion-minimal member of $\{e \cap B : e \in \cN_0\}$ and pairs $\{d_0, b\}$), contradicting Theorem~\ref{thm:threshold}(1). Hence some $e_B \in \cN_0$ has $|e_B \cap B| = 1$, forcing $|B \cap U_1| \le 1$. Summing against $\lambda_B$ gives $\frac{1}{2}|U_1| = \sum_{B \in \cB} \lambda_B |B \cap U_1| \le 1$, so $3 \le |B| \le |U_1| \le 2$, a contradiction.

(5) Suppose $|\tilde{e} \setminus V_a| \le 1$. If $\tilde{e} \subseteq V_a$, consider proper $3$-ideal $\cN' := \cN \setminus (D \setminus \{a\})$; if $\tilde{e} \setminus V_a = \{w\}$, consider proper $3$-ideal $\cN' := (\cN \setminus (D \setminus \{a\})) / w$. Because $D$ hits every $3$-edge of $\cN$ and $w \notin V_a$, every edge of $\cN \setminus (D \setminus \{a\})$ containing $w$ either avoids $D$ or meets $D$ only at $a$, cannot be an $a$-private $3$-edge, and therefore has size at least $4$, retaining size at least $3$ in $\cN'$; every $a$-private $3$-edge avoids $w$ and stays tight of size $3$. Thus $\bone$ is a $3$-cover of $\cN'$. If $V_a \neq \emptyset$, in any all-ones $3$-packing of $\cN'$, the event $\{a \in T\}$ has probability $1/3$ and excludes all of $V_a$, missing $\tilde{e} \setminus \{w\} \subseteq V_a$, a contradiction. (If $V_a = \emptyset$, then $|\tilde{e}| \ge 4$ already gives $|\tilde{e} \setminus V_a| \ge 4$.)
\end{proof}

\begin{proposition}[Proper-mni-minor floor and four-pattern taxonomy]
\label{prop:taxonomy}
Let $\cN = (V, E)$ be a minor-minimal non-$3$-ideal clutter on $n$ vertices with $\min_{e \in E} |e| = 3$. Suppose $\cN$ is \emph{not} minimally non-ideal, and let $\cM = (\cN \setminus D) / C$ be a proper minimally non-ideal minor on $m = n - |D| - |C|$ vertices.
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item $\cM$ is nondegenerate with minimum edge size $r_0 \ge 4$, covering number $s_0 \ge 2$, and $m = r_0 s_0 - d \ge (r_0 - 1)s_0 + 1 \ge 7$. Every $3$-edge of $\cN$ meets $D$, so $|D| \ge \tau(\cN_3) \ge 2$ and
\[
n \;\ge\; m + |D| \;\ge\; 7 + \tau(\cN_3) \;\ge\; 9.
\]
\item Whenever $m = 7$, necessarily $(r_0, s_0, d) = (4, 2, 1)$ and $\cM \cong b(C_7)$; in particular, every transversal of $b(C_7)$ contains a $C_7$-edge. Whenever $m = 9$, necessarily $(r_0, s_0, d) = (5, 2, 1)$ and the $2$-element transversals of $\cM$ form a $9$-cycle $C_9$ (so $\cM \subseteq b(C_9)$ contains all nine $5$-element minimum vertex covers of $C_9$—the complements of independent $4$-sets of $C_9$, isomorphic to the consecutive circulant $C_9^5$ of Section~\ref{sec:order11} via $k \mapsto 2k \bmod 9$).
\item At $n = 9$, necessarily $(|D|, |C|) = (2, 0)$ with $\cM \cong b(C_7)$. At $n = 10$, $\cM \cong b(C_7)$ with $(|D|, |C|) \in \{(3, 0), (2, 1)\}$. At $n = 11$, $(m, |D|, |C|)$ lies in exactly one of four patterns:
\begin{itemize}[leftmargin=*,nosep]
\item \textbf{Pattern I:} $m = 9$, $(|D|, |C|) = (2, 0)$, $\cM$ a $(9, 5, 2, 1)$ $C_9$-core;
\item \textbf{Pattern II:} $m = 7$, $(|D|, |C|) = (4, 0)$, $\cM \cong b(C_7)$;
\item \textbf{Pattern III:} $m = 7$, $(|D|, |C|) = (3, 1)$, $\cM \cong b(C_7)$;
\item \textbf{Pattern IV:} $m = 7$, $(|D|, |C|) = (2, 2)$, $\cM \cong b(C_7)$.
\end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $\cM$ is a proper minor of $\cN$, it is $3$-ideal (hence $2$-ideal). By Theorem~\ref{thm:threshold}(1), $\cM \neq J_k$ and $r_0 \ge 4$. Lehman's identity $1 \le d = r_0 s_0 - m \le \min(r_0, s_0) - 1$ gives $m \ge (r_0 - 1)s_0 + 1 \ge 7$. Any $3$-edge avoiding $D$ would project to an edge of size $\le 3$ in $\cM$, impossible since $r_0 \ge 4$; hence $D$ covers $\cN_3$, and Lemma~\ref{lem:basic}(4) yields $|D| \ge \tau(\cN_3) \ge 2$.

(2) For $m \in \{7, 9\}$ and $r_0 \ge 4$, $(r_0 - 1)s_0 + 1 \le 9$ forces $s_0 = 2$ (as $s_0 \ge 3 \implies m \ge 10$), so $d = 1$ and $m = 2r_0 - 1$, giving $(7, 4, 2, 1)$ or $(9, 5, 2, 1)$. The $2$-element minimum transversals form a $2$-regular simple graph on $m$ vertices whose incidence matrix is nonsingular, so every component is an odd cycle. Each matched core edge $A_i$ hits its matched $B_i$ twice and every other cycle edge once, which forces an alternating $2$-coloring on any other odd component—impossible. Thus the $2$-transversals form a single odd cycle $C_m$. At $m = 7$, every maximal independent set of $C_7$ has size $3$ (two closed neighborhoods cover at most $6$ vertices, and $4$ independent vertices need at least $8$), so the $7$ complements of independent triples are the unique minimum vertex covers, hence $b(\cM) = C_7$ and $\cM = b(C_7)$; every transversal of $b(C_7)$ contains a $C_7$-edge. At $m = 9$, the nine $5$-element core edges are the complements of the nine independent $4$-sets of $C_9$ (the images of the consecutive $5$-intervals of $C_9^5$ under $k \mapsto 2k \bmod 9$); since every edge of $\cM$ is a vertex cover of $C_9$ containing no core $5$-edge, and every independent set of size at most $2$ in $C_9$ extends to an independent $4$-set, every edge of $\cM$ is a minimal vertex cover of $C_9$, forcing $\cM \subseteq b(C_9)$.

(3) Immediate from $n = m + |D| + |C|$, $|D| \ge 2$, and $m \in \{7, 9\}$ for $m \le 9$ ($m = 8$ has no solution to $(r_0 - 1)s_0 + 1 \le 8$ with $r_0 \ge 4, s_0 \ge 2$, since $s_0 = 2$ forces odd $m = 2r_0 - 1$).
\end{proof}

\begin{lemma}[Global pair-shadow deletion count and $K_4$-free shadow for $n \ge 11$]
\label{lem:del-count}
Let $\cN = (V, E)$ be a minor-minimal non-$3$-ideal clutter on $n$ vertices with $\min_{e \in E} |e| = 3$, and let $\Gamma = \Gamma(\cN)$ be its minimum-triple pair shadow.
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item For any $S \subseteq V$ of size $k = |S|$, let $d(S)$ count pairs in $S$ lying in no $3$-edge and $p(S)$ count pairs in $S$ lying in exactly one $3$-edge. Then
\begin{equation}
\label{eq:del-count}
(n - 2)d(S) + p(S) \;\ge\; (n - 1)k - 3n.
\end{equation}
\item Consequently, $\Gamma$ has no $K_5$ for $n \ge 8$, and $\Gamma$ is \textbf{$K_4$-free} for all $n \ge 11$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For each $x \in V$, take an augmented all-ones $3$-packing $T$ on proper $3$-ideal $\cN \setminus x$ (every $v \neq x$ has marginal $1/3$ and every surviving $3$-edge is hit once). If $y, z \in T$ lie in a $3$-edge of $\cN$, that $3$-edge must contain $x$; hence a pair in $\ge 2$ triples never co-occurs in $T$, a pair in $1$ triple co-occurs only at $x$ equal to its unique third vertex (with probability $\le 1/3$), and an uncovered pair co-occurs at most at the $n - 2$ deletions outside it (probability $\le 1/3$ each). On the other hand, $J := |T \cap S|$ satisfies $\binom{J}{2} \ge J - 1$ pointwise and $\E[J] = (k - \bone[x \in S])/3$. Summing $\E[\binom{J}{2}] \ge \E[J] - 1$ over all $x \in V$ and multiplying by $3$ gives~\eqref{eq:del-count}.

(2) For a clique $S$ of size $k$, $d(S) = 0$ and $p(S) \le \binom{k}{2}$, so~\eqref{eq:del-count} gives $n(k - 3) \le k + \binom{k}{2}$. At $k = 5$ this gives $2n \le 15$ ($n \le 7$); at $k = 4$ this gives $n \le 10$ (directly for $n \ge 11$: the $6$ witnessing $3$-edges of a $K_4$ use at most $10 < n$ vertices, so deleting an exterior $x$ leaves all $6$ triples tight, forcing $4$ disjoint events of probability $1/3$).
\end{proof}

We now assemble the self-contained $b(C_7)$ projection toolkit used throughout Sections~\ref{sec:nle10}--\ref{sec:pat3}. Whenever $\cM = (\cN \setminus D) / C \cong b(C_7)$ on $W = \bZ_7$, for each $w \in W$ let $L(w)$ denote the unique $3$-edge perfect matching of the $6$-vertex path $C_7 - w$. Every $b(C_7)$-edge $f$ has a $D$-free lift $\tilde{f} \in E(\cN \setminus D)$ with $f \subseteq \tilde{f} \subseteq f \cup C$.

\begin{lemma}[$b(C_7)$ projection toolkit]
\label{lem:c7-toolkit}
Let $\cN = (V, E)$ be a minor-minimal non-$3$-ideal clutter with $\min_{e \in E} |e| = 3$ and proper minor $\cM = (\cN \setminus D) / C \cong b(C_7)$ on $W = \bZ_7$ ($|D| \ge 2$). Fix a root $i \in D$ and consider the proper $3$-ideal one-root projection $\cK_i := (\cN \setminus (D \setminus \{i\})) / C$ on $\{i\} \cup W$. Call a $C_7$-edge $e$ \emph{$i$-good} if $e$ hits the $W$-part of every $i$-only edge of $\cK_i$ (of any size), and let $P_i \subseteq E(C_7)$ be the set of $i$-good edges.
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(Odd-cycle label principle.)} On any proper $3$-ideal minor $\cK' = (\cN \setminus D') / C$ ($D' \subseteq D$) with $W$-capacities given by the sum of three $C_7$-edge indicators (repeats allowed) and root capacities making $y$ a $3$-cover, every draw $T$ satisfies $T \cap W \in E(C_7)$ with scaled multiplicities equal to the three prescribed $C_7$-edges. In particular, on $\cK'/w$ with unit capacities on $W \setminus \{w\}$, $T \cap (W \setminus \{w\})$ is uniform ($1/3$ each) on $L(w)$.
\item \textnormal{(Unanchored one-root test.)} If $\cK_i$ has no singleton $\{i\}$ and no projected $2$-edge $\{i, u\}$, then $|P_i| \ge 4$, and $\cK_i$ has \emph{at most one} projected $i$-private $3$-edge $\{i\} \cup Q_i$, where $Q_i \subset W$ is a nonadjacent pair in $C_7$ and $P_i$ consists of the $4$ cycle edges incident to $Q_i$ (if $Q_i \neq \emptyset$).
\item \textnormal{(Anchored one-root test.)} If $\cK_i$ has no singleton $\{i\}$ but has a projected $2$-edge $\{i, u\}$, then this \emph{anchor} $u \in W$ is unique, $P_i = \{\{u - 1, u\}, \{u, u + 1\}\}$, and every projected $i$-private edge avoiding $u$ contains both $u - 1$ and $u + 1$ (in particular, any $i$-private $W$-pair avoiding $u$ is $\{u - 1, u + 1\}$).
\item \textnormal{(Canonical anchored transversals.)} If every root $i \in D$ is anchored at $u_i \in W$ in $\cK_i$ (no singleton roots), then for every $e \in E(C_7)$, the set $e \cup \{i \in D : u_i \notin e\}$ is a global transversal of $\cN$.
\item \textnormal{(Two-root $e, f, f$ test.)} On a proper two-root projection $\cK_{ij} := (\cN \setminus (D \setminus \{i, j\})) / C$ with no singleton roots, if $e \in P_i \cap P_j$ is common-good and $f \in E(C_7) \setminus (P_i \cup P_j)$ is common-bad, then $e$ is a global transversal of $\cK_{ij}$ (so $\{i, j\} \notin E(\cK_{ij})$ and every projected $\{i, j\}$-triple $\{i, j, w\}$ has $w \in e$). In particular, if $\{i, j\} \in E(\cK_{ij})$ and both $i, j$ have nonadjacent projected private pairs $Q_i, Q_j$, then $Q_i \cap Q_j = \emptyset$ and $Q_i \cup Q_j$ is a $4$-vertex cover of $C_7$.
\item \textnormal{(Two-root pure-pair containment and midpoint law.)} Suppose the proper two-root projection $\cK_{ij}$ has $\min_{h \in E(\cK_{ij})} |h| \ge 3$ (no singletons, no anchors, no $\{i, j\}$-edge), with projected private pairs $Q_i, Q_j$ (possibly empty) and projected joint triple sites $H'_{ij} := \{w \in W : \{i, j, w\} \in E(\cK_{ij})\}$. Then:
\begin{enumerate}[label=\textnormal{(\alph*)},leftmargin=*,nosep]
\item $|H'_{ij}| \le 2$, and if $|H'_{ij}| = 2$ then $H'_{ij} \in E(C_7)$;
\item if $Q_i, Q_j \neq \emptyset$, then $H'_{ij} \subseteq Q_i \cup Q_j$, and whenever $f \in E(C_7)$ misses $Q_i \cup Q_j$, $H'_{ij} \subseteq \bigcap\{e \in E(C_7) : e \cap Q_i \neq \emptyset,\, e \cap Q_j \neq \emptyset\}$ (in particular $Q_i \cap Q_j = \{x\} \implies H'_{ij} \subseteq \{x\}$); moreover, any $e \in E(C_7)$ meeting both $Q_i$ and $Q_j$ is a global transversal of $\cK_{ij}$;
\item if $Q_i \neq \emptyset$ and $Q_j = \emptyset$, then any $w \in H'_{ij} \setminus Q_i$ satisfies $Q_i = \{w - 1, w + 1\}$ (unique exterior midpoint), and both cycle edges $\{w - 1, w\}, \{w, w + 1\}$ are global transversals of $\cK_{ij}$;
\item if $Q_i = Q_j = \emptyset$, then $|H'_{ij}| \le 1$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Every $T$ in the $3$-packing contains a $C_7$-edge on $W$, and the total $W$-capacity is $6$, forcing $|T \cap W| = 2$ almost surely and saturating all $W$-marginals. Since the vertex-edge incidence matrix of the odd cycle $C_7$ is nonsingular ($\det = \pm 2$), the scaled edge multiplicities are uniquely forced to equal the three prescribed edges; for unit capacities on $W \setminus \{w\}$, the unique solution is $L(w)$ with mass $1/3$ each.

(2) Let $U \subseteq W$ be the union of all $W$-pairs of projected $i$-private $3$-edges. On $\cK_i / w$, set $y = \bone_{W \setminus \{w\}} + (1 + \bone[w \in U]) \bone_i$; this is a $3$-cover of $\cK_i / w$, and $i$ is forced on every bad edge in $L(w)$, so $|L(w) \cap P_i| \ge 2 - \bone[w \in U]$. Summing over $w \in W$ (each $C_7$-edge lies in $3$ matchings) gives $3|P_i| \ge 14 - |U|$. Since $|L(w) \cap P_i| \ge 1$ for all $w$, $|P_i| \ge 3$. If $|P_i| = 3$, then $|U| \ge 5$, yet every $i$-private $W$-pair must cover the $3$-edge graph $P_i$: $3$ disjoint edges have no $2$-cover, a $3$-edge path has only $4$ vertices, and $P_2 \sqcup K_2$ admits $2$-covers only from its center and the $K_2$ (at most $4$ vertices), giving $|U| \le 4$, contradiction. Thus $|P_i| \ge 4$. Each $i$-private $W$-pair meets all $\ge 4$ edges of $P_i$; an adjacent pair meets only $3$ cycle edges, while a nonadjacent pair meets $4$ edges. Two distinct nonadjacent pairs cannot share all $4$ incident edges (sharing a vertex leaves at most $3$ common edges; disjoint pairs meeting $4$ edges form a $C_4$ in $C_7$). Hence $Q_i$ is unique and $P_i$ is its $4$ incident edges.

(3) Let $A \subseteq W$ be the set of vertices $u$ with $\{i, u\} \in E(\cK_i)$. On $\cK_i$, the vector $y := 2\bone_W + \bone_i$ is a $3$-cover (every $b(C_7)$-edge gets $8$; every $i$-edge gets $\ge 1 + 2 = 3$). On the event $\{i \in T\}$ (probability $1/3$, by tightness on any $\{i, u\}$), $T \cap A = \emptyset$ while $T \cap W$ hits $b(C_7)$ and therefore contains a $C_7$-edge, forcing $|A| \le 5$. For each $w \in W \setminus A$, $y := \bone_{W \setminus \{w\}} + 2\bone_i$ is a $3$-cover of $\cK_i / w$, so at least one edge of $L(w)$ is $i$-good and must contain all of $A$. Thus $|A| \le 2$; if $|A| = 2$, at most one cycle edge contains $A$, which lies in only $3$ matchings $L(w)$, failing the $\ge 5$ required holes $w \in W \setminus A$. Hence $A = \{u\}$, and the $6$ holes $w \neq u$ force both incident edges $\{u - 1, u\}, \{u, u + 1\}$ into $P_i$. Any $i$-private edge avoiding $u$ must hit both edges of $P_i$, hence contains $\{u - 1, u + 1\}$.

(4) Fix $p \in W$ whose matching $L(p)$ contains $e$. On $(\cN / C) / p$, give $W \setminus \{p\}$ capacity $1$ and each root $i \in D$ capacity $2 + \bone[u_i = p]$. Every $i$-private projection gets $\ge 3$ (compensating $\{i, p\}$ when $u_i = p$), every multi-root edge gets $\ge 4$, and every core edge retains $\ge 3$ sites. By~(1), on $L(p)$ each root $i$ is forced on the exact $2 + \bone[u_i = p]$ edges of $L(p)$ avoiding $u_i$; reading the draw on $e$ yields $e \cup \{i \in D : u_i \notin e\} \in b((\cN / C)/p) \subseteq b(\cN)$.

(5) Prescribe $W$-capacities $\bone_e + 2\bone_f$ and capacity $2$ at both $i, j$ on $\cK_{ij}$: every core edge gets $\ge 3$, every $i$- or $j$-private edge gets $\ge 2 + 1 = 3$ (via $e$), and every $\{i, j\}$-edge gets $\ge 4$. By~(1), $f$ has mass $2/3$ and forces both $i, j$, saturating their capacities; hence on $e$ (mass $1/3$), $i, j \notin T$, so $e$ hits every edge of $\cK_{ij}$. For $\{i, j\} \in E(\cK_{ij})$ with $Q_i, Q_j \neq \emptyset$, their $4$-edge good families intersect in some $e \in P_i \cap P_j$, so no $f \in E(C_7)$ can miss $Q_i \cup Q_j$; thus $Q_i \cup Q_j$ is a $4$-vertex cover of $C_7$, forcing $Q_i \cap Q_j = \emptyset$.

(6) First check that on $\cK_{ij}$ no core $4$-edge $h \in b(C_7)$ satisfies $|h \cap H'_{ij}| \ge 3$ or ($|h \cap H'_{ij}| = 2$ and $h \setminus H'_{ij} \in \{Q_i, Q_j\}$): otherwise delete $W \setminus h$ from $\cK_{ij}$ to get a proper $3$-ideal $6$-vertex minor on $\{i, j\} \cup h$; weight $w(i) = w(j) = 2$ and $w = 1$ on $h$ has sum $8 < 9$ while every transversal has weight $\ge 3$ ($i, j \in T \implies 4$; $i \in T, j \notin T$ hits $h$ or $Q_j \implies 3$; $i, j \notin T$ hits $H'_{ij} \cap h$ and $Q_i/Q_j$ if needed $\implies 3$), contradicting $3$-idealness. Thus $|H'_{ij}| \le 3$, and if $|H'_{ij}| = 3$ then $H'_{ij}$ has cyclic-gap type $(1, 1, 5)$ or $(1, 3, 3)$ (no $h \in b(C_7)$ contains $H'_{ij}$). Next, for any $p \in W \setminus (Q_i \cup Q_j \cup H'_{ij})$, the vector $\bone_{W \setminus \{p\}} + \bone_i + \bone_j$ is a $3$-cover of $\cK_{ij} / p$; since $\Prb[i \in T] + \Prb[j \in T] \le 2/3 < 1$, some edge $e^* \in L(p)$ has $i, j \notin T$ and therefore satisfies $H'_{ij} \subseteq e^*$ and hits $Q_i, Q_j$ whenever nonempty. If $|H'_{ij}| = 3$, no $2$-edge $e^*$ contains $H'_{ij}$, forcing $W = Q_i \sqcup Q_j \sqcup H'_{ij}$; both gap types $(1, 1, 5)$ ($H'_{ij} = 012$, $Q$-partition $\{35, 46\}$ killed by $0235$) and $(1, 3, 3)$ ($H'_{ij} = 014$, $\{25, 36\}$ killed by $0245$ and $\{26, 35\}$ killed by $1246$) violate the $4$-edge check above. Thus $|H'_{ij}| \le 2$. If $|H'_{ij}| = 2$ and $H'_{ij} \notin E(C_7)$, again no $e^*$ contains $H'_{ij}$, forcing $|Q_i \cup Q_j \cup H'_{ij}| = 7$, impossible since $|Q_i| + |Q_j| + |H'_{ij}| \le 6$; this proves~(a).

For~(b): if $f \in E(C_7)$ misses $Q_i \cup Q_j$,~(5) gives $H'_{ij} \subseteq e$ for every $e \in P_i \cap P_j$, proving the intersection bound (and $Q_i \cap Q_j = \{x\} \implies H'_{ij} \subseteq \{x - 1, x\} \cap \{x, x + 1\} = \{x\}$). If no $f$ misses $Q_i \cup Q_j$, then $Q_i \cup Q_j$ is a $4$-vertex cover of $C_7$ with $3$-element independent complement $I$ and unique internal edge $e_0$ joining $Q_i$ and $Q_j$. If $w \in H'_{ij} \cap I$, then by~(a) $|H'_{ij} \cap I| \le 1$ (since $I$ is independent), so pick $p \in I \setminus H'_{ij}$; then $e_0 \in L(p)$, and in $\cK_{ij}/p$ under $\bone$, $i$ and $j$ are saturated on the two edges of $L(p)$ missing $Q_i, Q_j$, forcing $i, j \notin T$ on $e_0$, missing $\{i, j, w\}$. Thus $H'_{ij} \subseteq Q_i \cup Q_j$ in all cases. Now for any $e \in E(C_7)$ meeting both $Q_i$ and $Q_j$, pick $p \in W$ with $e \in L(p)$ and give capacity $1 + \bone[p \in Q_i]$ to $i$ and $1 + \bone[p \in Q_j]$ to $j$ on $\cK_{ij} / p$; containment $H'_{ij} \subseteq Q_i \cup Q_j$ compensates every lost joint triple, and $i, j$ saturate the edges of $L(p)$ missing $Q_i, Q_j$, leaving $e$ root-free and hence a global transversal of $\cK_{ij}$.

For~(c): if $w \in H'_{ij} \setminus Q_i$, by~(a) at most one site of $H'_{ij}$ lies outside $Q_i$ (if $H'_{ij} = \{w, w'\}$ were disjoint from $Q_i$, then $H'_{ij} \in E(C_7)$ would force $Q_i$ to contain all $5$ holes outside $H'_{ij}$ or hit $H'_{ij}$, impossible). If a neighbor $v$ of $w$ were outside $Q_i$, the edge $vw$ would miss $Q_i$, so all $3$ holes $p$ with $vw \in L(p)$ would have to lie in $Q_i \cup H'_{ij}$ (otherwise $e^* \in L(p)$ gives $e^* = vw$ hitting $Q_i$, impossible), leaving $3$ holes inside $(Q_i \cup H'_{ij}) \setminus \{w\} = Q_i$ (since $w$ cannot be a hole for $vw$, and $|Q_i| = 2$), impossible. Thus $Q_i = \{w - 1, w + 1\}$. For $e \in \{\{w - 1, w\}, \{w, w + 1\}\}$, of the $3$ holes $p$ with $e \in L(p)$ at most one lies in $Q_i \cup \{w\}$, so pick $p \notin Q_i \cup \{w\}$; under $\bone$ on $\cK_{ij}/p$, $i$ saturates the edge missing $Q_i$, $j$ saturates the other edge meeting $Q_i$ (which misses $w$), and $e$ is root-free, hence global in $\cK_{ij}$.

For~(d): if $|H'_{ij}| = 2$ with $Q_i = Q_j = \emptyset$, then $H'_{ij} \in E(C_7)$ must occur in $L(p)$ for all $5$ holes $p \notin H'_{ij}$, impossible since each cycle edge occurs in only $3$ matchings.
\end{proof}

\section{Small-Order Closure Through Order \texorpdfstring{$10$}{10} and the Petersen Core}
\label{sec:nle10}

We first settle all orders $n \le 8$, then classify $K_4$-cliques at $n = 9, 10$, and finally extinguish all proper $b(C_7)$ minors at $n = 9$ and $n = 10$.

\begin{theorem}[Complete closure for $n \le 8$]
\label{thm:nle8}
Let $\cN$ be a minor-minimal non-$3$-ideal clutter on $n \le 8$ vertices with $\min_{e \in E} |e| = 3$. Then $\cN$ is minimally non-ideal. Moreover:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item No such clutter exists for $n \in \{3, 4, 6\}$.
\item At $n = 5$, $\cN \cong b(C_5)$ uniquely; at $n = 7$, $\cN \cong F_7$ (the Fano plane) uniquely. Neither admits any larger edge.
\item At $n = 8$, $\cN$ has an $(8, 3, 3, 1)$ Lehman core whose repeated-pair graph has maximum degree at most $2$ and every repeated pair occurs in exactly two minimum triples.
\end{enumerate}
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:taxonomy}(1), $n \le 8 < 9$ immediately forces $\cN$ to be minimally non-ideal, with Lehman core parameters $r_0 = 3$, $s_0 \ge 2$, and $1 \le 3s_0 - n \le 2$.

(1) For $n \le 4$, $\tau(\cN_3) \ge 2$ forces $n = 4$ and all four triples, whose link at any vertex is a triangle (contradicting $2$-idealness of $\cN/v$). At $n = 6$, $1 \le 3s_0 - 6 \le 2$ has no integer solution.

(2) At $n = 5$, $s_0 = 2, d = 1$; by the odd-cycle argument of Proposition~\ref{prop:taxonomy}(2), the $2$-transversals form $C_5$, whose complements of nonadjacent pairs are all $5$ triples of $b(C_5)$, and every $4$-set contains one of these triples. At $n = 7$, $s_0 = 3, d = 2$, so $A B^T = J + 2I$ forces $A_i = B_i$ and $|A_i \cap A_j| = 1$ for all $i \neq j$. The $7$ triples cover all $\binom{7}{2} = 21$ pairs once each, uniquely defining $F_7$. Any line-free set $I$ of size $b$ has its $\binom{b}{2}$ pairs completed outside $I$, consuming two cross-pairs each, so $b(b - 1) \le b(7 - b) \implies b \le 4$; at $b = 4$, equality forces $V \setminus I$ to be a line, which $I$ misses. Thus no larger edge exists.

(3) At $n = 8$, $s_0 = 3, d = 1$, so $A B^T = J + I$ and $A^T B = J + I$. Each matched intersection $A_i \cap B_i$ is a pair occurring in no other $A$-row, and each $A_i$ has a unique vertex $o_i \notin B_i$. By $A^T B = J + I$, each vertex $u$ is $o_i$ for a unique index $i = \pi(u)$ (of the $3$ $B$-rows paired with $A$-rows through $u$, exactly $2$ contain $u$). Hence a repeated pair $uv$ can only appear in $A_{\pi(u)}$ and $A_{\pi(v)}$: every repeated pair occurs at most twice (hence exactly twice), and every repeated neighbor of $u$ lies in $A_{\pi(u)} \setminus \{u\}$ (size $2$), giving maximum degree $\le 2$. (At least one repeated pair must exist: otherwise $\Gamma$ is $K_8$ minus a matching $\overline{\Gamma}$, and in an augmented all-ones $3$-packing of $\cN \setminus x$ any two vertices of $T$ must pair along either $\mathrm{link}(x)$—a matching, since no pair repeats—or $\overline{\Gamma} - x$; thus $T$ induces a clique in $\mathrm{link}(x) \cup (\overline{\Gamma} - x)$, a union of two matchings and hence bipartite and triangle-free, forcing $|T| \le 2$ against $\E|T| = 7/3$.)
\end{proof}

\begin{theorem}[$K_4$-clique classification at $n = 10$ and $K_4$-freeness at $n = 9$]
\label{thm:n10-petersen}
Let $\cN = (V, E)$ be a minor-minimal non-$3$-ideal clutter with $\min_{e \in E} |e| = 3$.
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item If $n = 9$, then $\Gamma(\cN)$ is $K_4$-free.
\item If $n = 10$ and $\Gamma(\cN)$ contains a $K_4$, then $\cN$ is minimally non-ideal with $(10, 3, 4, 2)$ core isomorphic to the $10$ triangles of $K_5$ on ground set $V = E(K_5)$ (so the complement of $\Gamma$ is the Petersen graph), and every edge of size $\ge 4$ is a $5$-cycle or a $4$-edge star of $K_5$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Suppose $Q$ is a $K_4$ in $\Gamma$ at $n = 9$. First, no $3$-edge lies inside $Q$ (for any $n \ge 8$): if some $3$-edge lay inside $Q$, it would witness $3$ pairs of $Q$ at once, so all $6$ pairs of $Q$ would be witnessed by at most $4$ triples spanning at most $4 + 3 = 7 < n$ vertices; deleting any vertex outside those witnesses leaves all $6$ pairs of $Q$ witnessed in $\cN \setminus x$, forcing $4$ disjoint events of probability $1/3$ ($4/3 > 1$), a contradiction. Thus every pair of $Q$ has an exterior third vertex in $V \setminus Q$. On each of the $5$ exterior deletions $x \notin Q$, the $4$ events of $Q$ cannot all be disjoint of probability $1/3$, so at least $5$ of the $6$ pairs of $Q$ have $5$ distinct exterior vertices as their unique third vertices (and the $6$th pair also has an exterior third vertex). Covering all $6$ of these witnessing triples takes $\ge 3$ vertices ($2$ vertices of $Q$ still miss the pair on the remaining $2$ vertices of $Q$, needing its exterior third vertex; $1$ vertex of $Q$ misses $3$ pairs with $\ge 2$ distinct exterior thirds; $0$ vertices of $Q$ must hit all $5$ distinct exterior thirds). Hence $\tau(\cN_3) \ge 3$, so Proposition~\ref{prop:taxonomy}(1) forces $\cN$ to be mni, impossible since $1 \le 3s_0 - 9 \le 2$ has no integer solution.

(2) At $n = 10$, let $Q = \{1, 2, 3, 4\}$ be a $K_4$ in $\Gamma$ (Figure~\ref{fig:order10}(a)). By the same witness-span argument as in~(1), no $3$-edge lies inside $Q$; hence for each of the $6$ exterior vertices $x \notin Q$, in an augmented all-ones $3$-packing of $\cN \setminus x$, some pair of $Q$ must have $x$ as its unique third vertex, bijecting the $6$ exterior vertices with the $6$ pairs of $Q$. Label the $4$ vertices of $Q$ by $0i$ ($1 \le i \le 4$) and each exterior vertex by $ij$, identifying $V$ with $E(K_5)$ on $\{0, 1, 2, 3, 4\}$ so that all $6$ triangles through $0$ belong to $\cN_3$. Deleting $12$, tightness on the $5$ surviving triangles through $0$ forces the three events $\{01, 02, 34\}, \{03, 14, 24\}, \{04, 13, 23\}$ ($1/3$ each); adjoining $12$ gives global transversals, and varying the deleted $ij$ produces all $10$ global $4$-covers $B_e$ (an edge $e$ of $K_5$ plus the opposite triangle).

Covering the $6$ triangles through $0$ needs $\min_k (k + \binom{4 - k}{2}) = 3$ vertices, so $\tau(\cN_3) \ge 3$. If $\cN$ had a proper mni minor $\cM$, Proposition~\ref{prop:taxonomy}(1) forces $\cM = \cN \setminus D \cong b(C_7)$ with $|D| = 3$. Either $D = \{0i, 0j, kl\}$ (then $B_{kl} \setminus D = \{ij\}$ has size $1 < 2 = \tau(b(C_7))$), or $D = \{01, 02, 03\}$; in the latter case, put $t = 04$, $a_i = i4$, $b_i = jk$ ($\{i, j, k\} = \{1, 2, 3\}$). Then $B_{i4} \setminus D = \{a_i, b_i\}$ ($i = 1, 2, 3$) are $3$ disjoint $C_7$-edges avoiding $t$, while $B_{0i} \setminus D = \{b_i, a_j, a_k\}$ each contain a $C_7$-edge avoiding $t$ distinct from $\{a_m, b_m\}$ and pairwise distinct (any two meet in $1$ point), giving $6$ cycle edges avoiding $t$ in $C_7$, which has only $5$ (Figure~\ref{fig:order10}(a)).

Thus $\cN$ is mni with $s_0 = 4, d = 2$ (as $1 \le 3s_0 - 10 \le 2$ uniquely forces $s_0 = 4, d = 2$). We note that the following deduction uses only that $\cN$ is mni on $10$ vertices with $r_0 = 3$: in $A B^T = J + 2I$, each diagonal entry gives $|A_i \cap B_i| = 3 = |A_i|$, so $B_i = A_i \cup \{p_i\}$ for a unique vertex $p_i \notin A_i$. Since $A$ is $3$-regular and $B$ is $4$-regular, $B - A$ is a $0$-$1$ matrix with all row and column sums equal to $1$—a permutation matrix—so all $10$ vertices $p_1, \dots, p_{10}$ are distinct. For $j \neq i$, $|A_j \cap B_i| = 1$ gives $|A_j \cap A_i| \le 1$ and shows that $p_i$ is nonadjacent in $\Gamma$ to every vertex of $A_i$ (any triple $A_j$ containing $p_i$ and a vertex of $A_i$ would hit $B_i$ twice). Since $p_i$ lies in $3$ triples intersecting pairwise only at $p_i$, it has degree $6$ in $\Gamma$ and degree $3$ in $\overline{\Gamma}$ with $N_{\overline{\Gamma}}(p_i) = A_i$. Moreover, $\overline{\Gamma}$ has no triangle (two neighbors of $p_i$ in $\overline{\Gamma}$ lie in $A_i$, hence are adjacent in $\Gamma$) and no $4$-cycle (two common neighbors of $p_i \neq p_j$ in $\overline{\Gamma}$ lie in $A_i \cap A_j$, contradicting $|A_i \cap A_j| \le 1$). Hence $\overline{\Gamma}$ is a $3$-regular graph of girth $\ge 5$ on $10$ vertices, uniquely the Petersen graph, whose open neighborhoods are the $10$ triangles of $K_5$ on $V = E(K_5)$ and whose closed neighborhoods are the $10$ sets $B_e$. Any larger edge is triangle-free and avoids lying in any $(2, 3)$-cut of $K_5$ (complement of $B_e$); if bipartite it lies in a $(1, 4)$-cut and size $\ge 4$ forces the full $4$-star; if nonbipartite and triangle-free it contains a $5$-cycle, and any chord creates a triangle.
\end{proof}

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small, >=Stealth]

\begin{scope}[shift={(-4.85, 0)}]
    \node[font=\bfseries\footnotesize] at (0, 3.25) {(a) Order $10$: $K_4 \Rightarrow$ Petersen core ($6 > 5$ edges)};

    \begin{scope}[shift={(-2.22, 0.25)}]
        \def\Rk{1.45}
        \foreach \i/\lbl in {0/0, 1/1, 2/2, 3/3, 4/4} {
            \pgfmathsetmacro{\ang}{90 - \i*72}
            \coordinate (k\i) at (\ang:\Rk);
        }
        \foreach \j in {1,2,3,4} {
            \draw[accentblue, line width=1.6pt] (k0) -- (k\j);
        }
        \draw[newfill, line width=1.6pt, densely dashed] (k1) -- (k2) -- (k3) -- cycle;
        \draw[black!45, line width=0.9pt] (k1) -- (k4) (k2) -- (k4) (k3) -- (k4);
        \foreach \i/\lbl in {0/0, 1/1, 2/2, 3/3, 4/4} {
            \fill[white, draw=black, line width=0.9pt] (k\i) circle (0.20);
            \node[font=\scriptsize\bfseries] at (k\i) {\lbl};
        }
        \node[font=\scriptsize, text=accentblue!90!black] at (0, 1.85) {$K_5$ edge-labeling};
        \node[font=\tiny, text=black!75, align=center] at (0, -1.85) {thick blue: $0i \in Q$; dashed: $\triangle_{123}$\\$B_{04} = \{04, 12, 23, 13\}$};
    \end{scope}

    \begin{scope}[shift={(2.12, 0.25)}]
        \def\Rc{1.45}
        \foreach \i/\lbl in {0/t, 1/a_1, 2/b_1, 3/a_2, 4/b_2, 5/a_3, 6/b_3} {
            \pgfmathsetmacro{\ang}{90 - \i*360/7}
            \coordinate (c\i) at (\ang:\Rc);
        }
        \draw[gray!55, line width=0.9pt] (c0)--(c1)--(c2)--(c3)--(c4)--(c5)--(c6)--(c0);
        \draw[newfill, line width=2.2pt] (c1)--(c2) (c3)--(c4) (c5)--(c6);
        \draw[failline, line width=1.4pt, dashed] (c2)--(c3) (c4)--(c5);
        \draw[failline, line width=1.4pt, dashed, bend right=18] (c6) to (c1);
        \foreach \i/\lbl in {0/t, 1/a_1, 2/b_1, 3/a_2, 4/b_2, 5/a_3, 6/b_3} {
            \ifnum\i=0
                \fill[failfill!25, draw=failline, line width=1.0pt] (c\i) circle (0.24);
            \else
                \fill[white, draw=black, line width=0.8pt] (c\i) circle (0.24);
            \fi
            \node[font=\tiny\bfseries] at (c\i) {$\lbl$};
        }
        \node[font=\scriptsize, text=failline] at (0, 1.85) {$C_7 - t$ has only $5$ edges};
        \node[font=\tiny, text=black!75, align=center] at (0, -1.85) {$3$ solid $B_{i4}\!\setminus\!D$ $+$ $3$ dashed $B_{0i}\!\setminus\!D$\\$= 6 > 5$ edges avoiding $t$};
    \end{scope}
\end{scope}

\draw[gray!35, dashed] (0, -2.5) -- (0, 3.4);

\begin{scope}[shift={(4.85, 0)}]
    \node[font=\bfseries\footnotesize] at (0, 3.25) {(b) Order $10$, $1$-contraction $b(C_7)$: anchor stars};

    \begin{scope}[shift={(-2.20, 0.25)}]
        \def\Rc{1.45}
        \foreach \i in {0,...,6} {
            \pgfmathsetmacro{\ang}{90 - \i*360/7}
            \coordinate (d\i) at (\ang:\Rc);
        }
        \draw[gray!55, line width=0.9pt] (d0)--(d1)--(d2)--(d3)--(d4)--(d5)--(d6)--(d0);
        \draw[accentblue, line width=2.4pt] (d6)--(d0)--(d1);
        \draw[newfill, line width=2.4pt, densely dashed] (d1)--(d2)--(d3);
        \foreach \i in {0,...,6} {
            \ifnum\i=0
                \fill[accentblue, draw=black] (d\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (d\i) {\i};
            \else\ifnum\i=2
                \fill[white, draw=newfill, line width=0.9pt] (d\i) circle (0.26);
                \fill[newfill, draw=black] (d\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (d\i) {\i};
            \else\ifnum\i=4
                \fill[failfill!25, draw=failline, line width=1.0pt] (d\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=failline] at (d\i) {\i};
            \else\ifnum\i=5
                \fill[failfill!25, draw=failline, line width=1.0pt] (d\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=failline] at (d\i) {\i};
            \else
                \fill[white, draw=black, line width=0.8pt] (d\i) circle (0.20);
                \node[font=\scriptsize] at (d\i) {\i};
            \fi\fi\fi\fi
        }
        \node[font=\tiny\bfseries, text=accentblue!90!black] at (-1.05, 1.38) {$U_a$};
        \node[font=\tiny\bfseries, text=newfill!90!black] at (1.88, -0.32) {$U_b$};
        \node[font=\scriptsize\bfseries] at (0, 1.85) {Distance $2$ ($u{=}0, v{=}2$)};
        \node[font=\tiny, text=black!75, align=center] at (0, -1.98) {$4,5 \in H$; on $\cN/0$, $6$ isolated\\$4$ hits needed on $\{1,2,3\}$};
    \end{scope}

    \begin{scope}[shift={(2.20, 0.25)}]
        \def\Rc{1.45}
        \foreach \i in {0,...,6} {
            \pgfmathsetmacro{\ang}{90 - \i*360/7}
            \coordinate (e\i) at (\ang:\Rc);
        }
        \draw[gray!55, line width=0.9pt] (e0)--(e1)--(e2)--(e3)--(e4)--(e5)--(e6)--(e0);
        \draw[accentblue, line width=2.4pt] (e6)--(e0)--(e1);
        \draw[newfill, line width=2.4pt, densely dashed] (e2)--(e3)--(e4);
        \foreach \i in {0,...,6} {
            \ifnum\i=0
                \fill[accentblue, draw=black] (e\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (e\i) {\i};
            \else\ifnum\i=3
                \fill[white, draw=newfill, line width=0.9pt] (e\i) circle (0.26);
                \fill[newfill, draw=black] (e\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (e\i) {\i};
            \else\ifnum\i=5
                \fill[failfill!25, draw=failline, line width=1.0pt] (e\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=failline] at (e\i) {\i};
            \else
                \fill[white, draw=black, line width=0.8pt] (e\i) circle (0.20);
                \node[font=\scriptsize] at (e\i) {\i};
            \fi\fi\fi
        }
        \node[font=\tiny\bfseries, text=accentblue!90!black] at (-1.05, 1.38) {$U_a$};
        \node[font=\tiny\bfseries, text=newfill!90!black] at (1.42, -1.35) {$U_b$};
        \node[font=\scriptsize\bfseries] at (0, 1.85) {Distance $3$ ($u{=}0, v{=}3$)};
        \node[font=\tiny, text=black!75, align=center] at (0, -1.98) {$5 \in H$; $\{1,2,3,4\}$ saturated on $E_c^c$\\$\Rightarrow$ $b$-triple in $\{b,2,3,4\}$ missed on $E_c$};
    \end{scope}
\end{scope}

\end{tikzpicture}%
}
\caption{Order-$10$ structural geometry. (a)~A $K_4$ in the triple shadow forces the $K_5$ edge-labeling and Petersen complement; any proper $b(C_7)$ deletion $D = \{01, 02, 03\}$ yields $6 > 5$ cycle edges avoiding $t = 04$ (Theorem~\ref{thm:n10-petersen}). (b)~In the $1$-contraction $b(C_7)$ case, $U_a = N_{C_7}[u]$ (solid arc) and $U_b = N_{C_7}[v]$ (dashed arc, double-ringed anchor $v$) force immediate capacity contradictions in $\cN/0$ at both anchor distances $2$ and $3$ (Theorem~\ref{thm:n10-1contr}).}
\label{fig:order10}
\end{figure}

\begin{proposition}[Complete extinction at $n = 9$]
\label{prop:n9}
No minor-minimal non-$3$-ideal clutter on $n = 9$ vertices has $\min_{e \in E} |e| = 3$.
\end{proposition}

\begin{proof}
Since $1 \le 3s_0 - 9 \le 2$ has no integer solution, $\cN$ is not mni, so Proposition~\ref{prop:taxonomy}(3) gives $\cN \setminus D = b(C_7)$ on $W = \bZ_7$ with $D = \{a, b\}$. By Lemma~\ref{lem:c7-toolkit}(2), each root $i \in \{a, b\}$ has a unique private $3$-edge $\{i\} \cup Q_i$ ($Q_i$ nonadjacent in $C_7$; nonempty since $\tau(\cN_3) \ge 2$). By Lemma~\ref{lem:basic}(1), $W = Q_a \cup Q_b \cup H_{ab}$, where $H_{ab} := \{w \in W : \{a, b, w\} \in \cN_3\}$. If $Q_a \neq Q_b$, pick $p \in Q_a \setminus Q_b$ and take an all-ones $3$-packing of proper $3$-ideal $\cN \setminus p$: $\{b\} \cup Q_b$ survives tight, so on $\{b \in T\}$ ($1/3$), $Q_b$ and all surviving $H_{ab}$ are absent, leaving $(T \cap (W \setminus \{p\})) \cup \{p\} \subseteq Q_a$ (nonadjacent in $C_7$), contradicting $b(C_7)$. If $Q_a = Q_b$, pick any $p \in W \setminus Q_a$ (so $p \in H_{ab}$) and delete $p$: on $\{b \in T\}$ ($1/3$), $Q_b = Q_a$ and all $H_{ab} \setminus \{p\}$ are absent, leaving $\{p\}$ alone to hit $b(C_7)$, contradiction.
\end{proof}

\begin{theorem}[Order-$10$ pure $3$-deletion $b(C_7)$ extinction]
\label{thm:n10-pure3}
No minor-minimal non-$3$-ideal clutter $\cN$ on $n = 10$ vertices with $\min_{e \in E} |e| = 3$ has a pure $3$-deletion minor $\cN \setminus D \cong b(C_7)$ ($|D| = 3$).
\end{theorem}

\begin{proof}
Suppose $\cN \setminus D = b(C_7)$ on $W = \bZ_7$ with $D = \{d_1, d_2, d_3\}$. By Lemma~\ref{lem:c7-toolkit}(2), each $d_i$ has at most one private $3$-edge $\{d_i\} \cup Q_i$ ($Q_i$ nonadjacent or empty). Put $H_{jk} := \{w \in W : \{d_j, d_k, w\} \in \cN_3\}$ and $E_0 := W \setminus (Q_1 \cup Q_2 \cup Q_3)$; since $\sum |Q_i| \le 6$, $|E_0| \ge 1$ and $E_0 \subseteq H_{12} \cup H_{13} \cup H_{23}$ by Lemma~\ref{lem:basic}(1).

Fix any permutation $(i, j, k)$ of $(1, 2, 3)$ and any $v \in W \setminus (Q_j \cup Q_k \cup H_{jk})$. On proper $3$-ideal $\cN / v$, $y^{(i)} := \bone_{W \setminus \{v\}} + 2\bone_{d_i} + \bone_{d_j} + \bone_{d_k}$ is a $3$-cover (every $3$-edge through $v$ contains $d_i$). By Lemma~\ref{lem:c7-toolkit}(1), $T \cap (W \setminus \{v\})$ is uniform on $L(v)$, and $\Prb[d_j \in T] + \Prb[d_k \in T] \le 2/3 < 1$ produces an edge $e^* \in L(v)$ with $d_j, d_k \notin T$, forcing $H_{jk} \subseteq e^*$ and $e^* \cap Q_j \neq \emptyset$ (if $Q_j \neq \emptyset$), $e^* \cap Q_k \neq \emptyset$ (if $Q_k \neq \emptyset$).

By Lemma~\ref{lem:c7-toolkit}(6)(a) on $\cN \setminus d_i$, $|H_{jk}| \le 2$. Now suppose $u \in H_{jk} \setminus (Q_j \cup Q_k)$; normalize $u = 0$, and partition $W \setminus \{0\} = A \sqcup B$ with $A = \{2, 4, 6\}$ ($01 \in L(v)$) and $B = \{1, 3, 5\}$ ($60 \in L(v)$).
\begin{itemize}[leftmargin=*,nosep]
\item \emph{$|H_{jk} \setminus (Q_j \cup Q_k)| = 1$:} Otherwise $H_{jk}$ is a $C_7$-edge disjoint from $Q_j \cup Q_k$ (say $H_{jk} = 01$). Since $01 \notin L(3), L(5)$, we need $3, 5 \in Q_j \cup Q_k$ (so $Q_j \cup Q_k \neq \emptyset$), and then no $v \in A = \{2, 4, 6\}$ can avoid $Q_j \cup Q_k$ (else $e^* = 01$ misses the nonempty $Q_j$ or $Q_k$), forcing $|Q_j \cup Q_k| \ge 5 > 4$, impossible.
\item \emph{$|Q_j \cup Q_k| \le 3$, and if $|Q_j \cup Q_k| = 3$ with $Q_j \cap Q_k = \{x\}$, then $u \in \{x - 1, x + 1\}$:} Now $|Q_j \cup Q_k \cup H_{jk}| = |Q_j \cup Q_k| + 1$. If $|Q_j \cup Q_k| = 4$ (disjoint $Q_j, Q_k$), pick $v \notin Q_j \cup Q_k \cup \{0\}$; then $e^* \in \{01, 60\}$ must hit both $Q_j, Q_k$ at $1$ or $6$, forcing $Q_j \cap Q_k \neq \emptyset$, impossible. If $|Q_j \cup Q_k| = 3$ with $Q_j \cap Q_k = \{x\}$, picking $v \notin Q_j \cup Q_k \cup \{0\}$ forces $x \in \{1, 6\}$, i.e., $u \in \{x - 1, x + 1\}$.
\end{itemize}
Finally, let $m \in \{1, 2, 3\}$ be the number of pairs $\{j, k\}$ with $H_{jk} \cap E_0 \neq \emptyset$. Then $|E_0| \le m$, so $|Q_1 \cup Q_2 \cup Q_3| = 7 - |E_0| \ge 7 - m$.
\begin{itemize}[leftmargin=*,nosep]
\item $m = 1$ ($H_{12} \cap E_0 \neq \emptyset$): $|Q_1 \cup Q_2 \cup Q_3| \le |Q_1 \cup Q_2| + 2 \le 5 < 6$.
\item $m = 2$ ($H_{12}, H_{13}$ meet $E_0$): if $Q_1 = \emptyset$, $|Q_2 \cup Q_3| \le 4 < 5$; if $|Q_1| = 2$, $|Q_1 \cup Q_2 \cup Q_3| \le 2 + 1 + 1 = 4 < 5$.
\item $m = 3$: $|Q_1 \cup Q_2 \cup Q_3| \ge 4$ and $|Q_j \cup Q_k| \le 3$ for all $j < k$, forcing $Q_1, Q_2, Q_3$ to be a $3$-leaf star $\{x, a\}, \{x, b\}, \{x, c\}$ ($|E_0| = 3$). Then every $u \in E_0$ satisfies $u \in \{x - 1, x + 1\}$, contradicting $3 = |E_0| \le 2$. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Order-$10$ one-contraction $b(C_7)$ extinction and unconditional Petersen uniqueness]
\label{thm:n10-1contr}
No minor-minimal non-$3$-ideal clutter $\cN$ on $n = 10$ vertices with $\min_{e \in E} |e| = 3$ has a one-contraction minor $(\cN \setminus \{a, b\}) / c \cong b(C_7)$. Consequently, every minor-minimal non-$3$-ideal clutter on $n \le 10$ vertices with $\min_{e \in E} |e| = 3$ is minimally non-ideal; in particular, at $n = 10$, every example has the unique Petersen-complement core (the $10$ triangles of $K_5$ on $V = E(K_5)$, with any larger edge a $5$-cycle or $4$-star of $K_5$).
\end{theorem}

\begin{proof}
Suppose $(\cN \setminus \{a, b\}) / c = b(C_7)$ on $W = \bZ_7$. Let $U_a, U_b \subseteq W$ be the $W$-sites of $a$-private and $b$-private $3$-edges, $H := \{w \in W : \{a, b, w\} \in \cN_3\}$, $R_a := U_a \setminus (U_b \cup H)$, and $R_b := U_b \setminus (U_a \cup H)$. By Lemma~\ref{lem:basic}(1), $W = U_a \cup U_b \cup H$ and some $3$-edge contains $c$.

\emph{Step 1 (Both roots have distinct, nonadjacent anchors $u \in R_a, v \in R_b$ with $|U_a|, |U_b| \le 3$).}
By Lemma~\ref{lem:c7-toolkit}(2)--(3) on $\cK_i = (\cN \setminus (D \setminus \{i\})) / c$, each root $i \in \{a, b\}$ either has a unique anchor $u_i$ ($\{c, i, u_i\} \in \cN_3$) or has $U_i$ contained in one nonadjacent pair. Whenever $i$ has an anchor, $c \in V_i$, so Lemma~\ref{lem:basic}(5) gives $|f \setminus U_i| \ge 2$ for every $f \in b(C_7)$ (whose lift is $f$ or $f \cup \{c\}$); summing over the $7$ core rows gives $4|U_i| \le 14 \implies |U_i| \le 3$. Thus $|U_a|, |U_b| \le 3$ unconditionally.

Suppose without loss of generality some $3$-edge through $c$ contains $b$ (either $\{c, b, v\}$ or $\{c, a, b\}$). For any $p \in W \setminus U_b$, on proper $3$-ideal $\cN \setminus p$ under $\bone$, a $b$-triple through $c$ survives, giving a positive $b$-event ($1/3$) excluding $c, U_b$, and $H \setminus \{p\}$. Its $W$-part lies in $R_a$ and, with $p$ adjoined, hits $b(C_7)$ (hence contains a $C_7$-edge). Thus $R_a \neq \emptyset$, and repeating with $p \in R_a$ shows $R_a$ contains a $C_7$-edge. Hence $a$ cannot have $U_a$ in a nonadjacent pair, so $a$ has an anchor $u$, and symmetrically $b$ has an anchor $v$, with both $R_a, R_b$ containing $C_7$-edges.

Since $|U_a \cup U_b| \le 6$, some $t \in H$ exists, so $a, b, c$ form a triangle in $\Gamma$. By Theorem~\ref{thm:n10-petersen}(2), $\Gamma$ is $K_4$-free (since $\cN$ has a proper $b(C_7)$ minor). Hence $u \notin U_b \cup H$ (else $\{a, b, c, u\}$ is a $K_4$), $v \notin U_a \cup H$, and $u \neq v$; thus $u \in R_a$ and $v \in R_b$. Moreover, $u$ and $v$ are nonadjacent in $C_7$: otherwise pick $w \in W$ with $uv \in L(w)$, and on $(\cN/c)/w$ give capacity $2$ to $a, b$ and $1$ to $W \setminus \{w\}$; by Lemma~\ref{lem:c7-toolkit}(1), the positive draw $uv$ excludes both $a, b$ by tight $\{a, u\}, \{b, v\}$, missing the projection of $\{a, b, t\}$.

\emph{Step 2 ($U_a = \{u - 1, u, u + 1\}$ and $U_b = \{v - 1, v, v + 1\}$).}
Let $\Delta_a \subseteq R_a$ be the vertices of $R_a$ having an $a$-private link neighbor outside $R_a$ (counting $c$ as outside, so $u \in \Delta_a$). We claim $y_a := \bone_{R_a} + \bone_{\Delta_a}$ is a $2$-cover of $b(C_7)$. Since $R_a$ contains a $C_7$-edge, it hits every $f \in b(C_7)$. If some $f \in b(C_7)$ met $R_a$ only at $p \notin \Delta_a$, contract $p$ in $\cN$ and double every $a$-private link neighbor of $p$ (all in $R_a$, compensating all $3$-edges through $p$). On $\{b \in T\}$ (tight $\{b, c, v\}$), $c, U_b, H$ are absent, leaving $T \cap W \subseteq R_a \setminus \{p\}$, missing the lift of $f$. Since $b(C_7)$ is proper $2$-ideal, $y_a$ packs into $2$ scaled $C_7$-edges: if $|R_a| = 2$ ($R_a = \{u, x\}$), both sites must have capacity $2$, so $x \in \Delta_a$ has a $W$-neighbor outside $R_a$ (not $c$ by anchor uniqueness), forcing $\{a, u - 1, u + 1\} \in \cN_3$ by Lemma~\ref{lem:c7-toolkit}(3); if $|R_a| = 3$ ($R_a = U_a$), only $u$ can lie in $\Delta_a$, giving capacities $2, 1, 1$ whose $2$-packing forces both unit sites to neighbor $u$. Thus $U_a = N_{C_7}[u]$, and symmetrically $U_b = N_{C_7}[v]$.

\emph{Step 3 (Final contraction at $u$, Figure~\ref{fig:order10}(b)).}
Since $u \in R_a$, every $3$-edge through $u$ contains $a$, so $y := \bone_{V \setminus \{u\}} + \bone_a$ is a $3$-cover of proper $3$-ideal $\cN / u$. Tight $\{a, c\}$ and $\{b, c, v\}$ force $E_c := \{c \in T\} = \{a \notin T\}$ ($1/3$), on which $a, b \notin T$, forcing $H \subseteq T$ on $E_c$ and $H \cap T = \emptyset$ on $E_c^c$ (mass $2/3$). On $E_c^c$, $c$ is absent, so $T \cap W$ must contain a $C_7$-edge inside $W \setminus (\{u\} \cup H)$, needing $4$ endpoint incidences across $2$ scaled units. Normalize $u = 0$:
\begin{itemize}[leftmargin=*,nosep]
\item If $v = 2$: $4, 5 \in H$, leaving $6$ isolated in $W \setminus \{0, 4, 5\}$ and only $\{1, 2, 3\}$ ($3$ unit sites) for $4$ incidences, impossible.
\item If $v = 3$: $5 \in H$, leaving $6$ isolated and forcing $\{1, 2, 3, 4\}$ to saturate $100\%$ on $E_c^c$, hence absent on $E_c$ alongside $b$. Since $U_b = \{2, 3, 4\}$ and $\{b, c, 3\}$ is the sole $b$-triple through $c$, some $b$-private $3$-edge lies in $\{b, 2, 3, 4\}$, surviving contraction of $0$ and missed on $E_c$, contradiction.
\end{itemize}
Combining Proposition~\ref{prop:taxonomy}(3), Theorem~\ref{thm:nle8}, Proposition~\ref{prop:n9}, Theorem~\ref{thm:n10-pure3}, and this result proves that every minor-minimal non-$3$-ideal clutter on $n \le 10$ vertices with $\min_{e \in E} |e| = 3$ is minimally non-ideal; applying the final paragraph of the proof of Theorem~\ref{thm:n10-petersen}(2) then yields unconditional uniqueness of the Petersen-complement core at $n = 10$.
\end{proof}

\section{Order \texorpdfstring{$11$}{11}: Elimination of Patterns I and II}
\label{sec:pat12}

Throughout Sections~\ref{sec:pat12}--\ref{sec:pat3}, let $\cN = (V, E)$ be a minor-minimal non-$3$-ideal clutter on $n = 11$ vertices with $\min_{e \in E} |e| = 3$. By Lemma~\ref{lem:del-count}(2), its triple shadow $\Gamma(\cN)$ is $K_4$-free. By Proposition~\ref{prop:taxonomy}(3), if $\cN$ is not minimally non-ideal, it admits a proper mni minor $\cM = (\cN \setminus D) / C$ in one of Patterns~I--IV. We eliminate Patterns~I and~II first (illustrated in Figure~\ref{fig:pat12}).

\begin{theorem}[Pattern~I extinction: $(|D|, |C|) = (2, 0)$ over a $C_9$-core]
\label{thm:pat1}
No minor-minimal non-$3$-ideal clutter $\cN$ on $n = 11$ vertices with $\min_{e \in E} |e| = 3$ has a pure $2$-deletion minor $\cM = \cN \setminus \{a, b\}$ on $W = \bZ_9$ of minimum edge size $5$ whose $2$-element transversals are the edges of $C_9$.
\end{theorem}

\begin{proof}
Let $D = \{a, b\}$ (minimal since $\tau(\cN_3) \ge 2$). For $u \in D$, let $G_u$ be the graph of $u$-private minimum pairs ($\{x, y\} \in E(G_u) \iff \{u, x, y\} \in \cN_3$), $U_u := V(G_u)$, and $H := \{w \in W : \{a, b, w\} \in \cN_3\}$. By Lemma~\ref{lem:basic}(1), $W = U_a \cup U_b \cup H$. Call a $C_9$-edge \emph{$u$-good} if it hits the $W$-part of every $u$-private edge of any size, and \emph{$u$-bad} otherwise; let $K_u \subseteq W$ be the vertices whose two incident $C_9$-edges are both $u$-good.

\emph{Step 1 ($|E(G_u)| \ge 2$ and at most $3$ $u$-good edges).}
On proper $3$-ideal $\cN \setminus a$, the event $\{b \in T\}$ ($1/3$) avoids $U_b$ and hits $\cM$, so $|W \setminus U_b| \ge 2$. Pick $p \notin U_b$: on $\cN \setminus p$, $\{b \in T\}$ avoids $U_b \cup (H \setminus \{p\})$, so $L := W \setminus (U_b \cup H)$ satisfies $L \cup \{p\}$ hitting $\cM$; hence $L \neq \emptyset$, and repeating with $p \in L$ shows $L$ hits $\cM$, so $|L| \ge 2$. Every vertex of $L$ lies only on $a$-private triples; if $|E(G_a)| = 1$, its two vertices would have identical $3$-edge columns, contradicting Lemma~\ref{lem:basic}(1). Hence $|E(G_a)| \ge 2$ (and symmetrically $|E(G_b)| \ge 2$). At most $3$ edges of $C_9$ hit two distinct pairs (sharing a vertex leaves at most $3$; disjoint pairs meeting $4$ edges create a $C_4$ in $C_9$).

\emph{Step 2 (Three consecutive good edges and $4$-site interval).}
Fix $u \in D$ and write $v$ for the other root. No transversal of the $u$-private residuals can be covered by $3$ $u$-bad edges (repeats allowed): otherwise, on $\cN \setminus v$, prescribing $W$-capacities equal to the sum of those $3$ edge indicators and capacity $2$ at $u$ is a $3$-cover whose $6$ ordinary units force exact $C_9$-edge multiplicities by odd-cycle nonsingularity, requiring $u$ on all $3$ draws against capacity $2$. Thus any $K_u$-avoiding transversal of $u$-private residuals has size $\ge 4$ (each vertex outside $K_u$ lies on a bad edge).

Now suppose there exist two holes $h_1, h_2 \in W$ containing $K_u$ with $\{h_1, h_2\} \notin E(G_u)$. On $(\cN \setminus v) / \{h_1, h_2\}$, give capacity $2$ to $u$ and $1$ to the $7$ remaining $W$-sites: core edges retain $\ge 3$ of $\ge 5$ sites, and every $u$-private residual retains $\ge 1$ site. On $\{u \notin T\}$ (mass $\ge 1/3$), $T \cap W$ avoids $K_u$ and hits all $u$-private residuals, needing $\ge 4$ sites; on the other $2$ scaled units it needs $\ge 2$ sites each to hit $\cM$, totaling $8 > 7$, contradiction. Since $|W \setminus U_u| \ge 2$, if $|K_u| \le 1$ we could pick two holes containing $K_u$ outside $E(G_u)$. Hence $|K_u| \ge 2$, which with $\le 3$ good edges forces exactly $3$ consecutive good edges $01, 12, 23$ (in local cyclic coordinates) with $K_u = \{1, 2\}$. The same two-hole test forces $12 \in E(G_u)$, and every pair in $G_u$ must hit $01, 12, 23$, leaving $E(G_u) \subseteq \{02, 12, 13\}$ with at least one of $02, 13$ present. Hence $G_u$ is connected inside the $4$-site interval $\{0, 1, 2, 3\}$, and each bipartition side is either a good edge ($01$ or $23$) or a singleton ($1$ or $2$, both of whose cycle neighbors lie in $\{0, 1, 2, 3\}$).

\emph{Step 3 (Ninth-site deletion packs $\bone_V$, Figure~\ref{fig:pat12}(a)).}
Two $4$-site intervals on $W = \bZ_9$ leave a $9$th site $j \in W$ outside both (so $j \in H$). Take an all-ones $3$-packing of $\cN \setminus j$. The events $\{a \in T\}$ and $\{b \in T\}$ ($1/3$ each) are disjoint (by any surviving $H \setminus \{j\}$, or if $H = \{j\}$ because a simultaneous $a, b$-draw avoids $U_a \cup U_b = W \setminus \{j\}$, missing a core edge avoiding $j$). On $\{b \in T\}$, $U_b$ and $H \setminus \{j\}$ are absent, so $T \cap W \subseteq U_a$ hits every $a$-private pair once and is a full bipartition side of connected $G_a$. It cannot be a singleton $t \in K_a$ (since $j$ lies outside $a$'s $4$-interval, $\{j, t\} \notin E(C_9)$ misses $\cM$). Thus $T \cap W$ is an $a$-good edge, hitting $\cM$ and all $a$-private edges, while $b$ hits all $b$-edges; symmetrically $\{a \in T\}$ hits all of $\cN$. Adjoining $j$ on the remaining $1/3$ event packs $\bone_V$ on $\cN$, contradicting Lemma~\ref{lem:basic}(1).
\end{proof}

\begin{theorem}[Pattern~II extinction: $(|D|, |C|) = (4, 0)$ over $b(C_7)$]
\label{thm:pat2}
No minor-minimal non-$3$-ideal clutter $\cN$ on $n = 11$ vertices with $\min_{e \in E} |e| = 3$ has a pure $4$-deletion minor $\cM = \cN \setminus D \cong b(C_7)$ ($|D| = 4$).
\end{theorem}

\begin{proof}
Write $W = \bZ_7$ and $D = \{d_1, d_2, d_3, d_4\}$ (also $a, b, c, d$). By Lemma~\ref{lem:c7-toolkit}(2), each $i \in D$ has at most one private $3$-edge $\{i\} \cup Q_i$ ($Q_i$ nonadjacent in $C_7$ or empty); call $i$ \emph{active} if $Q_i \neq \emptyset$ and \emph{inactive} otherwise, and let $k_{\mathrm{act}} \in \{0, 1, 2, 3, 4\}$ be the number of active roots. By Lemma~\ref{lem:c7-toolkit}(6)(b)--(d) applied to every pair $\{i, j\} \subset D$ (deleting the other two roots), $H_{ij} \subseteq Q_i \cup Q_j$ if both are active, any $w \in H_{ij} \setminus Q_i$ satisfies $Q_i = \{w - 1, w + 1\}$ if $i$ is active and $j$ inactive, and $|H_{ij}| \le 1$ if both are inactive. Every site in $E_0 := W \setminus \bigcup_{i \in D} Q_i$ lies in some $H_{ij}$ (Lemma~\ref{lem:basic}(1)).

\emph{Case 1 ($k_{\mathrm{act}} \le 2$).}
If $k_{\mathrm{act}} = 0$, the $6$ inactive pairs cover at most $6 < 7$ sites. If $k_{\mathrm{act}} = 1$, $Q_1$ ($2$ sites), its unique midpoint ($\le 1$), and $3$ inactive pairs ($\le 3$) cover at most $6 < 7$ sites. If $k_{\mathrm{act}} = 2$ ($a, b$ active, $c, d$ inactive), $Q_a$ ($2$), $Q_b$ ($2$), their two midpoints ($\le 2$), and $H_{cd}$ ($\le 1$) must partition $W$, forcing $Q_a, Q_b$ disjoint with midpoints at cyclic distance $3$: normalize midpoints $0, 3$, so $Q_a = 61$, $Q_b = 24$, $H_{cd} = \{5\}$. Since $\Gamma(\cN)$ is $K_4$-free (Lemma~\ref{lem:del-count}(2)), midpoint $0$ lies in only one of $H_{ac}, H_{ad}$ (say $0 \in H_{ac}$). On $\cN / 0$ with $y = \bone_{W \setminus \{0\}} + 2\bone_c + \bone_a + \bone_b + \bone_d$ ($L(0) = \{12, 34, 56\}$), $a \to 34$, $b \to 56$, tight $\{a, c\}$ puts $c \to 12, 56$, and $\{c, d, 5\}$ puts $d \to 34$, giving root sets $\{c\}, \{a, d\}, \{b, c\}$ on $12, 34, 56$. Hence $3 \in H_{bc}$ (else $bd3$ missed on $12$), $H_{ad} = \emptyset$ (must lie in $12 \cap 56 = \emptyset$), $H_{bd} = \emptyset$ (by reflection fixing $5$), and $abd \notin \cN_3$ (missed on $12$). Finally, on $(\cN \setminus b) / 2$ under $\bone$ (no surviving $3$-edge uses $2$), tight $cd5$ and $acd$ would identify $E_a = E_5$, impossible since $56 \in L(2)$ hits $Q_a = 61$ and excludes $a$; thus $acd \notin \cN_3$ (and symmetrically $bcd \notin \cN_3$). Now $d$ and $5$ belong to the exact same $3$-edge ($cd5$), contradicting Lemma~\ref{lem:basic}(1).

\emph{Case 2 ($k_{\mathrm{act}} = 3$: $a, b, d$ active, $c$ inactive).}
Every $w \in E_0$ lies only in $H_{ic}$ for an active $i$ with $Q_i = \{w - 1, w + 1\}$, so distinct sites of $E_0$ need distinct active roots and cannot be adjacent. Nor can two sites of $E_0$ be at distance $2$: contracting $w \in E_0$ with $c$ doubled forces its active partner onto $\{w + 3, w + 4\} \in L(w)$, forcing $c$ off that edge, yet a second site $w + 2 \in E_0$ has a neighbor ($w + 3$) on that edge, excluding its own active partner there and missing their joint triple. Since distance-$3$ pairs in $C_7$ have maximum clique size $2$, $|E_0| \in \{1, 2\}$, yielding up to symmetry exactly two configurations:
\begin{itemize}[leftmargin=*,nosep]
\item $|E_0| = 1$ ($E_0 = \{0\}$): $Q_a = 61$, $Q_b = 24$, $Q_d = 35$, with $ac0 \in \cN_3$. Contracting $0$ (doubling $c$) pins $12dc, 34a, 56bc \in b(\cN)$; contracting $2$ (doubling $b$, since $2 \notin H_{ac} \cup H_{ad} \cup H_{cd}$) puts $a \to 34$, $b \to 56, 01$, $d \to 01$, and $ac0$ puts $c \to 56$, pinning $01bd \in b(\cN)$. On $V = 34a \sqcup 56bc \sqcup 012d$, any edge avoiding $012d$ hits $01bd$ at $b$ and $12dc$ at $c$ ($\ge 2$ hits in $56bc$), so $\bone_{V \setminus 34a}$ $2$-covers $\cN$, contradicting Lemma~\ref{lem:basic}(3).
\item $|E_0| = 2$ ($E_0 = \{0, 3\}$): $Q_a = 61$, $Q_b = 24$, $Q_d = 15$, with $ac0, bc3 \in \cN_3$. Contracting $0$ (doubling $c$) pins $12c, 34ad, 56bc \in b(\cN)$; contracting $6$ (doubling $a$) puts $b \to 01$, $a \to 23, 45$, $d \to 23$, and $bc3$ puts $c \to 45$, pinning $01b \in b(\cN)$. On $V = 34ad \sqcup 12c \sqcup 560b$, any edge avoiding $560b$ hits $01b$ at $1$ and $56bc$ at $c$, so $\bone_{V \setminus 34ad}$ $2$-covers $\cN$, contradicting Lemma~\ref{lem:basic}(3).
\end{itemize}

\emph{Case 3 ($k_{\mathrm{act}} = 4$, hence $E_0 = \emptyset$; Figure~\ref{fig:pat12}(b)).}
Since $H_{jk} \subseteq Q_j \cup Q_k$ for all $j < k$, we have $\bigcup_{i=1}^4 Q_i = W$, forcing a unique overlap $Q_1 \cap Q_2 = \{0\}$ (up to $D_7 \times S_4$ symmetry), with $Q_1 = \{0, \alpha\}, Q_2 = \{0, \beta\}$ ($2 \le \alpha < \beta \le 5$) and $Q_3, Q_4$ partitioning $W \setminus \{0, \alpha, \beta\}$ into two nonadjacent pairs. Checking the $4$ reflection orbits of $(\alpha, \beta)$—$(2, 3), (2, 4), (2, 5), (3, 4)$—yields exactly $1 + 2 + 2 + 2 = 7$ orbits. For every $v \in W \setminus \{0\}$, letting $d_i$ be the unique root with $v \in Q_i = \{v, w\}$, containment $H_{jk} \subseteq Q_j \cup Q_k$ guarantees $v \notin \bigcup_{a < b \neq i} H_{ab}$, so $y^{(v)} := \bone_{W \setminus \{v\}} + 2\bone_{d_i} + \sum_{j \neq i} \bone_{d_j}$ is a $3$-cover of $\cN / v$ pinning $3$ global transversals in $b(\cN)$ by Lemma~\ref{lem:c7-toolkit}(1) (each $d_j$ saturates its missed edge in $L(v)$, and $d_i$ saturates the two edges avoiding $w$).

\emph{Subcase 3a (Five orbits killed directly by Lemma~\ref{lem:basic}(3)).}
In each orbit below we list the pinned global transversals $T_1, T_2, A, B \in b(\cN)$ and set $T_3 := V \setminus (T_1 \sqcup T_2)$ so every edge avoiding $T_3$ hits $A$ and $B$ in two distinct sites of $T_2$, making $\bone_{V \setminus T_1}$ a $2$-cover of $\cN$:
\begin{itemize}[leftmargin=*,nosep]
\item \emph{Orbit 1 ($02, 03, 15, 46$):} $y^{(6)} \Rightarrow T_1 = 45d_1d_2$; $y^{(5)} \Rightarrow T_2 = 60d_3$; $y^{(4)} \Rightarrow A = 01d_4, B = 23d_3d_4$; $T_3 = 123d_4$ ($e \cap T_2 \supseteq \{0, d_3\}$).
\item \emph{Orbit 2 ($02, 04, 16, 35$):} $y^{(4)} \Rightarrow T_1 = 01d_4, A = 56d_1d_2$; $y^{(5)} \Rightarrow T_2 = 34d_1d_3$; $y^{(1)} \Rightarrow B = 23d_2d_3$; $T_3 = 256d_2$ ($d_1 \in e$ and $e \cap \{3, d_3\} \neq \emptyset$).
\item \emph{Orbit 3 ($02, 04, 36, 15$):} $y^{(2)} \Rightarrow T_1 = 01d_3, A = 56d_1d_2$; $y^{(1)} \Rightarrow T_2 = 23d_2d_4$; $y^{(5)} \Rightarrow B = 34d_1d_4$; $T_3 = 456d_1$ ($d_2 \in e$ and $e \cap \{3, d_4\} \neq \emptyset$).
\item \emph{Orbit 5 ($02, 05, 14, 36$):} $y^{(4)} \Rightarrow T_1 = 01d_4, T_2 = 56d_1d_3, A = 23d_2d_3$; $y^{(2)} \Rightarrow B = 34d_1d_2$; $T_3 = 234d_2$ ($e \cap T_2 \supseteq \{d_1, d_3\}$).
\item \emph{Orbit 7 ($03, 04, 16, 25$):} $y^{(1)} \Rightarrow T_1 = 60d_4, T_2 = 45d_1d_3, A = 23d_2d_3$; $y^{(5)} \Rightarrow B = 12d_1d_2$; $T_3 = 123d_2$ ($e \cap T_2 \supseteq \{d_1, d_3\}$).
\end{itemize}

\emph{Subcase 3b (Orbit 4: $02, 05, 13, 46$ — $26/9 < 3$ kill on $\cN \setminus 2$).}
Here Lemma~\ref{lem:c7-toolkit}(6)(b) gives $H_{12} \subseteq \{0\}$, $H_{13} = H_{24} = \emptyset$, and $H_{ij} \subseteq Q_i \cup Q_j$ for the remaining pairs. Contractions at $0$ (doubling $d_1, d_2$), $1$, and $2$ pin $B_3 = 12d_2d_4, B_4 = 34d_1d_2, B_5 = 56d_1d_3$, $B_1 = 06d_3, B_6 = 23d_2d_4, B_7 = 45d_1d_3$, and $B_2 = 01d_4$. Applying Lemma~\ref{lem:basic}(3) to $B_k$ ($k \in \{1, 2, 4, 5, 7\}$) produces $e_k \subseteq B_k \cup \{x_k\}$ where $x_k$ must hit every $B_j$ disjoint from $B_k$, forcing $e_1 \subseteq S_1 := 06d_2d_3$ ($x_1 = d_2$), $e_2 \subseteq S_2 := 01d_1d_4$ ($x_2 = d_1$), $e_4 \subseteq S_4 := 034d_1d_2$ ($x_4 = 0$), $e_5 \subseteq S_5 := 56d_1d_3d_4$ ($x_5 = d_4$), and $e_7 \subseteq S_7 := 45d_1d_3d_4$ ($x_7 = d_4$). All five $e_k$, together with $c_1 := 1356 \in b(C_7)$ and $p_2 := 05d_2, p_3 := 13d_3, p_4 := 46d_4$, survive in proper $3$-ideal $\cN' := \cN \setminus 2$ ($V' := V \setminus \{2\}$). Assign weights $w(d_4) = 4$, $w(0) = w(6) = w(d_2) = w(d_3) = 3$, and $w(1) = w(3) = w(4) = w(5) = w(d_1) = 2$: then $w(V') = 26 < 27 = 3 \cdot 9$. Yet every $T \in b(\cN')$ has $w(T) \ge 9$: let $H := T \cap \{0, 6, d_2, d_3, d_4\}$ ($|H| \ge 1$ by $S_1$; $|H| \ge 3 \implies w(T) \ge 9$).
If $|H| = 2, d_4 \in H$: $w(H) = 7$ forces $T = \{a, d_4\}$ ($a \in S_1$), missing $c_1$ ($a \in \{0, d_2\}$) or $p_2$ ($a \in \{6, d_3\}$).
If $|H| = 2, d_4 \notin H$: $w(H) = 6$ leaves $\le 1$ weight-$2$ vertex $u$: if $6 \notin H$, $p_4$ forces $u = 4$, missing $c_1$; if $6 \in H$, $\{6, 0\}$ misses disjoint $p_3, S_7$, $\{6, d_2\}$ misses $p_3, S_2, S_7$, and $\{6, d_3\}$ misses disjoint $p_2, S_2$.
If $|H| = 1$ ($H = \{a\} \subset S_1$): $\le 2$ weight-$2$ vertices $U$ survive: $a \in \{0, d_2\}$ forces $4 \in U$ ($p_4$) and $U \cap \{1, 3\} \neq \emptyset$ ($p_3$), missing $S_5$; $a = 6$ forces $5 \in U$ ($p_2$) and $U \cap \{1, 3\} \neq \emptyset$ ($p_3$), giving $651$ (misses $S_4$) or $653$ (misses $S_2$); $a = d_3$ forces $4, 5 \in U$ ($p_4, p_2$), missing $S_2$. Thus $\frac{1}{9}w \in Q(b(\cN'))$ gives $26/9 < 3$, contradicting $3$-idealness of $\cN \setminus 2$.

\emph{Subcase 3c (Orbit 6: $Q_a = 03, Q_b = 04, Q_c = 15, Q_d = 26$ — fractional $2$-packing on $7$ sites).}
Here Lemma~\ref{lem:c7-toolkit}(6)(b) gives $H_{ad} = H_{bc} = H_{cd} = \emptyset$, $H_{ab} \subseteq \{0\}$, $H_{ac} \subseteq 0135$, and $H_{bd} \subseteq 0246$. Contractions at $5, 2, 3, 4$ pin $A_1 = 12ab, A_3 = 60c$, $B_1 = 56ab, B_3 = 01d$, $C_3 = 45ad$, $D_3 = 23bc$, and at $0$ (doubling $a, b$) pin $34cd$—which immediately tighten the remaining joint sets to $H_{ab} = \emptyset$ (via $34cd$), $H_{ac} \subseteq 01$ (via $B_3$), and $H_{bd} \subseteq 60$ (via $A_3$). Applying Lemma~\ref{lem:basic}(3) to $A_3$ against disjoint $A_1, C_3$ ($A_1 \cap C_3 = \{a\}$) forces an edge $e_0 \subseteq 06ac$ (and by reflection $e'_0 \subseteq 01bd$); applying Lemma~\ref{lem:basic}(3) to $C_3$ against disjoint $A_3, D_3$ ($A_3 \cap D_3 = \{c\}$) forces an edge $e_1 \subseteq 45acd$. Now set $S := \{6, 0, 1, 3, 4, c, d\}$ ($|S| = 7 < 11$). Because the three global transversals $60c, 01d, 34cd$ lie in $S$ with empty triple intersection, every edge of $\cN$ has $\ge 2$ vertices in $S$, so $\bone_S$ is a $2$-cover of the proper $2$-ideal contraction $\cN / (V \setminus S)$. In a $2$-packing $T \subseteq S$, write $I_v := \bone[v \in T]$ for the indicator of $v \in S$. The four projected pairs $03, 04, 1c, 6d$ (from $a03, b04, c15, d26$) are tight, forcing $I_3 = I_4 = 1 - I_0$, $I_c = 1 - I_1$, and $I_d = 1 - I_6$ (each marginal $1/2$). When $0 \in T$, hitting $b(C_7)$ needs $1$ or $6$, and not both (else $c, d, 3, 4 \notin T$ and $e_1 \subseteq 45acd$ is missed), so $I_1 + I_6 = 1$. When $0 \notin T$, hitting $e_0 \subseteq 06ac$ needs $6$ or $c$, so $I_6 + I_c = I_6 + (1 - I_1) \ge 1 \implies I_6 \ge I_1$, and symmetrically hitting $e'_0 \subseteq 01bd$ gives $I_1 \ge I_6$, forcing $I_1 = I_6$; since $\E[I_1 + I_6 \mid 0 \notin T] = 1$, we get $\Prb[0 \notin T, 1 \in T, 6 \in T] = 1/4 > 0$, yielding the global transversal $T = \{1, 3, 4, 6\} \in b(\cN)$. This kills every root-only $3$-edge and both joint triples at $0$, so vertex $1$ and root $c$ lie in the exact same $3$-edges ($c15$ and possibly $ac1$), contradicting Lemma~\ref{lem:basic}(1).
\end{proof}

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small, >=Stealth]

\begin{scope}[shift={(-4.95, 0)}]
    \node[font=\bfseries\footnotesize] at (0, 3.25) {(a) Pattern~I ($C_9$): two $4$-intervals leave $9$th site $j$};
    \def\R{1.90}
    \foreach \i in {0,...,8} {
        \pgfmathsetmacro{\ang}{90 - \i*40}
        \coordinate (p\i) at (\ang:\R);
    }
    \draw[gray!50, line width=0.9pt] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--(p6)--(p7)--(p8)--(p0);
    \draw[accentblue, line width=2.8pt] (p0)--(p1)--(p2)--(p3);
    \draw[newfill, line width=2.8pt] (p4)--(p5)--(p6)--(p7);
    \draw[accentblue!80!black, dashed, line width=1.1pt] (p0) to[bend right=15] (p2);
    \draw[newfill!80!black, dashed, line width=1.1pt] (p4) to[bend right=15] (p6);
    \foreach \i in {0,...,8} {
        \ifnum\i=8
            \fill[failfill!25, draw=failline, line width=1.2pt] (p\i) circle (0.24);
            \node[font=\scriptsize\bfseries, text=failline] at (p\i) {$j$};
        \else\ifnum\i<4
            \fill[accentblue!18, draw=accentblue, line width=0.9pt] (p\i) circle (0.22);
            \node[font=\scriptsize\bfseries] at (p\i) {\i};
        \else
            \fill[newlight!45, draw=newfill, line width=0.9pt] (p\i) circle (0.22);
            \node[font=\scriptsize\bfseries] at (p\i) {\i};
        \fi\fi
    }
    \node[font=\scriptsize, text=accentblue!90!black] at (2.85, 1.30) {$I_a = \{0,1,2,3\}$};
    \node[font=\scriptsize, text=newfill!90!black] at (-0.25, -2.45) {$I_b = \{4,5,6,7\}$};
    \node[font=\scriptsize, text=failline, align=center] (jlab) at (-3.28, 2.30) {9th site $j \in H$\\delete $j \Rightarrow$ packs $\bone_V$};
    \draw[->, failline, line width=0.8pt] (jlab.south east) -- ($(p8)+(-0.26,0.14)$);
\end{scope}

\draw[gray!35, dashed] (0, -2.85) -- (0, 3.4);

\begin{scope}[shift={(5.30, 0)}]
    \node[font=\bfseries\footnotesize] at (0, 3.25) {(b) Pattern~II ($|D|{=}4, b(C_7)$): $7$-orbit funnel};

    \node[draw=openline, fill=openfill, rounded corners=2pt, minimum width=7.65cm, minimum height=0.72cm, inner xsep=6pt, inner ysep=3pt, align=center, font=\scriptsize] (topbox) at (0, 2.38)
        {$k_{\mathrm{act}} \le 2$ (no twins) \& $k_{\mathrm{act}} = 3$ ($|E_0| \in \{1,2\} \Rightarrow$ Lem.~\ref{lem:basic}(3))\\[1.5pt]$\longrightarrow$ \textbf{Excluded}};

    \node[draw=accentblue, fill=accentblue!10, rounded corners=2pt, minimum width=7.65cm, minimum height=0.62cm, inner xsep=6pt, align=center, font=\scriptsize\bfseries] (midbox) at (0, 1.24)
        {$k_{\mathrm{act}} = 4$ ($E_0 = \emptyset$, $Q_1 \cap Q_2 = \{0\}$): exactly $7$ orbits};

    \draw[->, line width=1.1pt, black!70] (topbox.south) -- (midbox.north);

    \node[preaction={fill=failfill!12}, preaction={pattern=north east lines, pattern color=failline!16}, draw=failline, rounded corners=2pt, minimum width=2.28cm, minimum height=1.68cm, inner sep=4pt, align=center, font=\scriptsize] (orb4) at (0, -0.45)
        {\textbf{Orbit 4}\\[2pt]$5$ forced edges\\avoiding $2$\\$\Rightarrow w(V'){=}26$\\$< 27$ on $\cN \setminus 2$};

    \node[preaction={fill=failfill!12}, preaction={pattern=north east lines, pattern color=failline!16}, draw=failline, rounded corners=2pt, minimum width=2.28cm, minimum height=1.68cm, inner sep=4pt, align=center, font=\scriptsize, left=0.34cm of orb4] (orb1)
        {\textbf{Orbits 1,2,3,5,7}\\[2pt]Pinned $\cN/v$\\$\Rightarrow \bone_{V \setminus T_1}$\\$2$-covers $\cN$\\(Lem.~\ref{lem:basic}(3))};

    \node[preaction={fill=failfill!12}, preaction={pattern=north east lines, pattern color=failline!16}, draw=failline, rounded corners=2pt, minimum width=2.28cm, minimum height=1.68cm, inner sep=4pt, align=center, font=\scriptsize, right=0.34cm of orb4] (orb6)
        {\textbf{Orbit 6}\\[2pt]$2$-pack on $7$-set $S$\\$\Rightarrow T{=}1346$ global\\$\Rightarrow 1, c$ twins\\(Lem.~\ref{lem:basic}(1))};

    \node[draw=newfill!80!black, fill=newfill, text=white, rounded corners=2pt, minimum width=7.65cm, minimum height=0.64cm, inner xsep=6pt, align=center, font=\scriptsize\bfseries] (botbar) at (0, -2.18)
        {All $7/7$ minimal orbits and $k_{\mathrm{act}} \le 3$ excluded (Theorem~\ref*{thm:pat2})};

    \draw[->, line width=1.1pt, black!70] (orb1.north |- midbox.south) -- (orb1.north);
    \draw[->, line width=1.1pt, black!70] (orb4.north |- midbox.south) -- (orb4.north);
    \draw[->, line width=1.1pt, black!70] (orb6.north |- midbox.south) -- (orb6.north);

    \draw[->, line width=1.1pt, black!70] (orb1.south) -- (orb1.south |- botbar.north);
    \draw[->, line width=1.1pt, black!70] (orb4.south) -- (orb4.south |- botbar.north);
    \draw[->, line width=1.1pt, black!70] (orb6.south) -- (orb6.south |- botbar.north);
\end{scope}

\end{tikzpicture}%
}
\caption{Elimination of Patterns~I and~II at $n = 11$. (a)~In Pattern~I over $C_9$, the two $4$-vertex good-edge intervals leave a $9$th site $j \in H$, whose deletion packs $\bone_V$ (Theorem~\ref{thm:pat1}). (b)~In Pattern~II over $b(C_7)$, $k_{\mathrm{act}} \le 3$ collapses directly and the $7$ minimal $E_0 = \emptyset$ orbits fall via Lemma~\ref{lem:basic}(3), the $26/9 < 3$ weighting on $\cN \setminus 2$, and the $7$-site $2$-packing forcing $1$ and $c$ to be twins (Theorem~\ref{thm:pat2}).}
\label{fig:pat12}
\end{figure}

\section{Order \texorpdfstring{$11$}{11}: Elimination of Pattern IV (\texorpdfstring{$|D| = 2, |C| = 2$}{|D| = 2, |C| = 2})}
\label{sec:pat4}

Throughout this section, suppose $\cN = (V, E)$ is a minor-minimal non-$3$-ideal clutter on $n = 11$ vertices with $\min_{e \in E} |e| = 3$ and Pattern~IV minor $\cM = (\cN \setminus \{a, b\}) / \{c, d\} \cong b(C_7)$ on $W = \bZ_7$. Write $D = \{a, b\}$ and $C = \{c, d\}$. Let $L_a, L_b$ be the $a$-private and $b$-private minimum-$3$-edge link graphs on $W \cup \{c, d\}$, with vertex supports $V_a := V(L_a), V_b := V(L_b)$, ordinary traces $U_a := V_a \cap W, U_b := V_b \cap W$, and joint sets $H := \{w \in W : \{a, b, w\} \in \cN_3\}$, $H_C := \{s \in \{c, d\} : \{a, b, s\} \in \cN_3\}$. By Lemma~\ref{lem:basic}(1), $W = U_a \cup U_b \cup H$ and $\{c, d\} \subseteq V_a \cup V_b \cup H_C$. By Lemma~\ref{lem:basic}(5), for every $e \in b(C_7)$ with lift $\tilde{e} \subseteq e \cup \{c, d\}$, $|\tilde{e} \setminus V_a| \ge 2$: hence (i)~$c, d \in V_a \implies 4|U_a| \le 14 \implies |U_a| \le 3$, and (ii)~$|\{c, d\} \cap V_a| \ge 1 \implies W \setminus U_a$ contains a $C_7$-edge ($|U_a| \le 5$). Put $\cK_a := (\cN \setminus b) / \{c, d\}$, $\cK_b := (\cN \setminus a) / \{c, d\}$, and $\cK := \cN / \{c, d\}$.

\begin{proposition}[Five-front collapse of Pattern~IV]
\label{prop:pat4-collapse}
In Pattern~IV, up to $a \leftrightarrow b$ and $c \leftrightarrow d$ symmetry:
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item $\{a, c, d\}$ and $\{b, c, d\}$ cannot both belong to $\cN_3$; without loss of generality $\{b, c, d\} \notin \cN_3$.
\item Neither root can be unanchored without a singleton: both $\cK_a$ and $\cK_b$ contain either a singleton ($\{a\}$ or $\{b\}$) or a unique projected anchor ($\{a, u\}$ or $\{b, v\}$), possibly arising from an original $4$-edge $\{a, c, d, u\}$ or $\{b, c, d, v\}$.
\item If $\{a, c, d\}, \{b, c, d\} \notin \cN_3$, then the projected anchors $u, v$ are distinct ($u \neq v$), $H_C = \emptyset$ and $H \subseteq e$ whenever $e \in P_a \cap P_b$, and every case with $c, d \in V_a \cap V_b$ (case $(2, 2)$), or $c, d \in V_a, d \in V_b, c \notin V_b$ (case $(2, 1)$), or $d \in V_a \cap V_b, c \in H_C \setminus (V_a \cup V_b)$ (the shared-special joint case) is excluded.
\end{enumerate}
Consequently, every surviving Pattern~IV clutter falls into exactly one of three regimes: the \emph{Apex Regime} ($\{a, c, d\} \in \cN_3$, $\{b, c, d\} \notin \cN_3$, with $b$ anchored at $v$ either via $\{b, d, v\} \in \cN_3$ with $c$ nonadjacent to $b$ in $\Gamma$, or via $\{b, c, d, v\} \in \cN_4$ with $c, d \notin V_b$); the \emph{Virtual-Anchor Regime} ($\{a, c, d\}, \{b, c, d\} \notin \cN_3$, $c, d \notin V_b$, with $\{b, c, d, v\} \in \cN_4$); or the \emph{Split-Special Regime} ($\{a, c, d\}, \{b, c, d\} \notin \cN_3$, $c \in V_a \setminus V_b, d \in V_b \setminus V_a$, with actual anchors $acu, bdv$ and $u \neq v$).
\end{proposition}

\begin{proof}
(1) If $\{a, c, d\}, \{b, c, d\} \in \cN_3$, then $c, d \in V_a \cap V_b$ gives $|U_a|, |U_b| \le 3$, so $W = U_a \cup U_b \cup H$ supplies $w_0 \in H$, making $\{a, b, c, d\}$ a $K_4$ in $\Gamma$, contradicting Lemma~\ref{lem:del-count}(2).

(2) Suppose $b$ has neither $\{b, c, d\} \in \cN_3$ nor a projected $2$-edge $\{b, v\}$ in $\cK_b$ (so $c, d \notin V_b$ and $\{b, c, d, w\} \notin \cN_4$ for all $w \in W$). By Lemma~\ref{lem:c7-toolkit}(2) on $\cK_b$, $U_b$ is contained in a single nonadjacent pair $Q_b$, and $\{c, d\} \subseteq V_a \cup H_C$. Set $R_b := W \setminus (U_a \cup H) \subseteq Q_b$. We check $|U_a| \le 6$: if $\{c, d\} \cap V_a \neq \emptyset$, Lemma~\ref{lem:basic}(5) gives $|U_a| \le 5$; if $c, d \notin V_a$ and $\cK_a$ is unanchored, $|U_a| \le 2$; if $c, d \notin V_a$ and $\{a, c, d, u\} \in \cN_4$, then $U_a = W$ would force $\{a, u, w\} \in \cN_3$ for all $w \notin N_{C_7}[u]$, so deleting a remote $p$ leaves $a$ adjacent to all remaining $W \cup \{c, d\}$ (as $c, d \in H_C$), making $E_a$ miss a lift avoiding $p$. If $R_b = \emptyset$, pick $w_1 \in H \setminus U_a$ ($|H \setminus U_a| = 7 - |U_a| \ge 1$); on $\cN \setminus w_1$, $E_a$ excludes $c, d$ and $W \setminus \{w_1\}$, leaving $\{w_1\}$ to hit $b(C_7)$, impossible. If $R_b \neq \emptyset$, pick $q \in R_b \subseteq Q_b$; on $\cN \setminus q$, $E_a$ excludes $c, d, U_a, H$, so $(T \cap W) \cup \{q\} \subseteq Q_b$ hits $b(C_7)$, contradicting nonadjacency of $Q_b$.

(3) Assume $\{a, c, d\}, \{b, c, d\} \notin \cN_3$, so $\cK = \cN / \{c, d\}$ has unique projected anchors $u, v$ with $P_a = \{u(u-1), u(u+1)\}$ and $P_b = \{v(v-1), v(v+1)\}$ by Lemma~\ref{lem:c7-toolkit}(3). Whenever $e \in P_a \cap P_b$, $|P_a \cup P_b| \le 3 < 7$ gives a common-bad $f$, so Lemma~\ref{lem:c7-toolkit}(5) forces $H_C = \emptyset$ and $H \subseteq e$.
\begin{itemize}[leftmargin=*,nosep]
\item \emph{Shared anchor $u = v$:} Applying the preceding sentence to both edges of $P_a = P_b$ gives $H_C = \emptyset$ and $H \subseteq \{u\}$. Every site in $S := \{u + 2, u + 3, u + 4, u + 5\}$ and each of $c, d$ lies in an actual $3$-edge through $u$ with $a$ or $b$. On $\cN / u$ with $y := \bone_{V \setminus \{u\}} + \bone_a + \bone_b$ (valid since $D$ hits every $3$-edge), tight $2$-edges pin every $z \in S \cup \{c, d\}$ onto $E_a^c$ or $E_b^c$ (each complement has mass at most $1/3$ whenever that root has a witness in $S \cup \{c, d\}$, so the remaining event avoids all of $S \cup \{c, d\}$ with mass at least $1/3$), missing the lift of $\{u, u + 2, u + 3, u + 5\} \in b(C_7)$. Hence $u \neq v$.
\item \emph{Case $(2, 2)$ ($c, d \in V_a \cap V_b$):} By Lemma~\ref{lem:basic}(5), $|U_a|, |U_b| \le 3$, so $H \neq \emptyset$ and $a \sim b$ in $\Gamma$. By $K_4$-freeness, $u \notin U_b \cup H$ and $v \notin U_a \cup H$, so $u \in R_a := U_a \setminus (U_b \cup H)$ and $v \in R_b$. Moreover $u, v$ are nonadjacent in $C_7$ (else pick $w$ with $uv \in L(w)$ and give capacity $2$ to $a, b$ on $\cK / w$: $uv$ excludes $a, b$, missing $\{a, b, t\}$ for $t \in H$). Deleting $p \in R_a$ (nonempty since $u \in R_a$) and inspecting $E_b$ excludes $c, d, U_b, H$, forcing $(T \cap W) \cup \{p\} \subseteq R_a$ to hit $b(C_7)$, so $R_a$ (and symmetrically $R_b$) contains a $C_7$-edge. Steps~2--3 of Theorem~\ref{thm:n10-1contr} then apply verbatim with $\{c, d\}$ replacing $c$ (both pinned to $E_a^c$ on $\cN / u$ under $\bone_{V \setminus \{u\}} + \bone_a$; at $v = 3$, both $bc3$ and $bd3$ use only anchor $3$, so $2, 4 \in U_b$ still force a $b$-private $3$-edge in $\{b, 2, 3, 4\}$), excluding both distances $2$ and $3$.
\item \emph{Case $(2, 1)$ ($c, d \in V_a$, $d \in V_b$, $c \notin V_b$):} Here $|U_a| \le 3$, and $acu, adu, bdv \in \cN_3$ ($u \neq v$). First, $u \in U_b \cup H$: otherwise on $\cN / u$ with $y = \bone_{V \setminus \{u\}} + \bone_a$, tight $ac, ad, az$ ($z \in N_{L_a}(u)$) put $c, d, N_{L_a}(u)$ onto $E := E_a^c$ ($1/3$); tight $bdv$ excludes $b$ on $E$, putting $H$ onto $E$; then on $F := E^c \cap E_b$ ($1/3$), $c, d, H, N_{L_a}(u), U_b$ are all absent, leaving $T \cap W \subseteq \{u - 1, u + 1\}$, missing the lift of $\{u, u + 2, u + 3, u + 5\} \in b(C_7)$. Next, since $u \in U_b \cup H$ gives $b \sim u$, any $a \sim b$ completes $K_4 = \{a, b, d, u\}$; thus $H = H_C = \emptyset$ and $u \in U_b$. Since $|U_a| \le 3$, $|W \setminus U_b| = |U_a \setminus U_b| \le 2$, while Lemma~\ref{lem:basic}(5) at $b$ forces $W \setminus U_b$ to contain a $C_7$-edge $xy$, so $U_a = \{u, x, y\}$, $U_b = W \setminus \{x, y\}$, and $aux, auy \in \cN_3$. Now contract $v \in W \setminus U_a$ with $y = \bone_{V \setminus \{v\}} + \bone_b$: if $buv \in \cN_3$, tight $bd, bu$ put $d, u$ onto $E_b^c$, violating tight $adu$; otherwise $b(v-1)(v+1) \in \cN_3$ with $u \in \{v - 1, v + 1\}$—normalize $u = 0, v = 6$, put $\{z_1, z_2\} := \{1, 2, 3, 4\} \setminus \{x, y\}$, so $b6z_1, b6z_2 \in \cN_3$. In $\cN / 6$, $d, z_1, z_2$ lie on $E := E_b^c$, where tight $ad0$ excludes $a, 0$ and tight $ac0, a0x, a0y$ force $c, x, y$ onto $E$; thus on $E^c$ ($2/3$), $c, d, x, y, z_1, z_2$ are all absent, missing the lift of $\{6, 1, 2, 4\} \in b(C_7)$.
\item \emph{Shared-special joint case ($c \in H_C \setminus (V_a \cup V_b), d \in V_a \cap V_b$):} By $K_4$-freeness on $\{a, b, d, u\}$ ($abc, adu, bdv \in \cN_3$), $u \notin U_b \cup H$. On $\cN / u$ with $y = \bone_{V \setminus \{u\}} + \bone_a$, $d$ and $N_{L_a}(u)$ lie on $E := E_a^c$, tight $bdv$ excludes $b$ on $E$, whence $abc$ and $H$ force $c$ and $H$ onto $E$; then on $F := E^c \cap E_b$ ($1/3$), $c, d, H, N_{L_a}(u), U_b$ are absent, leaving $T \cap W \subseteq \{u - 1, u + 1\}$, missing the lift of $\{u, u + 2, u + 3, u + 5\}$.
\end{itemize}
Checking the remaining cases of $\{a, c, d\} \in \cN_3$ vs.\ $\notin \cN_3$ yields exactly the Apex, Virtual-Anchor, and Split-Special Regimes. Indeed, when $\{a, c, d\} \in \cN_3$ and $\{b, c, d\} \notin \cN_3$, if $d \in V_b$ then $c$ cannot be adjacent to $b$ in $\Gamma$: if $c \in V_b$, then $c, d \in V_a \cap V_b$ gives $|U_a|, |U_b| \le 3$ and hence $H \neq \emptyset$, completing $K_4 = \{a, b, c, d\}$; if $c \in H_C$ (so $abc \in \cN_3$), then $\{a, b, c, d\}$ is already a $K_4$ in $\Gamma$.
\end{proof}

\begin{proposition}[Apex Regime extinction — actual and virtual anchors unified]
\label{prop:pat4-B2}
The Apex Regime ($\{a, c, d\} \in \cN_3$, $\{b, c, d\} \notin \cN_3$, with $b$ anchored at $v$ via $\{b, d, v\} \in \cN_3$ and $c$ nonadjacent to $b$ in $\Gamma$, or via $\{b, c, d, v\} \in \cN_4$ with $c, d \notin V_b$) is impossible.
\end{proposition}

\begin{proof}
Since $c, d \in V_a$, Lemma~\ref{lem:basic}(5) gives $|U_a| \le 3$ ($|h \setminus U_a| \ge 2$ for all $h \in b(C_7)$). Note first that in both subcases, $R_b := W \setminus (U_a \cup H) \subseteq U_b$ and $R_a \setminus N_{L_a}(c)$ (where $R_a := U_a \setminus (U_b \cup H)$) both contain a $C_7$-edge: for $R_b$, delete $w_1 \in H \setminus U_a$ if $R_b = \emptyset$ or $p \in R_b$ otherwise and inspect $E_a$; for $R_a \setminus N_{L_a}(c)$, since $c \notin V_b$, on $\cN / c$ with $y = \bone_{V \setminus \{c\}} + \bone_a$, tight $ad$ and $ax$ ($x \in N_{L_a}(c)$) force $d$ and $N_{L_a}(c)$ onto $E := E_a^c$, tight $bdv$ (actual or projected from $bcdv$) excludes $b$ on $E$, whence $H$ lies on $E$ and $F := E^c \cap E_b$ ($1/3$) leaves $T \cap W \subseteq R_a \setminus N_{L_a}(c)$ hitting $b(C_7)$. (In the virtual $bcdv$ subcase, the same $\cN/c$ law kills $abc \in \cN_3$ since tight $ab$ would put $b$ on $E$, so $H_C = \emptyset$ by $c \leftrightarrow d$ symmetry, and both $R_a \setminus N_{L_a}(c)$ and $R_a \setminus N_{L_a}(d)$ contain $C_7$-edges.)

\emph{Case 1 ($v \notin U_a \cup H$).}
Every $3$-edge through $v$ contains $b$, so $y := \bone_{V \setminus \{v\}} + \bone_b$ is a $3$-cover of $\cN / v$. Tight $bz$ ($z \in N_{L_b}(v) \cap W$) and tight $bd$ (actual) or surviving $bcd$ (virtual, which still forces $T \cap \{c, d\} \neq \emptyset$ whenever $b \notin T$) force $N_{L_b}(v) \cap W$ onto $E_b^c$ ($1/3$) and $T \cap \{c, d\} \neq \emptyset$ on $E_b^c$, so tight $acd$ excludes $a$ on $E_b^c$ (giving $E_a \subseteq E_b$, with $c, d \notin T$ on $E_a$). On $E_b^c$, $a, b \notin T$ forces $H$ onto $E_b^c$ (absent on $E_a$); every $w \in U_a$ is excluded on $E_a$ (since $v \notin U_a$, every $a$-private $3$-edge avoids $v$ and survives tight in $\cN / v$); and every $z \in U_b \setminus N_{C_7}[v]$ lies in $N_{L_b}(v)$ (absent on $E_a \subseteq E_b$). Thus on $E_a$ ($1/3$), $c, d \notin T$ and $T \cap W \subseteq \{v - 1, v + 1\}$, missing the lift of $\{v, v + 2, v + 3, v + 5\} \in b(C_7)$.

\emph{Case 2 ($v \in U_a \cup H$).}
We first prove $H = H_C = \emptyset$ and $v \in U_a \cap U_b$. In the actual $bdv$ subcase, any $H \cup H_C \neq \emptyset$ gives $a \sim b$, completing $K_4 = \{a, b, d, v\}$, impossible; hence $H = H_C = \emptyset$ and $v \in U_a \cap U_b$. In the virtual $bcdv$ subcase, we already have $H_C = \emptyset$: if $v \in H$, then $abv, acd, bcdv$ survive in the proper $5$-vertex deletion minor $\cN[\{a, b, c, d, v\}]$ with covering number $\ge 2$, whose all-halves blocker vector gives $5/2 < 3$, impossible; hence $v \in U_a \setminus H$, and $v \in U_b$ (else $U_b \subseteq \{v - 1, v + 1\}$ contradicts $R_b$ containing a $C_7$-edge). Since $|U_a| \le 3$, $v \in U_a \cap U_b$, and $R_a \subseteq U_a \setminus (U_b \cup H)$ contains a $C_7$-edge (size $\ge 2$), we have $U_a = R_a \sqcup \{v\}$ (disjoint from $H$); hence any $a$-private triple through $v$ avoiding $c, d$ has the form $avx$ with $x \in R_a$. If some $t \in H$ existed in the virtual subcase: if $acv$ (or $adv$) $\in \cN_3$, weights $w(a) = w(c) = 2$ and $1$ on $b, d, v, t$ on $\cN[\{a, b, c, d, v, t\}]$ give $8/3 < 3$; otherwise $avx \in \cN_3$ for some $x \in R_a$, and weights $w(a) = 2$ and $1$ on $b, c, d, v, x, t$ on $\cN[\{a, b, c, d, v, x, t\}]$ give $8/3 < 3$ (every $T$ avoiding $a$ hits disjoint $cd, vx, bt$). Thus $H = H_C = \emptyset$ in both subcases.

Normalize $v = 0$. Since $|U_a| \le 3$, $0 \in U_a \cap U_b$, and $R_a \setminus N_{L_a}(c)$ contains a $C_7$-edge $xy$, we have $U_a = \{0, x, y\}$, $U_b = W \setminus \{x, y\}$, and $x, y \notin N_{L_a}(c)$ (and $x, y \notin N_{L_a}(d)$ in the virtual subcase). Since $|h \setminus U_a| \ge 2$ for all $h \in b(C_7)$, up to reflection fixing $0$ only two shapes occur: Shape~1 ($xy = 12$, $\{z_1, z_2\} := \{3, 5\}$) or Shape~2 ($xy = 34$, $\{z_1, z_2\} := \{2, 5\}$). In both shapes, $b0z_1, b0z_2 \in \cN_3$ (Lemma~\ref{lem:c7-toolkit}(3)) and $h_1 := 0xz_1z_2, h_2 := 0yz_1z_2 \in b(C_7)$.
\begin{itemize}[leftmargin=*,nosep]
\item \emph{Subcase 2a (by symmetry $a0x \in \cN_3$):} On the proper $3$-ideal deletion minor $\cN[S_8]$ on $S_8 := \{0, b, a, x, c, d, z_1, z_2\}$, set weights $w(0) = 3$, $w(b) = 2$, and $w = 1$ on $\{a, x, c, d, z_1, z_2\}$, summing to $11 < 12$. Every transversal $T$ has $w(T) \ge 4$ ($0, b \in T \implies 5$; $0 \in T, b \notin T$ hits $acd$; $b \in T, 0 \notin T$ hits $acd$ if $x \in T$, else forces $a$ and hits $\tilde{h}_1$; $0, b \notin T$ forces $z_1, z_2$, hits $bd0$ or $bcd0$ in $\{c, d\}$, and hits $a0x$), contradicting $3$-idealness ($11/4 < 3$).
\item \emph{Subcase 2b ($a0x, a0y \notin \cN_3$):} Then without loss of generality $ad0 \in \cN_3$ (in the actual $bd0$ subcase, $ac0$ would make $K_4 = \{a, c, d, 0\}$; in the virtual subcase, by $c \leftrightarrow d$ symmetry). If $adx$ (or $ady$) $\in \cN_3$ (only possible in the actual $bd0$ subcase), weights $w(0) = w(d) = 3$, $w(a) = w(b) = 2$, and $w = 1$ on $\{c, x, z_1, z_2\}$ on $\cN[S_8]$ sum to $14 < 15$. Every $T \in b(\cN[S_8])$ has $w(T) \ge 5$: if $0, d \in T$ then $w(T) \ge 6$; if $0 \in T, d \notin T$ then hitting $adx$ selects either $a$ ($+2$) or $x$ together with $c$ from $acd$ ($+1+1$); if $d \in T, 0 \notin T$ then either $b \in T$ ($+2$) or $b0z_1, b0z_2$ force both $z_1, z_2 \in T$ ($+1+1$); and if $0, d \notin T$ then $bd0$ forces $b \in T$ ($+2$), $ad0$ forces $a \in T$ ($+2$), and $\tilde{h}_1 \subseteq \{0, x, z_1, z_2, c, d\}$ hits $\{c, x, z_1, z_2\}$ ($+1$). This yields $14/5 < 3$, contradicting $3$-idealness of $\cN[S_8]$. Otherwise $axy \in \cN_3$: on proper $3$-ideal $\cN / 0$ with $3$-cover $y = \bone_{V \setminus \{0\}} + \bone_a + \bone_b$, weights $w(b) = 4$, $w(d) = w(z_1) = w(z_2) = w(c) = 2$, $w(a) = w(x) = w(y) = 1$ ($0$ elsewhere) satisfy $y^T w = 20 < 21$ while every $T \in b(\cN / 0)$ has $w(T) \ge 7$ ($b, d \in T$ hits $axy$; $b \in T, d \notin T$ forces $a$ via $ad$ and hits $\tilde{h}_1 \setminus 0, \tilde{h}_2 \setminus 0$; $b \notin T$ forces $z_1, z_2$, hits $bd$ or $bcd$, and hits $axy$), giving $20/7 < 3$, contradiction. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Virtual-Anchor Regime extinction]
\label{prop:pat4-A4c}
The Virtual-Anchor Regime—where $\{a, c, d\}$ and $\{b, c, d\}$ are not in $\cN_3$, $c, d \notin V_b$, and $\{b, c, d, v\} \in \cN_4$ supplies $b$'s anchor $v \neq u$—is impossible.
\end{proposition}

\begin{proof}
Each special $s \in \{c, d\}$ has minimum witnesses only among $\{asu, abs\}$ (possibly both; $u$ itself may be virtual from $acdu$ if both specials have only joint witnesses). Pick a remote $p \in W \setminus (N_{C_7}[u] \cup N_{C_7}[v])$ and take an augmented all-ones $3$-packing of $\cN \setminus p$. The events $E_a$ and $E_b$ are disjoint: if $H_C \neq \emptyset$ this is immediate; otherwise $acu, adu \in \cN_3$ survive and $|U_a| \le 3$, and on $E_a \cap E_b$, $c, d, u$ and every surviving ordinary site except possibly $v$ (freed only if a $b$-spoke lost $p$) are excluded, leaving $\{p, v\}$ nonadjacent in $C_7$. On $E_a$, both $c, d$ are absent, so surviving $bcdv$ forces $v$ throughout $E_a$, proving $v \notin U_a \cup H$ (any witness for $v$ in $U_a \cup H$ survives $p$ and would exclude $v$ on $E_a$). By Lemma~\ref{lem:basic}(1), every $3$-edge through $v$ has the form $bvz$ ($z \in Z \subseteq W$).
\begin{itemize}[leftmargin=*,nosep]
\item \emph{Both specials share a witness type with at least one joint ($abc$ or $abd$):} Then $E_c = E_d = (E_a \sqcup E_b)^c$ on $\cN \setminus p$ (if $c$ has $abc$ and $d$ also has $abd$, both equal $(E_a \sqcup E_b)^c$ directly; if $c$ has $abc$ and $acu$ while $d$ has $adu$, then tight $abc$ puts $E_c = (E_a \sqcup E_b)^c$, tight $acu$ puts $E_u = E_b$, and tight $adu$ puts $E_d = E_c = (E_a \sqcup E_b)^c$). On $E_a$, $c, d, H$, $U_a$, and $Z$ (via $v \in T$) are absent, so $T \cap W \subseteq N_{C_7}[v]$ (or $N_{C_7}[v] \cup \{u\}$ if $u$ is virtual and $aup$ is its sole $3$-edge) contains a $b$-good edge (as $v \in T$ and $p$ is remote, hitting all of $\cN$ with $a$); symmetrically on $E_b$, $u \in T$ (forced by tight $acu$ or surviving $acdu$) and $p \notin N_{C_7}[u]$ exclude $N_{L_a}(u) \cap W$ along with $c, d, H, U_b$, so $T \cap W \subseteq N_{C_7}[u]$ (or $N_{C_7}[u] \cup \{v\}$) contains an $a$-good edge (hitting all of $\cN$ with $b$). Adjoining $p$ on $(E_a \sqcup E_b)^c$ packs $\bone_V$ on $\cN$, contradiction.
\item \emph{Both specials have only $a$-star witnesses ($acu, adu \in \cN_3, H_C = \emptyset$):} Contract $v$ and double $b$ ($y = \bone_{V \setminus \{v\}} + \bone_b$). Tight $bz$ ($z \in Z$) pins $Z$ onto $E_b^c$ ($1/3$). Tight $acu, adu$ synchronize $E_c = E_d$, and projected $bcd$ forces both onto $E_b^c$, excluding $a, u$ on $E_b^c$, hence putting $H$ onto $E_b^c$. On $E_a \subseteq E_b$, $b$ is present while $c, d, U_a, H, Z$ are absent, leaving $T \cap W \subseteq \{v - 1, v + 1\}$, missing the lift of $\{v, v + 2, v + 3, v + 5\} \in b(C_7)$.
\item \emph{Disjoint witness types (without loss of generality $acu$ sole witness at $c$, $abd$ sole witness at $d$):} On $\cN / v$, double every $z \in Z$ (compensating all $bvz$). Tight $bcd$ and $abd$ identify $E_a = E_c$ ($1/3$); surviving $acu$ must be hit on their common complement ($2/3$), forcing $y(u) \ge 2$, so $u \in Z$, i.e., $buv \in \cN_3$. Now contract $d$ and double $a$ (compensating $abd$): tight $ab$ puts $b$ on $E_a^c$, where tight $bcv$ excludes $c, v$, whereupon surviving $acu$ forces $u$—hitting tight $buv$ twice ($b, u \in T$), contradiction. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Split-Special Regime extinction — complete closure of Pattern~IV]
\label{thm:pat4-A4a}
The Split-Special Regime—where $\{a, c, d\}$ and $\{b, c, d\}$ are not in $\cN_3$, $c \in V_a \setminus V_b$, $d \in V_b \setminus V_a$, and actual anchors $acu, bdv$ satisfy $u \neq v$—is impossible. Consequently, Pattern~IV is completely excluded at $n = 11$.
\end{theorem}

\begin{proof}
We proceed in five steps (see Figure~\ref{fig:pat34}(a) for the two main detour geometries). By Lemma~\ref{lem:c7-toolkit}(4), the four triples $B_i := \{b, u, i\}$ ($i \in \{u - 1, u + 1\}$) and $A_j := \{a, v, j\}$ ($j \in \{v - 1, v + 1\}$) are global transversals of $\cN$. Call $\{a, u - 1, u + 1\}$ (if present) the \emph{$a$-detour}, and $\{b, v - 1, v + 1\}$ the \emph{$b$-detour}; all other ordinary private triples are \emph{spokes} at $u$ or $v$. Whenever $E_a$ and $E_b$ are disjoint unit events in a $3$-packing, we write $E_F := (E_a \sqcup E_b)^c$ for the complementary unit event.

\emph{Step 1 (No cross-private $auv, buv$; adjacent anchors excluded; $u \notin U_b, v \notin U_a$; $|H_C| \le 1$).}
Suppose $auv \in \cN_3$. If $u \in U_b \cup H$, pick a neighbor $p$ of $u$ outside $N_{C_7}[v]$ and delete $p$: tight $acu, auv$ give $E_c = E_v$, so tight $bdv$ excludes $c, d$ on $E_b$, while $u$ keeps its $b$-private or joint witness intact (as $p \notin N_{C_7}[v]$), forcing $E_b = E_a$ via tight $acu$ and hence excluding $U_a \setminus N_{C_7}[u]$ as well as $U_b \cup (H \setminus \{p\})$ on $E_b$; thus restoring $p$ stays inside the nonadjacent pair $N_{C_7}(u)$, impossible. If $u \notin U_b \cup H$, contract $u$ and double $a$: tight $ac, av$ and $a$-spokes put $c, v, N_{L_a}(u)$ onto $E_a^c$ ($1/3$), tight $bdv$ excludes $b, d$ on $E_a^c$, putting $H$ onto $E_a^c$, so on $E_b \subseteq E_a$, $c, d, U_b, H, N_{L_a}(u)$ are absent, leaving only $N_{C_7}(u)$ to hit $b(C_7)$, impossible. Symmetrically $buv \notin \cN_3$. If $uv \in E(C_7)$, then $\{u, v\}$ is a global $2$-transversal by Lemma~\ref{lem:c7-toolkit}(4), forcing $auv$ or $buv \in \cN_3$ by Lemma~\ref{lem:basic}(3), contradiction. Thus $u, v$ are nonadjacent: normalize $u = 0, v \in \{2, 3\}$. Since $a0v, b0v \notin \cN_3$ and $0 \notin N_{C_7}(v)$, $v \notin N_{C_7}(0)$, we have $0 \notin U_b$ and $v \notin U_a$. Moreover, $abc, abd$ cannot both lie in $\cN_3$ (else deleting a remote $p$ synchronizes $E_c = E_d$, forcing $E_a = E_v$ and $E_b = E_0$, with $E_a$ containing a $b$-good edge and $E_b$ an $a$-good edge, so restoring $p$ on $E_c = E_d$ packs $\bone_V$). Thus $|H_C| \le 1$.

\emph{Step 2 (Both detours at $v = 2$ excluded — for all $H$, empty or nonempty).}
Suppose $v = 2$ with both $a61, b13 \in \cN_3$ (Figure~\ref{fig:pat34}(a), left). Contract $\{c, d, 6, 3\}$: no singleton arises (every core edge retains $\ge 2$ sites; every $a$-edge avoiding $0$ contains $1$, every $b$-edge avoiding $2$ contains $1$). In the proper $2$-ideal minor $\cN / \{c, d, 6, 3\}$, the $6$ tight pairs $a0, a1, b1, b2, 14$ (from $6134 \in b(C_7)$), $15$ (from $1356 \in b(C_7)$) partition the ground set into two global transversals $012$ and $ab45$ (so $H_C = \emptyset$, $H \subseteq 012$). By Lemma~\ref{lem:basic}(3) on $012$, some edge $e \in E(\cN)$ has at most one vertex outside $012$; since $e$ hits the disjoint global transversal $ab45$, its sole outsider lies in $ab45$ and cannot be $4$ or $5$ (as $0124, 0125 \notin b(C_7)$, and $e$ would avoid $D = \{a, b\}$), forcing without loss of generality $a01$ or $a012 \in E(\cN)$. Delete $p \in \{4, 5\}$: $E_a, E_b$ are disjoint ($p$ remote). Tight $a61, b13$ force $E_1 = E_F$, $E_6 = E_b$, $E_3 = E_a$; on $E_b$, $2$ is absent ($bd2$) so $a01/a012$ forces $E_0 = E_b$, hence $E_c = E_F$, and all $a$-spokes and surviving $H$ occur on $E_F$. Since $A_3 = a23$ and $B_6 = b06$ are global transversals, if $d$ ever occurred on $E_F$ then restoring $p$ gives a third disjoint transversal $V \setminus (A_3 \sqcup B_6)$; thus $E_d = E_a$, $E_2 = E_F$, and all $b$-spokes occur on $E_a$. Each of $4, 5$ therefore lies deterministically on either $E_a$ or $E_F$ across both deletions: if they land on opposite events, restoring each on its own event gives $3$ disjoint global transversals $A^*, B^*, F^*$; if they land on the same event (say $A^*$), restoring $4$ or $5$ on $E_F$ shows every edge avoiding $F^*$ hits $A^*$ at both $4$ and $5$, making $\bone_{V \setminus B^*}$ a $2$-cover, contradicting Lemma~\ref{lem:basic}(3).

\emph{Step 3 (The case $H = \emptyset$).}
Suppose $H = \emptyset$. By Step~1, $0 \notin U_b \cup H$, so contracting $0$ and doubling $a$ puts $c$ and all $a$-spoke tips onto $E_a^c = E_b$ (if $E_a \cap E_b \neq \emptyset$, $c, d$ and all $W$ outside $61$ are excluded, missing a core lift); hence $a$-spoke tips avoid $U_b$, and symmetrically $b$-spoke tips avoid $U_a$. Thus $V_a$ and $V_b$ can intersect only at $1$ when $v = 2$ (requiring both detours $a61, b13$, already excluded by Step~2). Hence $V_a \cap V_b = \emptyset$. Each link graph $L_a, L_b$ is bipartite (by $2$-idealness of $\cN / a, \cN / b$) and connected (an isolated detour component would create twin endpoints), partitioning $V$ into $\{a\}, I_1, I_2$ on the $a$-side and $\{b\}, J_1, J_2$ on the $b$-side.
\begin{itemize}[leftmargin=*,nosep]
\item If $H_C = \emptyset$: form the $3 \times 3$ bipartite graph joining an $a$-class to a $b$-class when their union hits $\cN$. Contracting $a$ and doubling either $a$-link side shows each $a$-link side has degree $\ge 2$ (scaled mass $2$ against unit $b$-classes); symmetrically every class has degree $\ge 1$, so Hall's condition holds, giving $3$ disjoint global transversals partitioning $V$.
\item If without loss of generality $abc \in \cN_3$: write $C_a$ for the $a$-link side containing $c$ and $U'_a$ for the side containing $0$. Contracting $a$ and doubling $C_a$ pairs $U'_a$ with $\{b\}$ (since $ac0, abc$ force $b$ onto $C_a^c$, i.e., onto the $U'_a$-event) and pairs $C_a$ with \emph{both} $b$-link sides. Finally, $\{a\}$ pairs with a $b$-link side: if the $b$-detour exists, the $v$-side contains a $v$-neighbor (global with $a$); if not, the $v$-side is $\{v\}$, and contracting $v$ while doubling its opposite side pairs $\{a\}$ with that opposite side on $E_a$. These $3$ disjoint pairs partition $V$.
\end{itemize}
Hence $H \neq \emptyset$ from now on.

\emph{Step 4 (Detour-free branch excluded for $H \neq \emptyset$).}
Suppose neither detour $a61$ nor $b(v-1)(v+1)$ belongs to $\cN_3$. Write $S_a := N_{L_a}(0) \cap W$ and $S_b := N_{L_b}(v) \cap W$, so $W = \{0, v\} \cup S_a \cup S_b \cup H$. Notice first that whenever $0 \in H$, contracting $0$ and doubling $a$ forces $E_b = E_c = E_a^c$ ($ac0, ab0$ tight), whence $S_a \cap S_b = \emptyset$ unconditionally.
\begin{itemize}[leftmargin=*,nosep]
\item \emph{$0, v \notin H$ and $H_C = \emptyset$:} On $\cN / a$ with $3$-cover $y_a := \bone_{V \setminus \{a\}} + \bone_0 + \bone_H$, tight $bw$ ($w \in H$) puts $H$ onto $E_b^c$ ($2/3$), tight $bdv$ partitions $\Omega = E_b \sqcup E_d \sqcup E_v$, and tight $c0$ puts $c$ onto $E_0^c$. On $E_b \cap E_0$, $c, d, v, H, S_a, S_b$ are all absent, leaving $\{0\}$ to miss the lift of $1356 \in b(C_7)$; thus $E_b = E_c = E_0^c$, proving $S_a \cap H = S_a \cap S_b = \emptyset$ and yielding global $T_A := \{b, c\} \cup S_a$. Symmetrically $\cN / b$ gives $S_b \cap H = \emptyset$ and global $T_B := \{a, d\} \cup S_b$; then $E_v$ on $\cN / a$ gives global $T_H := \{0, v\} \cup H$, partitioning $V = T_A \sqcup T_B \sqcup T_H$.
\item \emph{$0, v \notin H$ and without loss of generality $abc \in \cN_3$:} On $\cN / a$ with $y_a := \bone_{V \setminus \{a\}} + \bone_0 + \bone_{H \cup \{c\}}$, tight $bw$ ($w \in H \cup \{c\}$) excludes $H \cup \{c\}$ on $E_b$, forcing $0 \in T$ on $E_b$ (via $c0$) and leaving $T \cap W = \{0\}$, missing the lift of $1356$.
\item \emph{Without loss of generality $0 \in H$:} By $K_4$-freeness, $abc \notin \cN_3$, $H \cap S_a = \emptyset$, and $S_a \cap S_b = \emptyset$ as noted above. If $v \notin H$ and $abd \in \cN_3$, deleting a remote $p$ forces $E_b = E_c$ and $E_a = E_v$, leaving $\{v, p\}$ nonadjacent on $E_a$. If $v \notin H$ and $H_C = \emptyset$, no-twins gives $J := H \setminus \{0\} \neq \emptyset$ and $S_b \neq \emptyset$; on $\cN / a$ with $y_a = \bone_{V \setminus \{a\}} + \bone_0 + \bone_J$, we get global $T_A = \{b, c\} \cup S_a$ and $T_H = \{v\} \cup H$. On $\cN \setminus d$ ($bdv$ is the sole $3$-edge through $d$), tight $ac0$ and $H$ give $E_b = E_c$ (carrying $T_A$), $E_0 = E_F$ (carrying all of $H$), and $E_a$: if $E_a \cap E_v = \emptyset$, restoring $d$ on $E_a$ gives a third disjoint global transversal and packs $\bone_V$; else a draw on $E_a \cap E_v$ gives global $\{a, d, v\}$ while a draw on $E_0 \setminus E_v$ gives $H \cup S_b \in b(\cN \setminus d)$, so every edge avoiding $H \cup S_b$ hits $\{a, d, v\}$ at both $d$ and $v$ ($v$ via $T_H = \{v\} \cup H$), making $\bone_{V \setminus T_A}$ a $2$-cover, contradicting Lemma~\ref{lem:basic}(3). Finally, if $0, v \in H$, then $H_C = \emptyset$ and $V = T_A \sqcup T_B \sqcup H$: deleting $d$ gives $T_B \in b(\cN)$ and $H \in b(\cN \setminus d)$, deleting $c$ gives $T_A \in b(\cN)$ and $H \in b(\cN \setminus c)$, and deleting a remote $p$ either gives $H \in b(\cN)$ (if $p \in H$, yielding a $3$-packing) or $H \in b(\cN \setminus p)$ (if $p \in S_a$, so every edge avoiding $H$ hits $T_A$ at both $c$ and $p$, making $\bone_{V \setminus T_B}$ a $2$-cover, contradiction).
\end{itemize}

\emph{Step 5 (One detour at $v \in \{2, 3\}$, and two detours at $v = 3$, excluded).}
\begin{itemize}[leftmargin=*,nosep]
\item \emph{Exactly one detour (without loss of generality $a61 \in \cN_3$, no $b$-detour):} Let $Q := S_b$ and $Z := Q \cup \{d\}$. Deleting a remote $p$ ($4$ or $5$ at $v = 2$; $5$ at $v = 3$) separates $E_a, E_b$ and forces $E_v = E_F$, $E_d = E_a$, and all surviving $Q$ onto $E_a$ (if $E_v$ met $E_a$, restoring $p$ would leave nonadjacent $\{v, p\}$ on $W$). At $v = 3$, also delete $1$ (restoring $1$ with possibly freed $6$ leaves independent $\{1, 6, 3\}$) to get $E_d = E_a$ and $Q \cap (U_a \cup H) = \emptyset$ unconditionally, with $abd \notin \cN_3$. Thus $L := \{a\} \cup Z$ is a global transversal: if $v \in H$, delete $d$ and restore $d$ on $E_a$; if $v \notin H$, contract $v$ and double $Z$ (tight $bz$ puts $Z$ on $E_b^c$, while intact $a$- and joint triples force $T = L$ on $E_a$). By Lemma~\ref{lem:basic}(3), choose $h \in E(\cN)$ with at most $1$ site outside $L$; since $h$ must meet both global transversals $B_1 = b01$ and $B_6 = b06$ (both disjoint from $L$), its sole outsider $s$ lies in $B_1 \cap B_6 = \{b, 0\}$, so $6, 1 \notin h$. Now delete $6$: $E_a, E_b$ are disjoint ($\{6, 1\}$ is nonadjacent), and $E_b$ excludes all of $L$, so $h$ saturates $s$ on $E_b$; hence on $E_F \cap E_v$, both $a$ and $s$ are absent while $v \in T$ excludes $d$ and $Q$ via tight $bdv$ and $bvq$ ($q \in Q$), missing $h \subseteq L \cup \{s\}$, which forces $E_F \cap E_v = \emptyset$ and thus $E_v = E_a$. On $E_a$, only $v$ and possibly freed $1$ are available on $W$, forcing $1$ adjacent to $v$ (excluding $v = 3$ immediately) and making $a61$ the unique $3$-edge through $1$ at $v = 2$. Contracting $1$ and doubling $6$ keeps $E_a, E_b$ disjoint and $h$ intact, again forcing $E_v = E_a$, now with $6$ excluded by tight $a6$—leaving $\{v\}$ alone to miss $b(C_7)$, contradiction.
\item \emph{Two detours at $v = 3$ ($a61, b24 \in \cN_3$; Figure~\ref{fig:pat34}(a), right):} For each $j \in \{2, 4\}$, apply Lemma~\ref{lem:basic}(3) to the global transversal $A_j = a3j$ to obtain an edge $h_j \in E(\cN)$ with at most one vertex outside $A_j$. Since $A_j$ is disjoint from both global transversals $B_1 = b01$ and $B_6 = b06$, the sole vertex of $h_j$ outside $A_j$ must belong to $B_1 \cap B_6 = \{b, 0\}$. Symmetrically, for each $i \in \{1, 6\}$, Lemma~\ref{lem:basic}(3) on $B_i = b0i$ yields an edge $g_i$ whose sole outsider lies in $A_2 \cap A_4 = \{a, 3\}$. In particular, all four edges $h_2, h_4, g_1, g_6$ avoid $c, d, 5$.

Consider an augmented all-ones $3$-packing of $\cN \setminus 5$. The events $E_a$ and $E_b$ are disjoint (even if $H = \{5\}$): both detours $a61, b24$ and anchors $ac0, bd3$ survive deletion of $5$, so on $E_a \cap E_b$ every vertex of $\{c, d, 0, 3, 6, 1, 2, 4\}$ is excluded, leaving only $\{5\}$ on $W$ to hit $b(C_7)$, impossible. On $E_b$, all vertices of $A_j = a3j$ are absent (since $a, 3 \notin T$ and $b24$ excludes $2, 4$), so $h_2$ and $h_4$ must saturate their outsiders in $\{b, 0\}$ on $E_b$; in particular $3$ must occur on all of $E_F$ (else on the positive event $E_F \setminus E_3$, both $3$ and $a$ are absent while the outsiders of $h_2, h_4$ are saturated on $E_b$, forcing both $2, 4 \in T$ and violating tight $b24$). Thus $E_3 = E_F$, and symmetrically $E_0 = E_F$. Tight $ac0, bd3$ then force $E_c = E_b$ and $E_d = E_a$, hence $H_C = \emptyset$, all $a$-spokes lie on $E_b$, all $b$-spokes lie on $E_a$, and every surviving vertex of $H \setminus \{5\}$ lies on $E_F$. By Lemma~\ref{lem:basic}(1) (no twins), the tips of $a61$ split deterministically between $E_b$ and $E_F$, and the tips of $b24$ split deterministically between $E_a$ and $E_F$. Repeating on $\cN \setminus c$ and $\cN \setminus d$ ($H \neq \emptyset$ separates $E_a, E_b$; no-twins on $(c, 0)$ and $(d, 3)$ prevents $a, 0$ or $b, 3$ from co-occurring) preserves every vertex's event assignment and deterministically assigns $5$ to one of the three classes. Write $A^*, B^*, F^*$ for the resulting partition of $V$: restoring $d$ on $E_a$ gives $A^* \in b(\cN)$ and restoring $c$ on $E_b$ gives $B^* \in b(\cN)$. If $5 \in F^*$, restoring $5$ on $E_F$ in $\cN \setminus 5$ packs $\bone_V$; if $5 \in A^*$ (symmetrically $5 \in B^*$), every edge avoiding $F^*$ must hit $A^*$ at both $d$ and $5$, making $\bone_{V \setminus B^*}$ a $2$-cover, contradicting Lemma~\ref{lem:basic}(3).
\end{itemize}
Steps~1--5 exhaust every case of the Split-Special Regime; together with Propositions~\ref{prop:pat4-collapse}--\ref{prop:pat4-A4c}, Pattern~IV is completely excluded.
\end{proof}

\section{Order \texorpdfstring{$11$}{11}: Elimination of Pattern III (\texorpdfstring{$|D| = 3, |C| = 1$}{|D| = 3, |C| = 1})}
\label{sec:pat3}

Throughout this section, suppose $\cN = (V, E)$ is a minor-minimal non-$3$-ideal clutter on $n = 11$ vertices with $\min_{e \in E} |e| = 3$ and Pattern~III minor $\cM = (\cN \setminus D) / c \cong b(C_7)$ on $W = \bZ_7$, with $D = \{a, b, k\}$ and $C = \{c\}$. Since $|C| = 1$ and $\min|h| = 3$, no root has a projected singleton in $\cK = \cN / c$, and every projected anchor of $i \in D$ is an \emph{actual} $3$-edge $\{c, i, u_i\} \in \cN_3$ (unique by Lemma~\ref{lem:c7-toolkit}(3)). Write $k_{\mathrm{anc}} \in \{0, 1, 2, 3\}$ for the number of anchored roots, $E_D := \{\{i, j\} \subset D : \{c, i, j\} \in \cN_3\}$ for the contracted-site root pairs, $H_{ij} := \{w \in W : \{i, j, w\} \in \cN_3\}$ for the actual joint triple sites, and $H'_{ij} := \{w \in W : \{i, j, w\} \in E((\cN \setminus (D \setminus \{i, j\}))/c)\}$ for the projected joint triple sites (so $H_{ij} \subseteq H'_{ij}$). For each unanchored root $i \in D$, keeping $P_i \subseteq E(C_7)$ exclusively for its $i$-good $C_7$-edges (Lemma~\ref{lem:c7-toolkit}), we write $Q'_i \subseteq W$ for its projected private pair in $\cK_i$ and $Q_i \subseteq Q'_i$ for its actual private pair in $\cN_3$ (each either a nonadjacent pair in $C_7$ or empty). We call a vertex $r \in Q_i$ \emph{pure} if the private triple $\{i\} \cup Q_i$ is the sole $3$-edge of $\cN$ containing $r$, and \emph{protected} otherwise; relative to an anchored root $a$, we call a site $w \in W$ \emph{marked} if $w$ belongs to an actual $3$-edge containing $a$, and \emph{unmarked} otherwise. We eliminate all four values of $k_{\mathrm{anc}}$ in turn.

\begin{proposition}[Pattern~III, $k_{\mathrm{anc}} = 0$ — zero anchors]
\label{prop:pat3-k0}
No Pattern~III clutter has $k_{\mathrm{anc}} = 0$.
\end{proposition}

\begin{proof}
Since $c$ lies in a $3$-edge (Lemma~\ref{lem:basic}(1)), $E_D \neq \emptyset$. In proper $2$-ideal $\cN / c$, $E_D$ is a bipartite graph on $D$ ($|D| = 3$), so $|E_D| \in \{1, 2\}$.

\emph{Case 1 ($|E_D| = 2$: without loss of generality $E_D = \{ab, ak\}$).}
By $K_4$-freeness on $\{c, a, b, k\}$, $b$ and $k$ are nonadjacent in $\Gamma$. By Lemma~\ref{lem:c7-toolkit}(5), $Q_a$ (if nonempty) is disjoint from $Q_b$ and $Q_k$. Delete $p \in Q_a$ if $Q_a \neq \emptyset$, else any $p \in W \setminus (Q_b \cup Q_k)$. Tight $cab, cak$ force $E_b = E_k$ ($1/3$), excluding $a, c$, all surviving $Q_b, Q_k$, and all surviving $H_{ij}$ (each uses $b$ or $k$). Thus $(T \cap W) \cup \{p\} \subseteq Q_a$ (or $\{p\}$), unable to hit $b(C_7)$, contradiction.

\emph{Case 2 ($|E_D| = 1$: without loss of generality $E_D = \{ab\}$, so $cab$ is the unique $3$-edge through $c$).}
Write $A := Q_a, B := Q_b, K := Q_k$ for the actual private pairs, $A' := Q'_a, B' := Q'_b, K' := Q'_k$ for the projected private pairs, and $H_a := H_{bk}, H_b := H_{ak}, H_k := H_{ab}$. By Lemma~\ref{lem:basic}(1), $W = A \cup B \cup K \cup H_a \cup H_b \cup H_k$. Deleting $k$ gives $4 + |H_k| \le 7 \implies |H_k| \le 3$ (since $E_a$ and $E_b$ each need $\ge 2$ $W$-sites, while $H_k$ lies on $E_c$). By Lemma~\ref{lem:c7-toolkit}(6) on $(\cN \setminus a)/c$ and $(\cN \setminus b)/c$ (which have $\min|h| \ge 3$), $|H_a|, |H_b| \le 2$ (adjacent if size $2$), and the containment and midpoint laws apply to the projected pairs $A', B', K'$.
\begin{itemize}[leftmargin=*,nosep]
\item \emph{Subcase 2a ($A, B \neq \emptyset$):} By Lemma~\ref{lem:c7-toolkit}(5), $A \cap B = \emptyset$ and $U := A \cup B$ is a $4$-cover of $C_7$ with independent complement $I := W \setminus U$ ($|I| = 3$). Deleting $k$, each of $E_a$ and $E_b$ needs an $I$-site, so $|H_k \cap I| \le 1$. If $K' \neq \emptyset$, containment $H_a \subseteq B \cup K'$ and $H_b \subseteq A \cup K'$ leaves all sites outside $A \cup B \cup K'$ in $H_k$, forcing a unique $j \in H_k \cap I$ and $K' = I \setminus \{j\}$; on $\cN \setminus k$, $E_a$ and $E_b$ exhaust $K'$ with cycle edges meeting $K'$ and the opposite pair, hence global in $(\cN \setminus a)/c$ and $(\cN \setminus b)/c$ by Lemma~\ref{lem:c7-toolkit}(6)(b), so adjoining $k$ on $E_c$ packs $\bone_V$. If $K' = \emptyset$, the midpoint law gives $H_a \setminus B$ and $H_b \setminus A$ as the unique midpoints of $B, A$ covering $I \setminus H_k$; normalize $A = 02, B = 35$, so $1 \in H_b, 4 \in H_a, 6 \in H_k$. On $\cN \setminus k$, $E_a$ takes $4$ with $3$ or $5$, and $E_b$ takes $1$ with $0$ or $2$—all global in their $2$-root projections by Lemma~\ref{lem:c7-toolkit}(6)(c)—so adjoining $k$ on $E_c$ packs $\bone_V$.
\item \emph{Subcase 2b (At most one of $A, B, K$ nonempty):} Since $|H_a|, |H_b| \le 2$ and $|H_k| \le 3$, all three $H$-sets must be nonempty (else $\sum |H_i| \le 5$, forcing a disjoint single pair whose endpoints are twins), hence pairwise disjoint by $K_4$-freeness. If every $W$-site lies in an $H$-set, deleting $p \in H_i$ gives three disjoint global classes $\{a\} \cup H_a$, $\{b\} \cup H_b$, $\{k, c\} \cup H_k$ partitioning $V$. Otherwise one pair $Q_t = \{x, y\}$ at root $t$ has $y \notin \bigcup H_m$ and $x \in \bigcup H_m$ (so $\sum |H_m| = 6$ and $|H_k| \in \{2, 3\}$). First, $x \notin H_t$: otherwise deleting a site from some $H_j$ ($j \neq t$) of size $\ge 2$ preserves all three $H$-sets and $Q_t$, forcing $x$ onto $E_t$ and hitting tight $\{t, x, y\}$ twice. Thus $x \in H_i$ for some $i \neq t$. Second, $|H_t| \ge 2$: if $H_t = \{w\}$, then $t \in \{a, b\}$ and $|H_k| = 3$; deleting $y$ preserves all three $H$-sets and leaves $(T \cap W) \cup \{y\} \subseteq \{w, y\}$ on $E_t$, forcing $wy \in E(C_7)$, whence at most one site of $H_k$ is adjacent to $w$, leaving some $p \in H_k \setminus \{x\}$ nonadjacent to $w$ whose deletion preserves all three $H$-sets and $Q_t$ and leaves nonadjacent $\{w, p\}$ on $E_t$, contradiction. Third, $|H_i| \ge 2$: if $H_i = \{x\}$, then $i \in \{a, b\}$, $|H_k| = 3$, and $x, y \notin H_k$, so deleting a site $p \in H_k$ nonadjacent to $x$ preserves all three $H$-sets and $Q_t$ and leaves nonadjacent $\{x, p\}$ on $E_i$, contradiction. Assigning $y$ to the third root $\ell \notin \{t, i\}$, deleting in $H_t$ gives $t$'s global class, deleting $y$ gives $\ell$'s global class, and deleting in $H_i \setminus \{x\}$ gives $i$'s global class (every deletion keeping all three $H$-sets nonempty), partitioning $V$.
\item \emph{Subcase 2c (without loss of generality $A = \emptyset$ and $B, K \neq \emptyset$):} Put $U := B \cup K$; containment gives $H_a \subseteq U$, so $W \setminus U \subseteq H_b \cup H_k$ and $H_k \neq \emptyset$. If $H_b = \emptyset$, then $B \cap K = \emptyset$, $|H_k| = 3$, and no-twins puts one endpoint of each of $B, K$ in $H_a$; deleting $p \in H_k$ nonadjacent to the remaining point of $K$ makes $E_b$ fail $b(C_7)$. Thus $H_b \neq \emptyset$, and whenever $H_a = \emptyset$, $b$ and $k$ cannot co-occur after deleting $p \notin U$ (every surviving $W$-site has a tight $b$- or $k$-triple). If $B \cap K \neq \emptyset$, pick $p \notin U$ preserving $H_b$ (and nonadjacent to $x$ if $B \cap K = \{x\}$): on $E_a$, $B \cap K$ is forced, excluding all other $W$-sites, contradicting either tight pairs ($B = K$) or $b(C_7)$ ($|B \cap K| = 1$). Now $B \cap K = \emptyset$. If $H_a \neq \emptyset$, the $H$-sets are disjoint; deleting $p \notin U$ preserving $H_b$ assigns $B = \{x, z\}$ to $(E_a, E_k)$ and $K = \{y, t\}$ to $(E_a, E_b)$. Deleting $c$ gives $k$'s global class; for $a$'s class $\{a, x, y\}$, delete $x$ or $y$ if outside $H_a$, else $H_a = xy$ is a cross-edge global by Lemma~\ref{lem:c7-toolkit}(6)(b); for $b$'s class, delete $t$ (if $t \notin H_b$) or another site of $H_b$ (if $H_b = \{t\}$, deleting $p \notin U$ nonadjacent to $t$ fails on $E_b$). If $H_a = \emptyset$, no-twins forces $B = \{x, z\}$ ($z \in H_k$, $x$ pure) and $K = \{y, t\}$ ($t \in H_b$, $y$ pure) with $H_k, H_b$ partitioning the other $5$ sites; deleting $x$, a site of $H_b \setminus \{t\}$, and a site of $H_k \setminus \{z\}$ gives three disjoint global classes $\{a, x, y\}, \{b\} \cup H_b, \{k, c\} \cup H_k$ partitioning $V$. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Pattern~III, $k_{\mathrm{anc}} = 3$ — all three roots anchored]
\label{prop:pat3-k3}
No Pattern~III clutter has $k_{\mathrm{anc}} = 3$.
\end{proposition}

\begin{proof}
Let $A := \{u_a, u_b, u_k\} \subseteq W$ be the anchor set. By $K_4$-freeness, no $3$-edge contains two distinct sites of $A$ (with $c$ and its root, it forms a $K_4$). By Lemma~\ref{lem:c7-toolkit}(4), for every $e \in E(C_7)$, $e \cup \{i \in D : u_i \notin e\}$ is a global transversal of $\cN$.
\begin{itemize}[leftmargin=*,nosep]
\item \emph{$|A| = 1$ ($A = \{u\}$):} Both incident pairs $u(u-1), u(u+1)$ are global transversals, so $u \sim u - 1, u + 1$ in $\Gamma$. No two roots share a $3$-edge (else $K_4$ with $c, u$). Any $3$-edge avoiding $u$ must be $\{i, u - 1, u + 1\}$, creating $K_4 = \{i, u, u - 1, u + 1\}$; thus $u$ hits every $3$-edge, contradicting Lemma~\ref{lem:basic}(4).
\item \emph{$|A| = 2$, adjacent ($A = \{u, v\} \in E(C_7)$):} $\{u, v\}$ is a global $2$-transversal, contradicting Lemma~\ref{lem:basic}(3) since no $3$-edge contains $\{u, v\}$.
\item \emph{$|A| = 2$, nonadjacent ($u_a = u_b = u$, $u_k = v$):} Delete remote $p \notin N_{C_7}[u] \cup N_{C_7}[v]$. Tight $acu, bcu$ give $E_a = E_b$, disjoint from $E_k$ (an all-root draw excludes $c, u, v$ and all surviving $W$-sites), so $E_a = E_b = E_v$, $E_k = E_u$, and $E_c$ partition the probability space. On $E_a = E_b = E_v$, $T \cap W \subseteq N_{C_7}[v]$ must contain a $v$-edge (canonical global transversal with $a, b$); on $E_k = E_u$, $T \cap W \subseteq N_{C_7}[u]$ contains a $u$-edge (canonical global transversal with $k$). Adjoining $p$ on $E_c$ packs $\bone_V$.
\item \emph{$|A| = 3$, consecutive or edge$+$isolate:} Let $X$ be the sites $x \notin A$ with an actual edge avoiding $c$ inside $D \cup A \cup \{x\}$ (there is no edge inside $D \cup A$: delete $p \notin A$ and inspect $E_c$). Every site outside $A \cup X$ lies in a neighbor-pair detour of an isolated anchor. If $A$ is three consecutive sites, $X = W \setminus A$: deleting $p \notin A$ nonadjacent to $A$ leaves $T \cap W \subseteq A$ on $E_c^c$ (scaled mass $2$), forcing the middle anchor on both units, impossible. If $A = \{u, v, w\}$ with $uv \in E(C_7)$ and $w$ isolated, for each neighbor $x$ of $w$, the two disjoint canonical transversals on $uv$ and $wx$ force $x \in X$ (else their complement packs $\bone_V$), so again $X = W \setminus A$; deleting $p \notin A$ nonadjacent to $w$ forces every cycle edge in $A \cup \{p\}$ to use an endpoint of $uv$, needing $2$ units on a single endpoint, impossible.
\item \emph{$|A| = 3$, independent ($A = \{0, 2, 4\}$, roots $r_0, r_2, r_4$, $O := \{6, 1, 3, 5\}$; Figure~\ref{fig:pat34}(b), left):} Every $3$-edge through an anchor contains its own root (by $K_4$-freeness and independence). Contract $0$ and double $r_0$: tight $cr_0, cr_22, cr_44$ put $E_c$ ($1/3$) disjoint from all roots and $2, 4$, yielding a global transversal $\{c\} \cup Z$ with $Z \subseteq O$. We claim $|Z| \ge 2$, and if $|Z| = 2$ then $Z \in \{61, 13, 35\}$: otherwise $\bone_{V \setminus (\{c\} \cup Z)}$ $2$-covers $\cN$ (every $D$-free edge loses $\le 2$ of $\ge 4$ sites; every $r_i$-private edge avoiding $i$ contains both neighbors of $i$, not both in $Z$), contradicting Lemma~\ref{lem:basic}(3). Off $E_c$ (scaled mass $2$), $2, 4$ are independent, so each draw needs $\ge 1$ site of $O$ (total $\ge 2$); with $\ge 2$ on $E_c$ against $4$ unit sites in $O$, every $O$-site saturates with $|Z| = 2$ on $E_c$ and $1$ site off $E_c$. Since $\{2, 4, 6\}$ is independent, $6$ cannot serve off $E_c$, forcing $6 \in Z$ on $100\%$ of $E_c$, hence $Z = 61$ and $\{c, 6, 1\} \in b(\cN)$ is a global transversal. Now $5$ lies in a $3$-edge (Lemma~\ref{lem:basic}(1)), which cannot be through $c$, two roots, an anchor spoke, or $r_435$—all of which miss $\{c, 6, 1\}$, contradiction. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Pattern~III, $k_{\mathrm{anc}} = 2$ — two anchored roots]
\label{prop:pat3-k2}
No Pattern~III clutter has $k_{\mathrm{anc}} = 2$.
\end{proposition}

\begin{proof}
Let $a, b$ be anchored at $u, v$ and $k$ be unanchored, with projected private pair $Q'_k \subseteq W$ and actual private pair $Q_k \subseteq Q'_k$.

\emph{Step 1 ($u \neq v$).}
If $u = v$, deleting $p \neq u$ ($p$ remote if $Q_k = \emptyset$; $p \in Q_k \setminus N_{C_7}[u]$ if possible; else $Q_k = \{u - 1, u + 1\}$ and $p \in Q_k$) synchronizes $E_a = E_b$, excluding $c, u$ and leaving $(T \cap W) \cup \{p\} \subseteq Q_k$ (or $\{p\}$), unable to hit $b(C_7)$. Thus $u \neq v$.

\emph{Step 2 (Adjacent anchors $u = 0, v = 1$ excluded).}
Set $O := \{2, 3, 4, 5, 6\}$. By Lemma~\ref{lem:c7-toolkit}(5) on $01 \in P_a \cap P_b$, $cab \notin \cN_3$ and $H_{ab} \subseteq 01$, and $K_4$-freeness kills $0, 1 \in H_{ab}$ and any $3$-edge containing $01$ (so $H_{ab} = \emptyset$). Next, $Q'_k \cap 01 = \emptyset$: else without loss of generality $Q'_k = \{0, x\}$ ($x \in \{2, 3, 4, 5\}$); pick $p \in \{2, 4, 6\} \setminus \{x\}$ and set $y = \bone_{W \setminus \{p\}} + 2\bone_a + 2\bone_b + \bone_k$ on $\cK / p$: $a, b$ exhaust on the two edges of $L(p)$ outside $01$, and $k$ saturates the edge among them missing $x$, leaving $01$ a global $2$-transversal, contradicting Lemma~\ref{lem:basic}(3). Next, $E_D = \emptyset$: else without loss of generality $cak \in \cN_3$; pick $p \in Q_k \cap \{3, 4, 5\}$ (or $p = 4$ if empty) and delete $p$: tight $ca0, cak, cb1$ force $E_a = E_1$ and $E_b = E_0 = E_k$ ($E_a \cap E_b = \emptyset$ since $Q_k \cup \{p\}$ is independent), forcing $H_{bk} \subseteq \{p\}$ and $b02 \notin \cN_3$. On $E_a = E_1$, hitting $b(C_7)$ forces $2 \in Q_k$ ($Q_k \in \{24, 25, 62\}$) and $T = a12$ (saturating $2$); on $E_b = E_0 = E_k$, hitting $b(C_7)$ forces $a61$ and global $T = bk60$; meanwhile $(\cK \setminus a) / 3$ with $y' = \bone_{W \setminus \{3\}} + 2\bone_b + \bone_k$ proves $12 \in b(\cK \setminus a)$, so $a12 \in b(\cN)$, and restoring $p$ on $E_c$ packs $\bone_V$.

Now $E_D = \emptyset$, $H_{ab} = \emptyset$, $Q'_k \subseteq O$. Deleting $p \in Q_k \cap \{3, 4, 5\}$ (or $p = 4$ if empty) again gives $E_a = E_1$ and $E_b = E_0$, excluding $a61, b02$, $0 \in H_{bk}$, $1 \in H_{ak}$ (so every $3$-edge through $0$ uses $a$, every $3$-edge through $1$ uses $b$, and no-twins forces $H_{ak}, H_{bk} \neq \emptyset$). Write $X := H_{bk}, Y := H_{ak}, S := (N_{L_a}(0) \cup N_{L_b}(1)) \cap W \subseteq O$. Contracting $0$ and doubling $a$ pins $S$ on $E_c$ (leaving $Y = H_{ak}$ slack under $y(a) = 2$ while $X = H_{bk}$ stays tight) and excludes $k, X, 1$ on $E_b$, forcing $(Y \cup Q_k) \setminus (S \cup X)$ to contain a $C_7$-edge in $O$; symmetrically $(X \cup Q_k) \setminus (S \cup Y)$ contains a $C_7$-edge in $O$. If $6 \in Q_k$, Lemma~\ref{lem:c7-toolkit}(5) on $60 \in P_a \cap P_k$ confines $Y \subseteq 60$, so $(Y \cap O) \cup Q_k = Q_k$ (nonadjacent), impossible; symmetrically $2 \notin Q_k$, so $Q_k \in \{\emptyset, 35\}$, and in both cases $X \setminus (Y \cup S)$ and $Y \setminus (X \cup S)$ are nonempty (with even vertices $x_e, y_e \in \{2, 4, 6\}$ when $Q_k = 35$).
\begin{itemize}[leftmargin=*,nosep]
\item If $Q_k = \emptyset$: $X, Y$ each have $\ge 2$ sites, so deleting any $p \in O$ keeps $E_a, E_b, E_c$ disjoint ($E_a = E_1$, $E_b = E_0$, with $X$ on $E_a$, $Y$ on $E_b$, $S$ on $E_c$, partitioning $O$). Restoring gives global $A^* = \{a, 1\} \cup X$ and $B^* = \{b, 0\} \cup Y$, and restoring two different $x \in X$ on $E_c$ shows every edge avoiding $C^* = \{c, k\} \cup S$ hits $A^*$ twice, making $\bone_{V \setminus B^*}$ a $2$-cover, contradicting Lemma~\ref{lem:basic}(3).
\item If $Q_k = 35$: deleting $p \in Q_k$ separates $E_a, E_b, E_c$ and shows the protected classes $X, Y, S$ are disjoint. If both $3, 5$ are protected, deleting the third even site splits $3, 5$ between $X, Y$ and reduces to the $Q_k = \emptyset$ finish; two pure tips are twins; if one tip $q \in Q_k$ is protected (say $q \in X$) and its mate $r$ is pure, contracting $r$ and doubling $q$ gives global $A^* = \{a, 1\} \cup X$ and $C^* = \{c, k\} \cup S$, while deleting $r$ gives global $B^* = \{b, 0, r\} \cup Y$, partitioning $V$.
\end{itemize}

\emph{Step 3 (Nonadjacent anchors $u = 0, v \in \{2, 3\}$: $\cK/p$ engine and $cak, cbk$ excluded; Figure~\ref{fig:pat34}(b), right).}
Note that for any $p \in W \setminus (\{0, v\} \cup Q'_k)$, writing $L(p) = \{e_0, e_v, e_*\}$ ($0 \in e_0, v \in e_v$), setting $y = \bone_{W \setminus \{p\}} + 2\bone_a + 2\bone_b + \bone_k$ on $\cK / p$ saturates $a$ on $e_v, e_*$ and $b$ on $e_0, e_*$:
\begin{itemize}[leftmargin=*,nosep]
\item If $Q'_k \neq \emptyset$, then $Q'_k$ misses a unique edge $e_{\mathrm{miss}} \in L(p)$, forcing $k$ onto $e_{\mathrm{miss}}$ and yielding two $k$-free global transversals in $b(\cN)$ from the other two edges.
\item If $cak \in \cN_3$, tight $ak$ forces $k$ onto $e_0$, giving global $\{a\} \cup e_v$ and $\{a, b\} \cup e_*$ with $H_{bk} \subseteq e_v$.
\end{itemize}
First, $cak, cbk$ cannot both occur: Lemma~\ref{lem:c7-toolkit}(5) forces $Q'_k$ outside $N_{C_7}[0] \cup N_{C_7}[v]$; deleting $p \in Q_k$ (or remote $p$ if $Q_k = \emptyset$) synchronizes $E_a = E_b$, leaving at most $Q_k$ or $\{p\}$ on $W$, impossible. Next, suppose without loss of generality $cak \in \cN_3$ ($cbk \notin \cN_3$). Lemma~\ref{lem:c7-toolkit}(5) forces $Q'_k \subseteq \{2, 3, 4, 5\}$ ($Q'_k \in \{\emptyset, 24, 25, 35\}$). Call a $v$-edge $e$ \emph{usable} if $e \in L(p)$ for some $p \notin Q'_k \cup \{0, v\}$ (then $\{a\} \cup e$ is global and $H_{bk} \subseteq e$). Both $v$-edges are usable unless $(v, Q'_k) \in \{(2, 35), (3, 25)\}$, where $vj$ ($j$ the $Q'_k$-neighbor of $v$) is usable.
If $Q'_k = \emptyset$, $v \in Q'_k$, or $(v, Q'_k) \in \{(2, 35), (3, 25)\}$: delete remote $p$ ($p \in Q'_k \setminus \{v\}$ if $v \in Q'_k$; $p = 5$ in the two exceptional cases). Tight $ca0, cak$ give $E_a = E_v$, $E_b = E_k = E_0$, and $E_c$ (no $H_{bk}$ or $abk$ survives). On $E_b$, the $a$-detour is forced and $E_b$ contains a global $\{b, k, 0, 0 \pm 1\}$; on $E_a$, a $v$-neighbor is forced. If both $v$-edges are usable, restoring $p$ on $E_c$ packs $\bone_V$. In the two exceptional cases, if $E_a$ uses the non-usable $v$-neighbor $m$, the $b$-detour $bjm$ exists; Lemma~\ref{lem:basic}(3) on global $\{a, v, j\}$ gives witness $h$ with sole outsider $s \in \{b, k, 0\}$, saturating $s$ on $E_b$, forcing $j$ on $E_c$ and $m$ on $E_a$ (excluding $v = 2$ since $m = 1$ is excluded by $a61$; at $v = 3$, no-twins pins an $a$-detour tip $n$ on $E_b$, giving global $B^* = \{b, k, 0, n\}$, global $A^* = \{a, v, m, 5\}$, and every edge avoiding $C^*$ hitting $A^*$ at $5$ and $\{a, v\}$, contradicting Lemma~\ref{lem:basic}(3) on $B^*$).
Finally, if $(v, Q'_k) = (3, 24)$ (both $v$-edges usable): deleting $5$ finishes if $Q_k = \emptyset$ or $b24 \in \cN_3$ (separating $E_a, E_b$ with $E_b = E_k$) or both $2, 4$ are protected (forcing both on $E_c$); no-twins forbids both pure; if $q \in 24$ is protected and mate $r$ is pure, contracting $r$ and doubling $q$ gives $E_a = E_3, E_b = E_k = E_0, E_c$ with $3, q$ on $E_a$, and replacing $q$ by $r$ on $E_a$ (using usable $\{a, 3, r\}$) packs $\bone_V$. Thus $cak, cbk \notin \cN_3$.

\emph{Step 4 (Remaining $Q'_k$ placements with $cak, cbk \notin \cN_3$ excluded).}
Note the repeated Lemma~\ref{lem:basic}(3) test: whenever both $b01, b06$ are global transversals and a remote deletion $p$ separates $E_a, E_b$, the $a$-detour $a61$ is impossible (the witnesses $h_1, h_6$ have sole outsiders in $\{a, k, v\}$, or $\{a, k, 2, 3\}$ for $h_1$ at $v = 2$—still avoiding remote $p$—saturated on $E_a$, forcing both $1, 6$ onto $E_c$ and violating tight $a61$).
\begin{itemize}[leftmargin=*,nosep]
\item \emph{$Q'_k \cap \{0, v\} \neq \emptyset$:} Applying the $\cK/p$ engine (Step~3) excludes $Q'_k = \{0, v\}$ ($p = 4, 5$ make all $4$ short triples global; delete $5$ and pack $\bone_V$), excludes $(v, Q'_k) \in \{(2, 03), (3, 02)\}$ ($p = 4, 5$ give global $b01, b60, a23$; delete $5$ and pack $\bone_V$ using $a23$ or $akv w'$), and excludes $(3, 04)$ ($p = 2, 5$ give $b01, b60, a34$; delete $5$ if $4$ has an $a/b$-witness, else contract pure $4$ and double $k$, leaving $\{3\}$ on $E_a$ to miss $2460$). The sole survivors are $Q'_k = \{0, w\}$ with remote $w$ ($H_{ak} \subseteq \{0\}$, both $b01, b06$ global): deleting $w$ separates $E_a, E_b$ and forces $a61$ on $E_b$, contradicting the two-witness test above.
\item \emph{$Q'_k = \emptyset$ (hence $Q_k = \emptyset$):} In $\cK_k / p$ under $\bone$, at most $1$ edge of $L(p)$ is $k$-bad. Since any $2$ disjoint $C_7$-edges extend to a $3$-edge matching, the $k$-bad edges are empty (then contracting $k$ gives excluded Pattern~IV), a singleton, or $2$ consecutive edges. If both edges at $0$ (or $v$) are $k$-good and some bad edge exists, Lemma~\ref{lem:c7-toolkit}(5) makes $b01, b06$ global ($H_{ak} \subseteq \{0\}$), forcing $a61$ on a remote deletion, contradicting the two-witness test. The sole remaining case is $v = 2$ with exactly $01, 12$ bad ($b60, a23$ global, $H_{ak} \subseteq 60, H_{bk} \subseteq 23$): some $k$-private residual misses $01, 12$ and hits $45$ once (else $\bone_{01} + \bone_{12} + \bone_{45} + \bone_k$ on $\cK_k$ fails); deleting $p \in 45$ outside that residual forces $k$ on $E_a$ (if $12$) and $E_b$ (if $01$), packing $\bone_V$ upon restoring $p$ on $E_c$.
\item \emph{$Q'_k$ meets both $N_{C_7}[0]$ and $N_{C_7}[v]$ (avoiding $0, v$):} Lemma~\ref{lem:c7-toolkit}(5) confines $H_{ak} \subseteq \{0\} \cup (Q'_k \cap N_{C_7}(0))$ and $H_{bk} \subseteq \{v\} \cup (Q'_k \cap N_{C_7}(v))$ (in particular, $H_{ak} \cup H_{bk} \subseteq \{0, v\} \cup Q'_k$). If no point of $Q_k$ is pure, deleting remote $p \notin Q'_k$ separates $E_a, E_b$ and forces $E_a$ and $E_b$ to contain global triples (short if using $Q'_k$, or $k$-augmented via the intact $Q'_k$-requirement), packing $\bone_V$ upon restoring $p$ on $E_c$. If $r \in Q_k$ is pure (mate $q$), contracting $r$ and doubling $k$ gives $E_a = E_v, E_b = E_0$ (on $E_a \cap E_b$, at most the single site $q \in (H_{ak} \cup H_{bk}) \setminus \{0, v, r\}$ is freed, unable to hit $b(C_7)$) and forces both detours, pinning $v = 2, q = 1, r \in \{4, 5\}$ (other remote $s$), yielding global $C^* = \{c, 1, s\}$; then deleting $r$ leaves $E_a$ carrying $a23(\cup k)$ and $E_b$ carrying $b06(\cup k)$, so restoring $r$ on a $k$-free draw packs $\bone_V$ with $C^*$.
\item \emph{$Q'_k$ meets exactly one closed neighborhood (without loss of generality $N_{C_7}[0]$):} Only $3$ orbits remain: $(3, 16)$, $(2, 46)$, and $(3, 15)$.
  At $(3, 16)$ ($b01, b06$ global, $H_{ak} \subseteq \{0\}$): if $Q_k = \emptyset$ or neither tip of $Q_k = 16$ is pure, deleting $5$ separates $E_a, E_b$, excludes $a61$ (two-witness test), and leaves nothing for $E_b$ to form a $C_7$-edge; hence $Q_k = 16$ has a pure tip $r$ (mate $q$), and contracting $r$ while doubling $q$ forces $q$ on $E_b$, where replacing $q$ by $r$ (using global $b0r$) packs $\bone_V$.

  Finally, take $(v, i, r) = (2, 6, 4)$ or $(3, 1, 5)$, so $Q'_k = \{i, r\}$, let $m$ be the other $C_7$-neighbor of $0$, and note that $b0i$ is global with Lemma~\ref{lem:basic}(3) witness $h$ having sole outsider $s \in \{a, k, v\}$ (avoiding $r$ and both $v$-neighbors); also Lemma~\ref{lem:c7-toolkit}(5) on $0i \in P_a \cap P_k$ gives $H_{ak} \subseteq 0i$ (so $akm, akr \notin \cN_3$). Deleting $r$ separates $E_a = E_v$ and $E_b = E_0$ (on $E_a \cap E_b$, only nonadjacent $\{i, r\} = Q'_k$ could avoid $a$- and $b$-witnesses); since $b, 0 \notin T$ on $E_a \sqcup E_c$ (scaled mass $2$), surviving $h \subseteq \{b, 0, i, s\}$ forces $E_i \sqcup E_s = E_a \sqcup E_c$, so $i, s \notin T$ on $E_b$ and hence $E_m = E_b$ (immediately excluding the $b$-detour at $v = 2$, since $m = 1$ lies on $E_b$). Because $b, 0, m \in T$ on $E_b$, no $3$-edge through $m$ can use $b$ or $0$, and $akm \notin \cN_3, m \notin Q_k$, so Lemma~\ref{lem:basic}(1) forces the $a$-detour $aim \in \cN_3$; tight $aim$ excludes $i$ on $E_a$, pinning $E_s = E_a$ and $E_i = E_c$. Next, $r$ must be pure (with $Q_k = ir$ actual): if $r$ had a protecting witness among $a0r, bvr, abr, bkr$ (the only possibilities since $akr \notin \cN_3$), deleting the other remote site at $v = 2$ or a $v$-neighbor at $v = 3$ still separates $E_a = E_v$ and $E_b = E_0$ (via that $a$- or $b$-witness on $r$ and intact $aim$) and preserves $E_s = E_a, E_i = E_c$, so $Q'_k = \{i, r\}$ ($kir$ or $ckir$) forces $E_k \sqcup E_r = E_a \sqcup E_b$, contradicting every witness $a0r, bvr, abr, bkr$.

  We next prove $|H_{bk} \setminus (\{v\} \cup Q'_k)| \le 1$. Consider the proper $3$-ideal projection $(\cN \setminus a)/c$ on $W \cup \{b, k\}$, where $b$ has unique anchor $v$, $k$ has projected pair $Q'_k = \{i, r\}$, and $H'_{bk} \supseteq H_{bk}$ is the projected $\{b, k\}$-joint set. First assign capacity $2$ to $v$ and capacity $1$ to $W \setminus \{v\}, b, k$ (total $W$-capacity $8$): this is a $3$-cover of $(\cN \setminus a)/c$. If $H'_{bk} \setminus (\{v\} \cup Q'_k)$ is nonempty, its tight triple separates $E_b$ and $E_k$ (scaled mass $1$ each), and on the complementary no-root event $(E_b \sqcup E_k)^c$ (scaled mass $1$), $v$, all of $H'_{bk} \setminus (\{v\} \cup Q'_k)$, and at least one site of $Q'_k$ must be selected, while each of $E_b$ and $E_k$ uses at least $2$ vertices of $W$ for $b(C_7)$; thus $1 + |H'_{bk} \setminus (\{v\} \cup Q'_k)| + 1 + 2 + 2 \le 8$, giving $|H'_{bk} \setminus (\{v\} \cup Q'_k)| \le 2$. Second, we zero (contract) a hole $p \in W \setminus (\{v\} \cup Q'_k \cup H'_{bk})$ avoiding $\{v - 1, v + 1\}$ whenever a projected $b$-private pair $\{v - 1, v + 1\}$ exists. Such a hole exists: if $|H'_{bk} \setminus (\{v\} \cup Q'_k)| = 2$, the $4$-set $W \setminus (\{v\} \cup Q'_k)$ leaves $2$ sites outside $H'_{bk}$, which can equal $\{v - 1, v + 1\}$ only if both exterior $H'_{bk}$-sites avoid $N_{C_7}[v]$; yet in that tight equality case, the no-root event's $4$-site $W$-set ($v$, those $2$ exterior sites, and $1$ site of $Q'_k$, which avoids $N_{C_7}[v]$) would miss the projected $b$-private pair $\{v - 1, v + 1\}$, impossible. Zeroing this permissible hole $p$ preserves a $3$-cover of total $W$-capacity $7$, so the same count gives $1 + |H'_{bk} \setminus (\{v\} \cup Q'_k)| + 1 + 2 + 2 \le 7$, proving $|H_{bk} \setminus (\{v\} \cup Q'_k)| \le |H'_{bk} \setminus (\{v\} \cup Q'_k)| \le 1$.

  Now contract pure $r$ and double $k$: this separates $E_a = E_v$ and $E_b = E_0$ (a simultaneous $a, b$-draw can use at most the $\le 1$ site of $H_{bk} \setminus (\{v\} \cup Q'_k)$ freed by doubling $k$, unable to hit $b(C_7)$). If no $b$-detour exists (including all of $v = 2$), on $\cN \setminus r$ we cannot have $k$ on $E_a$ (so $s \neq k$), and $H_{bk} \neq \emptyset$ excludes $k$ on $E_b$, making $B_r = b0mr$ global; since $s \in \{a, v\}$ pins $E_i = E_c$ (hence $k$ on $E_a$ and $E_b$), replacing $k$ by $r$ on $E_b$ in the $r$-contraction packs $\bone_V$. Finally, with both detours at $v = 3$, if $H_{bk} \neq \emptyset$ and $s \in \{a, v\}$ the same swap finishes; otherwise ($s = k$ or $H_{bk} = \emptyset$) no-twins on $b24$ splits its tips into a protected tip $l$ (on $E_c$) and a pure tip $j$ (on $E_a$), and contracting $j$ while doubling $l$ yields global $C^* = cil$; returning to $\cN \setminus r$, restoring $r$ on a $k$-free draw of $E_a$ or $E_b$ packs $\bone_V$ with $C^*$. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Pattern~III, $k_{\mathrm{anc}} = 1$ — one anchored root]
\label{prop:pat3-k1}
No Pattern~III clutter has $k_{\mathrm{anc}} = 1$. Consequently, Pattern~III is completely excluded at $n = 11$.
\end{proposition}

\begin{proof}
Normalize the sole anchor at $0$ with root $a$ ($ca0 \in \cN_3$); $b, k$ are unanchored with actual private pairs $B := Q_b, R := Q_k$ (possibly empty) and $X := H_{bk}$. Recall $|E_D| \in \{0, 1, 2\}$.

\emph{Case 1 ($|E_D| = 2$).}
If the common root of $E_D$ is unanchored (say $cab, cbk$), $B \cap R = \emptyset$ by Lemma~\ref{lem:c7-toolkit}(5); deleting $p \in B$ (outside $N_{C_7}[0]$ if possible, else $B = 61$) or remote $p \notin R$ if $B = \emptyset$ forces $E_a = E_k$, leaving $(T \cap W) \cup \{p\} \subseteq B$ (or $\{p\}$), impossible. Thus $E_D = \{cab, cak\}$ ($b, k$ nonadjacent by $K_4$-freeness). Deleting $p \neq 0$ partitions the probability space into $E_a, E_c$, and $E_S := E_b = E_k = E_0$. By Lemma~\ref{lem:c7-toolkit}(5), $B, R$ avoid $N_{C_7}[0]$ and are both nonempty (else deleting $p$ as above kills $E_a$), hence distinct independent pairs in $\{2, 3, 4, 5\}$ ($B = R$ is ruled out by the same deletion of $p \in B$, leaving $(T \cap W) \cup \{p\} \subseteq B$ on $E_a$). The $a$-detour $a61$ is compulsory (else deleting $p \in \{2, 3, 4, 5\}$ in $\le 1$ of $B, R$ fails on $E_S$); by Lemma~\ref{lem:basic}(5), $|U_a| \le 3$, so $U_a = 601$, and no-twins pins one of $6, 1$ as $s$ (on $E_c$) and mate $t$ (on $E_S$), making $S^* = bk0t$ global. If $B, R$ overlap at $x$ (other tips adjacent $y, z$, remaining path site $w$ on $E_c$), deleting $x$ forces $y, z$ on $E_a$, giving global $A^* = ayz$ (Lemma~\ref{lem:c7-toolkit}(6)(b)) and global $\{c, s, w, x\}$, partitioning $V$ with $S^*$. If $B, R$ are disjoint, no-twins marks one endpoint of each on $E_c$ ($z, w$, mates $x, y$); deleting $x$ gives global $A^* = axy$, and deleting $z$ and $w$ gives $C^* \cup \{x\}$ and $C^* \cup \{y\}$ hitting $\cN$ ($C^* = cszw$), making $\bone_{V \setminus S^*}$ a $2$-cover, contradicting Lemma~\ref{lem:basic}(3).

\emph{Case 2 ($E_D = \{cbk\}$).}
Both $B, R$ must be nonempty (else deleting $p$ in the single pair or remote fails on $E_a$), disjoint, and $B \cup R$ is a $4$-cover of $C_7$ with independent complement $I$ (Lemma~\ref{lem:c7-toolkit}(5)). First, $0 \notin B$: otherwise deleting $p \in R$ (outside $N_{C_7}[0]$ if possible, else $R = 61$) forces $E_a \cap E_b = \emptyset$ (since $a, b \in T$ excludes $c, 0, k, B, U_a \setminus \{p\}$ and all joint triples, leaving $(T \cap W) \cup \{p\} \subseteq R$) and hence $E_b = E_0$ (as $ca0$ and $cbk$ give $E_b \subseteq E_a^c \cap E_c^c = E_0$), violating tight $bB$ since $0 \in B$; symmetrically $0 \notin R$. Thus $0 \in I$, so $1, 6 \notin I$. Second, neither $b$ nor $k$ shares a $3$-edge with $a$: if $a \sim b$, pick $p \in B$ preserving an $a, b$-witness (avoiding $\{1, 6\}$ if possible; since $0 \notin B$, a forced $p \in \{1, 6\}$ with $a61 \in \cN_3$ and $B = \{p, w\}$ having sole $a, b$-witness $abw$ would make $\{a, b, p, w\}$ a $K_4$ in $\Gamma$, contradicting Lemma~\ref{lem:del-count}(2)). On $E_a$ in $\cN \setminus p$, $b$ is absent so $cbk$ forces $k$, leaving $(T \cap W) \cup \{p\} \subseteq B$, impossible. Hence every joint triple is in $X = H_{bk}$, and deleting $a$ shows $|X \cap I| \le 1$. If $a61$ exists, $|U_a| \le 3 \implies U_a = 601$, so at most one site of $I$ lies in $U_a$ and at most one in $X$, failing to cover $|I| = 3$. Without $a61$, every $3$-edge through $a$ contains $0$, and conversely $0 \notin B \cup R \cup X$ (since $cbk, bk0$ would force $E_c = E_0$, violating $ca0$), making $a$ and $0$ twins, contradicting Lemma~\ref{lem:basic}(1).

\emph{Case 3 ($E_D = \emptyset$ or $E_D = \{cab\}$).}
Here $(\cN \setminus a)/c$ has $\min|h| \ge 3$, so Lemma~\ref{lem:c7-toolkit}(6) applies to $X \subseteq H'_{bk}$. Let $U \subseteq B \cup R \cup X$ be the set of unmarked sites of $W$ (those lying in no actual $3$-edge through $a$). Deleting $p \in U$ (or remote $p$ if $U = \emptyset$) shows $U$ contains a $C_7$-edge. Note also the Lemma~\ref{lem:basic}(3) \emph{hole test}: if $T_0 \in b(\cN)$ is a global transversal with Lemma~\ref{lem:basic}(3) witness $h$ ($|h \setminus T_0| \le 1$) and $T_0 \subseteq T$ holds on $100\%$ of a unit event in $\cN \setminus p$ ($p \notin T_0$), then $p \in h$ (so at most one such hole $p$ can exist).
\begin{itemize}[leftmargin=*,nosep]
\item \emph{$B = R = \emptyset$:} Then $U \subseteq X$ forces $X \in E(C_7)$, both unmarked; deleting one of $X$ gives global $T_0 = \{a\} \cup X$, which occurs purely on $E_a$ in $\ge 2$ remote deletions outside $X$, violating the hole test.
\item \emph{Exactly one actual pair (say $R$ at $k$):} Then $X$ has a unique exterior point $x \notin R$: if the projected pair $B' := Q'_b$ in $(\cN \setminus a)/c$ is empty this follows from Lemma~\ref{lem:c7-toolkit}(6)(c), while if $B' \neq \emptyset$ (from a $4$-edge $\{c, b\} \cup B' \in \cN_4$) then Lemma~\ref{lem:c7-toolkit}(6)(b) gives $X \subseteq B' \cup R$ and nonadjacency of $B'$ still forces $|X \setminus R| = 1$ (since $|X \setminus R| = 2$ would make $X = B' \in E(C_7)$); in either case $x$ has sole actual $3$-edge $bkx$ (delete $p \in R$ outside $N_{C_7}[0]$, or $p \in 16$, and note contracting $x$ leaves $\{c, b\} \cup B'$ of size $\ge 3$). Contract $x$ and double the unanchored root outside $E_D$: if $cab \in \cN_3$, tight $bk, ca0, cab$ force $E_b = E_0$ and $k$ on $E_a$, excluding all $a$-witnesses (including $ak$-joints, since $a, k$ exhaust the doubled root) and leaving only independent $R$ on $E_a$, impossible. Thus $E_D = \emptyset$. If $R \cap N_{C_7}[0] \neq \emptyset$, Lemma~\ref{lem:c7-toolkit}(5) confines $H_{ak} \subseteq \{0\} \cup R$, so contracting $x$ and doubling $k$ again leaves only $R$ on $E_a$, impossible. Hence $R \subseteq \{2, 3, 4, 5\}$. If $X = \{x, z\}$ ($z \in R$, mate $y$), $\{a, x, z\}$ is global (by Lemma~\ref{lem:c7-toolkit}(6)(c) if $B' = \emptyset$, or Lemma~\ref{lem:c7-toolkit}(6)(b) since $xz \in E(C_7)$ meets $B'$ and $R$ if $B' \neq \emptyset$) and pure on $E_a$ in $\cN \setminus y$, forcing its witness $h \subseteq axzy$, which misses $\{b, k, 0, 1\}$ or $\{b, k, 0, 6\}$. If $X = \{x\}$, no-twins makes one tip $z \in R$ marked and mate $y$ pure ($U = xy \in E(C_7)$), giving global $\{a, x, y\}$ (delete $y$); contracting $y$ and doubling remote $z$ confines $T \cap (W \setminus \{y\}) \subseteq \{x, z\}$ on $E_a$ (contradicting $b(C_7)$ if $x, z$ are nonadjacent, and packing $\bone_V$ by replacing $z$ with $y$ if $xz \in E(C_7)$).
\item \emph{Both $B, R$ actual:} Now $X \subseteq B \cup R$, $U \subseteq B \cup R$ contains a cross-edge, and every cross-edge $e$ gives global $\{a\} \cup e$ (Lemma~\ref{lem:c7-toolkit}(6)(b)). Observe first that $U$ cannot equal a remote edge $xy \subset \{2, 3, 4, 5\}$: indeed, $T_0 := \{a, x, y\}$ is then a global transversal disjoint from both canonical $0$-transversals $\{b, k, 0, 1\}$ and $\{b, k, 0, 6\}$, so its Lemma~\ref{lem:basic}(3) witness $h$ has sole outsider in $\{b, k, 0\}$ (hence $h \subseteq \{a, x, y, b, k, 0\}$). Now delete $p = 5$ if $xy = 23$, $p = 2$ if $xy = 45$, or $p = 1$ if $xy = 34$: for $xy \in \{23, 45\}$, the remote hole $p$ is nonadjacent to both $x$ and $y$ and breaks no $a$-witness, forcing $T \cap W$ on $E_a$ to contain a $C_7$-edge inside $U \cup \{p\} = \{x, y, p\}$ and hence forcing $x, y \in T$ throughout $E_a$; for $xy = 34$ ($p = 1$), even if deleting $1$ breaks $a61$ and frees $6$, the unique $C_7$-edge inside $\{1, 6, 3, 4\}$ is $34$, again forcing $3, 4 \in T$ throughout $E_a$. In every case the hole test forces $p \in h$, contradicting $h \subseteq \{a, x, y, b, k, 0\}$.

  If $B, R$ intersect at $t$ ($B = ty, R = tz$), then $yz \in E(C_7)$ is unmarked and $X \subseteq \{t\}$ by Lemma~\ref{lem:c7-toolkit}(6)(b) (so $y, z \notin X$ and $y$ is pure); contracting $y$ and doubling $t$ fails if $t$ is neither $0$ nor an $a$-detour tip (leaving independent $tz$ on $E_a$), while otherwise $t$ is marked and $U = yz$ is remote, excluded by the observation above.
  If $B, R$ are disjoint and cover $C_7$, $B \cup R$ has a unique internal edge $xy \subseteq U$ and two isolated vertices: deleting an isolated vertex gives the hole-test contradiction on $\{a, x, y\}$ (if $0$ is isolated, the other isolated vertex gives $h \subseteq \{a\} \cup ((B \cup R) \setminus \{0\})$, missing a canonical $0$-set; if $a61$ exists and $\{1, 6\}$ are the isolated vertices, deleting $1$ still forces $xy$ on $E_a$).
  If $B, R$ are disjoint and do not cover $C_7$, Lemma~\ref{lem:c7-toolkit}(6)(b) puts $X$ in the intersection of the $\ge 2$ internal cross-edges. If $X = \emptyset$, each pair has a pure unmarked tip and a marked mate: contracting a pure tip and doubling its mate (replacing on $E_a$ via $\{a, y, w\}$) packs $\bone_V$ unless both marked mates lie in $\{0\} \cup (\text{$a$-detour tips})$ (which forces $a61$ and $U = yw$ remote, excluded above). If $X = \{t\}$ ($B = td, R = yz$ with $t$ adjacent to both $y, z$ and $d$ isolated in $B \cup R$, as any cross-edge at $d$ would empty the intersection of internal cross-edges), the only $C_7$-edges in $B \cup R$ are $ty$ and $tz$; since $U \subseteq B \cup R$ contains a $C_7$-edge while no-twins forbids both $y, z$ pure, $t \in U$ and one of $y, z$ (say $y$) is pure while $z$ is marked, giving global $T_0 = aty$. Contracting pure $y$ and doubling $z$ keeps every marked site outside $\{z\}$ excluded on $E_a$ unless $z = 0$ or $z$ is an $a$-detour tip, confining $T \cap W$ on $E_a$ to $\{z, t, d\}$ whose unique $C_7$-edge is $tz$ and replacing $z$ by $y$ via $T_0 = aty$ to pack $\bone_V$. If $z = 0$, then $d$ is remote and deleting $d$ keeps $z = 0$ excluded on $E_a$ and forces $T \cap W = ty$ on $E_a$, so the hole test yields $h \subseteq atyd$, missing $\{b, k, 0, 1\}$ or $\{b, k, 0, 6\}$; if $z$ is an $a$-detour tip, then $t, y$ are remote, and either $d \in N_{C_7}[0]$ (making $U = ty$ remote, excluded above) or $d$ is remote (deleting $d$ keeps $z$ excluded on $E_a$ via the intact $a$-detour and forces $T_0 = aty$ on $E_a$, contradicting $h \subseteq \{a, t, y, b, k, 0\}$). \qedhere
\end{itemize}
\end{proof}

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small, >=Stealth]

\begin{scope}[shift={(-4.85, 0)}]
    \node[font=\bfseries\footnotesize] at (0, 3.25) {(a) Pattern~IV: $C_7$ anchor/detour geometry};

    \begin{scope}[shift={(-2.05, 0.20)}]
        \def\R{1.45}
        \foreach \i in {0,...,6} {
            \pgfmathsetmacro{\ang}{90 - \i*360/7}
            \coordinate (q\i) at (\ang:\R);
        }
        \draw[gray!50, line width=0.9pt] (q0)--(q1)--(q2)--(q3)--(q4)--(q5)--(q6)--(q0);
        \draw[accentblue, line width=1.6pt, dashed] (q6) -- (q1);
        \draw[newfill, line width=1.6pt, dashed] (q1) -- (q3);
        \draw[failline, line width=1.6pt] (q4) -- (q5);
        \foreach \i in {0,...,6} {
            \ifnum\i=0
                \fill[accentblue, draw=black] (q\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (q\i) {0};
            \else\ifnum\i=2
                \fill[white, draw=newfill, line width=0.9pt] (q\i) circle (0.26);
                \fill[newfill, draw=black] (q\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (q\i) {2};
            \else\ifnum\i=1
                \fill[accentamber!30, draw=accentamber!90!black, line width=1.0pt] (q\i) circle (0.20);
                \node[font=\scriptsize\bfseries] at (q\i) {1};
            \else
                \fill[white, draw=black, line width=0.8pt] (q\i) circle (0.20);
                \node[font=\scriptsize] at (q\i) {\i};
            \fi\fi\fi
        }
        \node[font=\scriptsize\bfseries] at (0, 1.85) {$v = 2$: shared tip $1$};
        \node[font=\tiny, text=black!75, align=center] at (0, -1.98) {Contract $\{c,d,6,3\}$:\\global $012$ vs.\ $ab45$};
    \end{scope}

    \begin{scope}[shift={(1.95, 0.20)}]
        \def\R{1.45}
        \foreach \i in {0,...,6} {
            \pgfmathsetmacro{\ang}{90 - \i*360/7}
            \coordinate (r\i) at (\ang:\R);
        }
        \draw[gray!50, line width=0.9pt] (r0)--(r1)--(r2)--(r3)--(r4)--(r5)--(r6)--(r0);
        \draw[accentblue, line width=1.6pt, dashed] (r6) -- (r1);
        \draw[newfill, line width=1.6pt, dashed] (r2) -- (r4);
        \foreach \i in {0,...,6} {
            \ifnum\i=0
                \fill[accentblue, draw=black] (r\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (r\i) {0};
            \else\ifnum\i=3
                \fill[white, draw=newfill, line width=0.9pt] (r\i) circle (0.26);
                \fill[newfill, draw=black] (r\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (r\i) {3};
            \else\ifnum\i=5
                \fill[failfill!25, draw=failline, line width=1.0pt] (r\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=failline] at (r\i) {5};
            \else
                \fill[white, draw=black, line width=0.8pt] (r\i) circle (0.20);
                \node[font=\scriptsize] at (r\i) {\i};
            \fi\fi\fi
        }
        \node[font=\scriptsize\bfseries] at (0, 1.85) {$v = 3$: remote site $5$};
        \node[font=\tiny, text=black!75, align=center] at (0, -1.98) {Disjoint detours $a61, b24$;\\delete $5, c, d \Rightarrow A^* \sqcup B^* \sqcup F^*$};
    \end{scope}
\end{scope}

\draw[gray!35, dashed] (0, -2.55) -- (0, 3.4);

\begin{scope}[shift={(4.85, 0)}]
    \node[font=\bfseries\footnotesize] at (0, 3.25) {(b) Pattern~III: $\{0,2,4\}$ \& $\cK/p$ engine};

    \begin{scope}[shift={(-2.15, 0.20)}]
        \def\R{1.45}
        \foreach \i in {0,...,6} {
            \pgfmathsetmacro{\ang}{90 - \i*360/7}
            \coordinate (s\i) at (\ang:\R);
        }
        \draw[gray!50, line width=0.9pt] (s0)--(s1)--(s2)--(s3)--(s4)--(s5)--(s6)--(s0);
        \draw[newfill, line width=2.0pt, dashed] (s6) -- (s1);
        \foreach \i in {0,...,6} {
            \ifnum\i=0
                \fill[accentblue, draw=black] (s\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (s\i) {0};
            \else\ifnum\i=2
                \fill[accentblue, draw=black] (s\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (s\i) {2};
            \else\ifnum\i=4
                \fill[accentblue, draw=black] (s\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (s\i) {4};
            \else\ifnum\i=5
                \fill[failfill!25, draw=failline, line width=1.1pt] (s\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=failline] at (s\i) {5};
            \else
                \fill[white, draw=black, line width=0.8pt] (s\i) circle (0.20);
                \node[font=\scriptsize] at (s\i) {\i};
            \fi\fi\fi\fi
        }
        \node[font=\scriptsize\bfseries] at (0, 1.85) {$k_{\mathrm{anc}} = 3$: $\{0,2,4\}$};
        \node[font=\tiny, text=black!75, align=center] at (0, -1.98) {$\cN/0 \Rightarrow \{c,6,1\}$ global;\\vertex $5$ has no valid $3$-edge};
    \end{scope}

    \begin{scope}[shift={(2.05, 0.20)}]
        \def\R{1.45}
        \foreach \i in {0,...,6} {
            \pgfmathsetmacro{\ang}{90 - \i*360/7}
            \coordinate (t\i) at (\ang:\R);
        }
        \draw[gray!40, line width=0.8pt] (t0)--(t1)--(t2)--(t3)--(t4)--(t5)--(t6)--(t0);
        \draw[accentblue, line width=2.4pt] (t6)--(t0);
        \draw[newfill, line width=2.4pt, densely dashed] (t1)--(t2);
        \draw[accentamber!90!black, line width=2.4pt] (t3)--(t4);
        \foreach \i in {0,...,6} {
            \ifnum\i=5
                \fill[failfill!25, draw=failline, line width=1.0pt] (t\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=failline] at (t\i) {$p$};
            \else\ifnum\i=0
                \fill[accentblue, draw=black] (t\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (t\i) {0};
            \else\ifnum\i=2
                \fill[white, draw=newfill, line width=0.9pt] (t\i) circle (0.26);
                \fill[newfill, draw=black] (t\i) circle (0.20);
                \node[font=\scriptsize\bfseries, text=white] at (t\i) {2};
            \else
                \fill[white, draw=black, line width=0.8pt] (t\i) circle (0.20);
                \node[font=\scriptsize] at (t\i) {\i};
            \fi\fi\fi
        }
        \node[font=\scriptsize\bfseries] at (0, 1.85) {$\cK/p$ matching $L(5)$};
        \node[font=\tiny, text=black!75, align=center] at (0, -1.98) {$e_0 = 60, e_v = 12, e_* = 34$;\\$Q'_k$ hits $2$, forcing $k$ on $e_{\mathrm{miss}}$};
    \end{scope}
\end{scope}

\end{tikzpicture}%
}
\caption{Geometric obstructions in Patterns~IV and~III on $C_7$. (a)~Pattern~IV distance-$2$ shared tip $1$ and distance-$3$ disjoint detours with remote site $5$, double-ringed anchor $v$ (Theorem~\ref{thm:pat4-A4a}). (b)~Pattern~III independent $3$-anchor $\{0, 2, 4\}$ isolating vertex $5$ via global transversal $\{c, 6, 1\}$ (Proposition~\ref{prop:pat3-k3}), and the $\cK/p$ matching-hole engine $L(p) = \{e_0, e_v, e_*\}$ forcing $k$ onto $e_{\mathrm{miss}}$ (Proposition~\ref{prop:pat3-k2}).}
\label{fig:pat34}
\end{figure}

Combining Proposition~\ref{prop:taxonomy}(3), Theorems~\ref{thm:nle8} and~\ref{thm:n10-petersen}, Proposition~\ref{prop:n9}, Theorems~\ref{thm:n10-pure3} and~\ref{thm:n10-1contr}, Theorems~\ref{thm:pat1} and~\ref{thm:pat2}, Theorem~\ref{thm:pat4-A4a}, and Propositions~\ref{prop:pat3-k0}--\ref{prop:pat3-k1} completes the proof of Theorem~\ref{thm:main-n11}: every minor-minimal non-$3$-ideal clutter of minimum edge size $3$ on $n \le 11$ vertices is minimally non-ideal.

\section{Exact Order-\texorpdfstring{$11$}{11} Classification and Nonsquare Characterization}
\label{sec:order11}

By Theorem~\ref{thm:main-n11}, a clutter $\cN$ on $11$ vertices with $\min_{e \in E} |e| = 3$ is minor-minimal non-$3$-ideal if and only if $\cN$ is minimally non-ideal (with Lehman core parameters $r_0 = 3, s_0 = 4, d = 1$, since $1 \le 3s_0 - 11 \le 2$ uniquely forces $s_0 = 4, d = 1$; notice $\tau_3(\cN) = 11 < 12 = 3\tau(\cN)$ holds even under unit weights because nine incidence units from three vertices cannot hit all eleven cubic core rows). For integers $1 \le h < n$, we write $C_n^h$ for the \emph{consecutive circulant} clutter on $\bZ_n$ whose $n$ edges are the cyclic $h$-intervals $\{i, i + 1, \dots, i + h - 1\}$ ($i \in \bZ_n$). For a cubic $(11, 3, 4, 1)$ Lehman core $A$ satisfying $A B^T = J + I$, we refer to the eleven $4$-element minimum transversals forming the rows of $B$ as the \emph{Lehman mates} of $A$. We now classify both the cores and the full mixed-size edge families.

\begin{theorem}[Four cubic order-$11$ cores, direct circulant proof, and explicit nonsquare $b(C_{11}^4)$]
\label{thm:four-cores}
\leavevmode
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(Four cubic cores.)} Starting from the eleven cyclic triples on $\bZ_{11}$ (indexed $1, \dots, 11$, row $i$ equal to $\{i, i + 1, i + 2\}$), every cubic $(11, 3, 4, 1)$ minimally non-ideal core is isomorphic (up to row and column permutation) to one of the four cores in Table~\ref{tab:four-cores} (L\"utolf--Margot~\cite{LutolfMargot1998}; Mayhew--Pivotto--Royle~\cite{MayhewPivottoRoyle2019}; consecutive circulants: Cornu\'ejols--Novick~\cite{CornuejolsNovick1994}).
\item \textnormal{(Direct check of $C_{11}^3$ and $C_{11}^4$.)} Both consecutive circulants $C_{11}^3$ and $C_{11}^4$ are minimally non-ideal; in particular $C_{11}^3$ is $2$-ideal and fails $3$-idealness.
\item \textnormal{(Explicit nonsquare order-$11$ obstruction.)} The blocker $b(C_{11}^4)$ is a \emph{nonsquare}, minimally non-ideal, $2$-ideal, minor-minimal non-$3$-ideal clutter on $11$ vertices whose $11$ minimum triples are isomorphic to $C_{11}^3$ and which additionally contains minimal $4$-element edges (such as the cyclic gap-$(2, 3, 3, 3)$ quadruples).
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
\textbf{Cubic core} & \textbf{Row replacements on the cyclic triples $i \mapsto \{i, i + 1, i + 2\}$ of $\{1, \dots, 11\}$} \\
\midrule
$C_{11}^3$ & None \\
$M_{11}^3(1)$ & $1 \to \{1, 3, 5\}$, \quad $4 \to \{2, 4, 6\}$ \\
$M_{11}^3(2)$ & $1 \to \{1, 2, 9\}$, \quad $4 \to \{5, 6, 9\}$, \quad $7 \to \{3, 7, 8\}$, \quad $9 \to \{4, 10, 11\}$ \\
$M_{11}^3(3)$ & $1 \to \{1, 2, 9\}$, \quad $6 \to \{3, 7, 8\}$, \quad $9 \to \{6, 10, 11\}$ \\
\bottomrule
\end{tabular}
\caption{The four cubic $(11, 3, 4, 1)$ minimally non-ideal cores on $11$ vertices~\cite{LutolfMargot1998,MayhewPivottoRoyle2019}.}
\label{tab:four-cores}
\end{table}

\begin{proof}
(1) The completeness of Table~\ref{tab:four-cores} and the mni status of the four square matrices are established in~\cite[\S\S5, 7A]{LutolfMargot1998} and independently confirmed in~\cite[Table~1]{MayhewPivottoRoyle2019} (both with and without transposition).

(2) Let $h \in \{3, 4\}$. At any extreme point $x$ of $Q(C_{11}^h)$, restrict to the $t$ positive coordinates and choose $t$ linearly independent tight rows there. Their intersections with the support are $t$ distinct cyclic intervals forming an antichain (since $x > 0$ on the support, no tight row can properly contain another; for $t > 1$, none is the full support), so there is one interval per start and one per end; lifting the endpoint index $\tilde{f}(k)$ past the start index $k$ on $\bZ$, $\tilde{f}$ strictly increases with $k$ and makes one full turn (as $\sum_{k=0}^{t-1}(\tilde{f}(k+1)-\tilde{f}(k)) = t$ with each increment $\ge 1$ forces every increment to equal $1$), so the intervals are all $s$-consecutive intervals of the compressed $t$-cycle for some $1 \le s \le h$. Nonsingularity forces uniform value $1/s$ on the support and $\gcd(t, s) = 1$. For $s \ge 2$, let $g_1, \dots, g_t \ge 1$ be the cyclic gaps between support sites ($\sum g_i = 11$). Every $h$-window contains at least $s$ support sites; the open arc strictly between the outer endpoints of any $s$ consecutive gaps contains only $s - 1$ support sites, hence at most $h - 1$ vertices, so the sum of those $s$ gaps is at most $h$. Conversely, each consecutive set of $s$ support sites appears in a tight $h$-window, so the sum of its $s + 1$ bounding gaps is at least $h + 1$. Summing around the cycle gives $11s \le ht$ and $(h + 1)t \le 11(s + 1)$.
At $h = 3, s = 2$: $22 \le 3t$ and $4t \le 33 \implies t = 8$, contradicting $\gcd(t, 2) = 1$.
At $h = 4, s = 2$: $22 \le 4t$ and $5t \le 33 \implies t = 6$, even.
At $h = 4, s = 3$: $33 \le 4t$ and $5t \le 44 \implies 9 \le t \le 8$, impossible.
Thus $s \ge 2$ forces $s = h, t = 11$ (which exists since $\gcd(11, h) = 1$). Every other vertex of $Q(C_{11}^h)$ is integral (and every contraction face $x_v = 0$ is integral), while deleting any vertex leaves linear intervals with the consecutive-ones property (totally unimodular, hence ideal). Thus $C_{11}^3$ and $C_{11}^4$ are mni; by Theorem~\ref{thm:threshold}(1), $C_{11}^3$ is $2$-ideal and non-$3$-ideal.

(3) Blocker duality preserves mni status. The minimum rows of $b(C_{11}^4)$ are transversals leaving cyclic gaps $\le 4$: a triple must have cyclic gaps $(4, 4, 3)$, giving the $11$ triples of $C_{11}^3$ under cyclic step $4$. It also has minimal $4$-element rows—for example, any $4$-set with consecutive cyclic gaps $(2, 3, 3, 3)$, since merging any two adjacent gaps gives $\ge 5$ so no vertex can be dropped. Its blocker is $C_{11}^4$ (minimum size $4$), so $b(C_{11}^4)$ is mni with minimum size $3$, hence $2$-ideal and minor-minimal non-$3$-ideal by Theorem~\ref{thm:threshold}(1).
\end{proof}

\begin{theorem}[Exact three-rule characterization of all order-$11$ completions and colored-multigraph core decomposition]
\label{thm:order11-param}
Let $V$ be an $11$-element set and let $A$ be a cubic $(11, 3, 4, 1)$ Lehman core on $V$ (satisfying $A B^T = J + I$ with its eleven $4$-element transversals $B$).
\begin{enumerate}[label=\textnormal{(\arabic*)},leftmargin=*,nosep]
\item \textnormal{(Exact finite set-system characterization of all completions.)} A clutter $\cN$ on $V$ with $\min_{e \in E} |e| = 3$ and $\cN_3 = A$ is minor-minimal non-$3$-ideal (equivalently, mni) if and only if every additional edge $e \in E(\cN) \setminus A$ has size $|e| \in \{4, 5, 6\}$ and meets all eleven $4$-transversals of $A$, and—writing $F(S) := \bone[\exists e \in E(\cN),\, e \subseteq S]$ and $F_C(S) := F(C \cup S)$ for every proper $W \subsetneq V$ and $C \subseteq V \setminus W$—the following three local trace implications hold:
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=*,nosep]
\item \textnormal{(Odd cycles of length $3, 5, 7, 9$.)} For any odd cycle on $W$ of length $3, 5, 7$, or $9$, if $F_C$ holds on every cycle edge, then $F_C$ holds on some singleton $\{w\} \subset W$.
\item \textnormal{(Degenerate projective planes $J_k$.)} For any decomposition $W = \{o\} \sqcup L$ ($|L| \ge 2$), if $F_C$ holds on $L$ and on every spoke $\{o, \ell\}$ ($\ell \in L$), then $F_C$ holds on $\{o\}$ or on $L \setminus \{\ell\}$ for some $\ell \in L$.
\item \textnormal{(Small cubic triple systems on $5, 7, 8$ sites.)} For $|W| \in \{5, 7, 8\}$ and any simple family of $|W|$ triples on $W$ in which every vertex has degree $3$, if $F_C$ holds on all $|W|$ triples, then $F_C$ holds on some pair in $W$.
\end{enumerate}
\item \textnormal{(Colored-multigraph incidence decomposition around a fixed mate $B_0$.)} Every cubic $(11, 3, 4, 1)$ Lehman matrix $A$ (satisfying $A B^T = J + I$ with its eleven $4$-element mates $B$) decomposes around any fixed mate $B_0$—and conversely every such construction admitting $4$-element mates with $A B^T = J + I$ yields a cubic $(11, 3, 4, 1)$ Lehman matrix—by taking $4$ colors (the vertices of $B_0$) and $7$ ordinary vertices ($V \setminus B_0$), distinguishing one ordinary vertex $x$ and $2$ colors, choosing a loopless $4$-edge-colored $10$-edge multigraph on the $7$ vertices with degree $2$ at $x$ and degree $3$ elsewhere (the two distinguished colors appearing twice each, the other two three times each, with no same-color parallel edges; parallel edges of distinct colors are permitted and already occur in $C_{11}^3$), and forming one triple $\{u, v, \text{color}\}$ per multigraph edge plus the triple of $x$ with the two distinguished colors. Such a matrix $A$ is an mni core if and only if it satisfies rules~\textnormal{(i)--(iii)} of part~\textnormal{(1)} (and by~\cite{LutolfMargot1998,MayhewPivottoRoyle2019}, all four cubic $(11, 3, 4, 1)$ Lehman matrices are in fact mni).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By cubic regularity of $A$, every transversal of $A$ has size $\ge 4$, and a $4$-transversal contributes $12$ hits across $11$ rows—meeting one row twice and the other $10$ once each; nonsingularity makes the $4$-transversal for each doubled row unique, giving the $11$ Lehman mates $B$. In any mni extension $\cN$, every mate in $B$ remains a transversal, so every extra edge $e \in E(\cN) \setminus A$ meets every $4$-transversal of $A$. Moreover, if $|e| \ge 7$, then $|V \setminus e| \le 4$: since $V \setminus e$ misses $e$, it cannot be a $4$-transversal of $A$ (nor a smaller transversal since $\tau(A) = 4$), so $V \setminus e$ misses some core triple $t \in A$, forcing $t \subseteq e$, contradicting that $\cN$ is a clutter. Hence $|V \setminus e| \ge 5$, so $|e| \in \{4, 5, 6\}$.

For the local rules, note the trace identity: in the proper minor $\cM := (\cN \setminus (V \setminus (W \cup C))) / C$ on $W$, a subset $S \subseteq W$ contains an edge of $\cM$ if and only if $F_C(S)$ holds.
\emph{Necessity:} If~(i) fails, $\cM$ contains all edges of an odd cycle $C_{|W|}$ and no singleton, so $\frac{1}{2}\bone_W \in Q(\cM)$ while $\tau(\cM) > |W|/2$, making $\cM$ non-ideal. If~(ii) fails, the minimal edges of $\cM$ on $W$ are precisely $\{o, \ell\}$ ($\ell \in L$) and $L$ (i.e., $J_{|L|}$), which is non-ideal. If~(iii) fails, $\cM$ has $\min|h| \ge 3$ and contains a $3$-regular triple system on $|W| \in \{5, 7, 8\}$ vertices, so $\frac{1}{3}\bone_W \in Q(\cM)$ while $\tau(\cM) \ge \lceil |W|/3 \rceil > |W|/3$, making $\cM$ non-ideal.

\emph{Sufficiency:} Conversely, $\frac{1}{3}\bone_V \in Q(\cN)$ with $\tau(\cN) = 4$ (as every extra edge hits $B$) proves $\cN$ is non-ideal (and fails $3$-idealness). Suppose $\cN$ has a non-ideal proper minor; choose a minimally non-ideal proper minor $\cM$ on $W$ ($m = |W| \le 10$) obtained by contracting $C$ and deleting $V \setminus (W \cup C)$. If $\cM \cong J_k$, rule~(ii) fails. Otherwise Lehman's theorem gives $m = q t - d$ ($1 \le d \le \min(q, t) - 1$, $q, t \ge 2$).
\begin{itemize}[leftmargin=*,nosep]
\item If $q = 2$: the $2$-regular core of $\cM$ has an odd-cycle component of length $3, 5, 7$, or $9$ (an even component makes the core singular); restricting to that component violates rule~(i).
\item If $q \ge 4$: the deletion set $D = V \setminus (W \cup C)$ hits every core triple in $A$, so $|D| \ge 4$. If $|D| = 4$, $D \in B$ hits every edge of $\cN$, leaving $\cM$ empty. If $|D| \ge 5$, then $m \le 6$, contradicting $m \ge (q - 1)t + 1 \ge 7$.
\item If $q = 3$: the solutions to $m = 3t - d \le 10$ ($d \in \{1, 2\}$) are $m \in \{5, 7, 8, 10\}$. At $m \in \{5, 7, 8\}$, the $3$-regular Lehman core of $\cM$ directly violates rule~(iii). At $m = 10$, exactly one vertex was removed: contracting it projects an original core triple to a pair ($q \le 2$), while deleting it leaves only $11 - 3 = 8$ original triples, insufficient for $10$ distinct minimum triples in the core of $\cM$.
\end{itemize}
Thus every proper non-ideal minor violates~(i), (ii), or~(iii), proving sufficiency. (On a $2$-ideal input, rules~(i)--(ii) hold automatically and only~(iii) needs checking.)

(2) Given any cubic $(11, 3, 4, 1)$ Lehman matrix $A$ with mates $B$, choose one $4$-element mate $B_0$ (the $4$ colors), its doubly hit row $A_0$ (containing two distinguished colors and one ordinary vertex $x \in V \setminus B_0$), and the remaining $10$ rows of $A$ (each hitting $B_0$ in one color and $V \setminus B_0$ in an edge of a $10$-edge loopless multigraph with degree $2$ at $x$ and $3$ elsewhere, with the two distinguished colors occurring twice and the other two three times, no same-color parallel edges since rows are distinct; parallel edges of distinct colors occur when two triples share an ordinary pair with different colors, as in $C_{11}^3$). Conversely, any such colored multigraph yields $11$ distinct triples with cubic line sums, and whenever it admits $4$-element mates satisfying $A B^T = J + I$ (which is nonsingular), part~(1) characterizes when $A$ (and any completion of $A$) is mni.
\end{proof}

\section{Discussion and Open Conjectures}
\label{sec:discussion}

This paper proves that Guoli Ding's (1993) clutter conjecture holds in the weighted setting at $r = 3$ through $n = 11$ vertices for clutters of minimum edge size at least $3$ (arbitrary mixed edge sizes, completely computer-free for Theorems~\ref{thm:main-n11} and~\ref{thm:order11-param}, while the explicit four-core list in Theorem~\ref{thm:four-cores}(1) relies on~\cite{LutolfMargot1998,MayhewPivottoRoyle2019}), and characterizes all order-$11$ obstructions including nonsquare completions.

Two natural frontiers stand right beyond our results. First, our order-$11$ closure relies on $\min_{e \in E} |e| = 3$ (since Theorem~\ref{thm:threshold}(2) rules out $\min|e| \ge 4$ at every order); deciding whether any $2$-ideal, minor-minimal non-$3$-ideal clutter can have $\min|e| = 2$ (where $\bone_V$ is no longer a $3$-cover) remains open at all orders. Second, at $\min|e| = 3$, the first open order is $n = 12$. Because $1 \le 3s_0 - 12 \le 2$ has no integer solution, no minimally non-ideal clutter of minimum edge size $3$ exists on $12$ vertices; thus any minor-minimal non-$3$-ideal clutter at $n = 12$ must have a proper mni minor on $m \in \{7, 9, 10\}$ vertices—namely a $b(C_7)$ minor with $(|D|, |C|) \in \{(5, 0), (4, 1), (3, 2), (2, 3)\}$, a $9$-cycle minor with $(|D|, |C|) \in \{(3, 0), (2, 1)\}$, or a $(10, 4, 3, 2)$ minor with $(|D|, |C|) = (2, 0)$.

\paragraph{Conjecture 8.1 (Extinction at order $12$).}
No minor-minimal non-$3$-ideal clutter of minimum edge size $3$ exists on $n = 12$ vertices; in particular, no minor-minimal non-$3$-ideal clutter on $12$ vertices with $\min_{e \in E} |e| = 3$ admits a proper minimally non-ideal minor on $7, 9,$ or $10$ vertices.

\paragraph{Open Problem 8.2 (Threshold order for non-mni minor-minimal non-$3$-ideal clutters).}
Does there exist a minor-minimal non-$3$-ideal clutter of minimum edge size $3$ on $n \ge 12$ vertices that fails to be minimally non-ideal—and if so, what is the smallest such vertex order $n$?

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}